%% file: main.tex
\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in,headheight=15pt,headsep=18pt,footskip=26pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage[font=small,labelfont=bf,skip=7pt]{caption}
\usepackage{titlesec}
\usepackage{fancyhdr}
\usepackage{microtype}
\usepackage{xcolor}

\definecolor{linkblue}{RGB}{22,62,122}
\definecolor{citegreen}{RGB}{18,92,68}

\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=citegreen,urlcolor=linkblue]{hyperref}

\hypersetup{
  pdftitle={Exact Non-Negative Algebraic Tilings and the Karchmer--Raz--Wigderson Program},
  pdfauthor={Yanqiao Chen},
  pdfsubject={Exact non-negative algebraic tilings, explicit separations from linear spectral and span-program benchmarks, pure-field collapse, and conditional reductions in the KRW program}
}

\allowdisplaybreaks[1]
\numberwithin{equation}{section}

\titleformat{\section}{\large\bfseries}{\thesection}{0.75em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{0.65em}{}
\titlespacing*{\section}{0pt}{2.4ex plus 0.6ex minus 0.2ex}{1.0ex plus 0.2ex}
\titlespacing*{\subsection}{0pt}{1.8ex plus 0.4ex minus 0.2ex}{0.6ex plus 0.15ex}

\renewcommand{\headrulewidth}{0.35pt}
\makeatletter
\def\headrule{{\if@fancyplain\let\headrulewidth\plainheadrulewidth\fi
  \color{black!25}\hrule\@height\headrulewidth\@width\headwidth
  \vskip-\headrulewidth}}
\makeatother
\fancypagestyle{plain}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\color{black!75}\thepage}%
  \renewcommand{\headrulewidth}{0pt}%
}

\newcommand{\needlines}[1]{%
  \par\penalty-100\begingroup
  \ifdim\pagetotal>0pt
    \dimen0=#1\baselineskip
    \advance\dimen0 by \pagetotal
    \ifdim\dimen0>\pagegoal\newpage\fi
  \fi
  \endgroup
}

\renewenvironment{thebibliography}[1]{%
  \clearpage%
  \begin{oldthebibliography}{#1}%
  \markboth{References}{References}%
  \linespread{1.0}\small%
  \setlength{\itemsep}{1.5pt plus 0.5pt minus 0.5pt}%
  \setlength{\parskip}{0pt}%
}{\end{oldthebibliography}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{openproblem}[theorem]{Open Problem}

\newcommand{\F}{\mathbb{F}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\one}{\mathbf{1}}

\newcommand{\AT}{\operatorname{AT}_+}
\newcommand{\chipart}{\chi_{\mathrm{part}}}
\newcommand{\KW}{\mathrm{KW}}
\newcommand{\SP}{\mathrm{SP}}
\newcommand{\Adv}{\mathrm{Adv}}
\newcommand{\SoS}{\mathrm{SoS}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\rankp}{\operatorname{rank}_+}
\newcommand{\op}{\mathrm{op}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\RS}{\mathrm{RS}}

\newcommand{\XOR}{\mathrm{XOR}}

\newcommand{\THR}{\mathrm{THR}}
\newcommand{\EXACT}{\mathrm{EXACT}}
\newcommand{\NEQ}{\mathrm{NEQ}}

\title{\vspace*{0.25in}\bfseries\Large Exact Non-Negative Algebraic Tilings and\\[0.22em]the Karchmer--Raz--Wigderson Program}
\author{Yanqiao Chen}
\date{December 2026}

\begin{document}
\maketitle
\thispagestyle{empty}
\vspace{0.15in}

\begin{abstract}
\noindent We develop the theory of \emph{exact non-negative algebraic tiling complexity} $\AT(h)$---the minimum non-negative $3$-tensor rank over exact completions of the Karchmer--Wigderson search relation $\KW_h$---together with its $0$-$1$ specialization, the exact disjoint rectangle partition number $\chipart(\KW_h)$, as an algebraic framework for the Karchmer--Raz--Wigderson (KRW) program and super-logarithmic De Morgan formula depth.

For every nonconstant total Boolean function $h$, we establish $\max\{\SP_\R(h),(\Adv^\pm(h))^2\}\le\AT(h)\le\chipart(\KW_h)\le L(h)$ and unconditional continuous Aho--Ullman--Yannakakis equivalence $\log\max\{1,\AT(h)\}\le D(h)\le O(\log^2(\AT(h)+1))$ (with a per-cell label-count refinement), alongside deletion-robust bounds for random functions. We explicitly separate $\AT$ from linear spectral and span-program measures on a logspace-uniform monotone family $H_n\in\mathrm{NC}^1$ satisfying $\max\{\SP_\R(H_n),(\Adv^\pm(H_n))^2\}=\Theta(n)$ and $\AT(H_n)=\Omega(n^{5/4}/\log^2 n)$, and prove $\AT(\THR_2^b)=\Omega(b\log b/(\log\log b)^2)$ against constant-degree Sum-of-Squares collapse $\SoS_s^{\mathrm{part}}(\THR_2^b)=\Theta_s(b)$ (fixed even $s\ge 2$).

We further establish composition bounds across unrestricted, bounded-dependency, and protocol-tree models. These include $\AT(\mathrm{Andreev}_n)=\Omega(n^2/\log^2 n)$, quadratic amplification $\chipart^{(d)}(\KW_{\XOR_m\diamond g})\ge m^2\chipart(\KW_g)/(e(d+1))$ for every nonconstant $g$, all-field multiplicativity $\SP_\F(\KW_f\diamond U_b)=\Theta_C(2^b\,\SP_\F(f))$ (for every field $\F$, fixed $C>0$, and nonconstant $m$-bit $f$ with $m\le C2^b$), and plain-to-strong protocol bridges giving $D(\Pi)>(1+\varepsilon_\alpha)b$ for a constant $\varepsilon_\alpha>0$ with high probability on double-random $f\diamond g$ ($m=b$) under a joint budget $h\le\alpha b$ for fixed $0\le\alpha<1/2$ ($h=k$ for private paths and $h=2(d+1)$ for free-internal per-leaf protocols). At zero dependence, pure-$\F_2$ tilings have cost at most $2^{b/2+o(b)}$ for all $b$-bit $f,g$, and non-negative extractors obey K\"onig equivalence on nonzero non-negative targets; for independent uniform $b$-bit $f,g$, with high probability, bounds above $2^{b/2}$ hold for continuous tilings under fixed-dictionary cut and budget hypotheses and for $0$-$1$ partitions under local quotient-rank or sparse co-firing hypotheses on high-rank minors. Finally, four conditional reductions show that fixed-$m$ per-layer polynomial amplification across nonconstant inner functions yields explicit $\AT$ lower bounds beyond quadratic and near-cubic benchmarks (for effective exponent $>2,3$), while growing-$m$ super-polynomial amplification across nonconstant inner functions of arity $\le 4^m$ implies $\mathrm{P}\not\subseteq\mathrm{NC}^1$, complemented by seven structural barriers and six open problems.
\end{abstract}

\clearpage
\thispagestyle{plain}
{\small\tableofcontents}
\clearpage

\section{Introduction}
\label{sec:intro}

Separating $\mathrm{P}$ from non-uniform $\mathrm{NC}^1$---proving super-logarithmic De Morgan formula depth $D(h)=\omega(\log n)$ for an explicit polynomial-time family of Boolean functions---remains one of the defining open problems of computational complexity. By the Karchmer--Wigderson theorem~\cite{KW90}, $D(h)$ equals the deterministic two-party communication complexity $D(\KW_h)$ of the search relation $\KW_h$: given $x\in h^{-1}(1)$ to Alice and $y\in h^{-1}(0)$ to Bob, they must find an index $i\in[n]$ with $x_i\neq y_i$. To attack super-logarithmic depth, Karchmer, Raz, and Wigderson~\cite{KRW95} proposed studying block composition $(f\diamond g)(X_1,\dots,X_m)=f(g(X_1),\dots,g(X_m))$, conjecturing that formula depth behaves roughly additively across composition. Substantial milestones have been obtained for universal-relation compositions~\cite{EIRS01,GMWW17}, parity-inner composition~\cite{DM18}, multiplexor relations~\cite{Mei20}, and strong composition~\cite{Mei25,CKM25}, yet unconditional depth amplification for general plain block composition of two Boolean functions remains wide open.

Two structural developments sharply constrain how the KRW program must proceed today:
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item \textbf{The $O(n^2)$ Classical Barrier.} Nearly all classical algebraic and spectral lower-bound methods for total Boolean functions---Razborov's full-matrix rank-ratio method~\cite{Raz90} and submodular measures~\cite{Raz92}, squared generalized quantum adversary bounds $(\Adv^\pm)^2\le n^2$~\cite{HLS07}, and the standard fractional rectangle-cover LP~\cite{KKN95} (trivially $\le 2n$ via literal rectangles)---are unconditionally capped at $O(n^2)$ on every $n$-bit total Boolean function, and hence cannot even approach H\aa stad's near-cubic formula-size benchmark $n^{3-o(1)}$~\cite{Has98,Tal14}, let alone super-polynomial formula size. Real span programs $\SP_\R$~\cite{KW93,Gal01} can be exponential on random functions, yet still collapse to linear or near-quadratic size on our explicit target families (such as $O(n)$ on the monotone family $H_n$ below and $O(n^2/\log n)$ on Andreev functions).
\item \textbf{Beyond Near-Additivity.} A.~Karchmer and M.~Karchmer~\cite{KK26} recently refuted the strongest near-additivity formulation $D(f\diamond g)\ge D(f)+D(g)-o(D(f)+D(g))$, constructing functions $F$ with self-composition ratio $D(F\diamond F)/(2D(F))\le 3/4+o(1)$. This motivates targeting \emph{iterable weaker gains}---a fixed-fraction or even sub-linear depth increment per layer---that avoid universal near-additivity while still amplifying above $\log n$ across super-constant depth.
\end{itemize}

\subsection{Exact Non-Negative Algebraic Tilings and the Depth Hierarchy}
\label{subsec:m-thesis}

This paper develops and synthesizes a unified research framework situated between $O(n^2)$ matrix methods and unstructured formula trees: \emph{exact non-negative algebraic tiling complexity} $\AT(h)$, developed and unified in this paper. Formally (Definition~\ref{def:m-at}), $\AT(h)$ is the minimum number of non-negative rank-$1$ literal-supported matrices summing \emph{exactly} to $1$ on every legal pair $(x,y)\in h^{-1}(1)\times h^{-1}(0)$---equivalently, the minimum non-negative $3$-tensor rank $\rankp(T)$ over all exact non-negative $3$-tensor completions $T\in\mathcal{P}_{\KW}(h)$ of $\KW_h$. Its combinatorial $0$-$1$ specialization is the exact disjoint rectangle partition number $\chipart(\KW_h)$.

Four structural features establish $\AT$ as a coherent algebraic-combinatorial setting for studying the KRW conjecture:
\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item \textbf{Tight Sandwich Between Spectral Methods and Formulas.} For every nonconstant total Boolean function $h$,
\begin{equation}\label{eq:m-sandwich}
  \max\bigl\{\SP_\R(h),\,(\Adv^\pm(h))^2\bigr\}
  \;\le\; \AT(h)
  \;\le\; \chipart(\KW_h)
  \;\le\; L(h),
\end{equation}
and unconditionally (Theorem~\ref{thm:f3-auy}),
\begin{equation}\label{eq:m-auy}
  \log\max\{1,\AT(h)\}
  \;\le\; D(h)
  \;\le\; O\!\left(\log^2(\AT(h)+1)\right).
\end{equation}
In particular, the lower-bound bridge $D(h)\ge\log\AT(h)$ is \emph{completely lossless}: super-polynomial lower bounds on $\AT(h)$ immediately yield super-logarithmic depth $D(h)=\omega(\log n)$, and any explicit $\AT(h)=\omega(n^3)$ immediately improves on H\aa stad's near-cubic formula-size benchmark via $L(h)\ge\AT(h)$.
\item \textbf{Provable Explicit Separation from Linear Benchmarks and Constant-Degree SoS.} On random $b$-bit functions $\AT(g)=\widetilde{\Omega}(2^{b/2})$ exceeds the $O(b^2)$ barrier exponentially; on explicit total functions, we construct a logspace-uniform monotone family $H_n\in\mathrm{NC}^1$ where $\max\{\SP_\R(H_n),(\Adv^\pm(H_n))^2\}=\Theta(n)$ yet $\AT(H_n)=\Omega(n^{5/4}/\log^2 n)$ (Theorem~\ref{thm:f3-explicit}), and show that constant-degree cross-slot Sum-of-Squares collapses to $\Theta_s(b)$ on $\THR_2^b$ for every fixed even $s\ge 2$ while $\AT(\THR_2^b)=\Omega(b\log b/(\log\log b)^2)$ (Theorem~\ref{thm:f3-sym-sos}).
\item \textbf{Algebraic Collapse vs.\ Non-Negative Geometry.} Why do exactness ($=1$) and non-negativity ($\ge 0$) both matter? Our pure-$\F_2$ collapse theorem (Theorem~\ref{thm:f5-collapse}) proves that the pure-$\F_2$ $d=0$ equations collapse the cost of \emph{every} pair of $b$-bit functions $f,g$ down to $S_{\F_2}^{(0)}(f,g)\le 2^{b/2+O(b^{2/3}(\log b)^{1/3})}$. By contrast, non-negative extractors obey universal K\"onig equivalence $\mathcal{L}_+(D;C)=\RS_{\mathrm{bip}}(D,\rankp(C))$ for every nonzero $C\ge 0$ (Theorem~\ref{thm:f5-konig}), continuous fixed-dictionary cuts hit a $3/4-o(1)$ cross-address barrier under the double-random hypotheses of Theorem~\ref{thm:f5-cross}, and discrete $0$-$1$ coding arguments already achieve fixed positive exponents strictly above $1/2$ in complementary regimes without slice-rank assumptions (Theorems~\ref{thm:f5-graft} and~\ref{thm:f5-sparse}).
\item \textbf{Iterable Conditional Reductions to $\mathrm{P}\not\subseteq\mathrm{NC}^1$.} Section~\ref{sec:f6} proves that to separate $\mathrm{P}$ from $\mathrm{NC}^1$ via universal iterated composition $F_{t,m}(X;f_1,\dots,f_t)$, one does \emph{not} need exact additivity or even a fixed constant fraction of outer depth: if for every sufficiently large $m$ and every fixed nonconstant $g$ of arity $\le 4^m$ there exists an $m$-bit $f$ with $\AT(f\diamond g)\ge G(m)\,\AT(g)$ where $\log G(m)=\omega(\log m)$, then $\mathrm{P}\not\subseteq\mathrm{NC}^1$ follows unconditionally (Theorem~\ref{thm:f6-iterable}(b)); likewise, constant-$m$ polynomial amplification $\AT(f\diamond g)\ge c\,m^\alpha\AT(g)$ for every nonconstant $g$ breaks $O(n^2)$ for $\alpha_{\mathrm{eff}}>2$ and H\aa stad's $n^{3-o(1)}$ benchmark for $\alpha_{\mathrm{eff}}>3$ (Theorem~\ref{thm:f6-iterable}(a)).
\end{enumerate}

\subsection{Summary of Main Results and Conditional Reductions}
\label{subsec:m-overview}

Tables~\ref{tab:m-results} and~\ref{tab:m-roadmap} summarize the main theorems proved in Sections~\ref{sec:f3}--\ref{sec:f5} and the four conditional reductions proved in Section~\ref{sec:f6}. Every numbered theorem, lemma, proposition, and corollary in this paper---including the supporting constructions and quantitative bounds collected in Appendix~\ref{app:supporting}---has a complete self-contained proof.

\begin{table}[p]
\centering
\caption{Summary of principal lower bounds, separations, and barriers (Sections~\ref{sec:f3}--\ref{sec:f5}; $N=2^b$).}
\label{tab:m-results}
\scriptsize
\renewcommand{\arraystretch}{1.18}
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{} >{\raggedright\arraybackslash}p{1.15in} >{\raggedright\arraybackslash}p{1.42in} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{0.82in} @{}}
\toprule
\textbf{Topic} & \textbf{Model / Scope} & \textbf{Main Proved Result} & \textbf{Ref.} \\
\midrule
Tensor \& AUY foundations & Every total $h$; random $m$-bit $f$ & $\AT(h)=\min\rankp(T)\ge\max\{\SP_\R,(\Adv^\pm)^2\}$; $\log\max\{1,\AT\}\le D\le O(\log^2(\AT{+}1))$; per-cell AUY $R_0\ge\max\{2m,2^{\Omega(\sqrt{m/K})}\}$ & Thms.~\ref{thm:f3-tensor}, \ref{thm:f3-auy}, \ref{thm:f3-cell-auy} \\
\addlinespace[4pt]
Single-function geometry & Random $b$-bit $g$; vertex ($\delta$) vs.\ pair ($\eta$) del.$^*$ & Sorted-basis $T_g\ge(2\sqrt{2}-o(1))\sqrt{N}$; $\min_{|U|\ge(1-\delta)N}T_{g|_U}\ge(2\sqrt{2}\sqrt{1-H_2(\delta)}-o(1))\sqrt{N}$ vs.\ pair-del.\ $\widetilde{\Theta}(\min\{\sqrt{N},1/\eta\})$ & Thm.~\ref{thm:f3-single} \\
\addlinespace[4pt]
Explicit $\mathrm{NC}^1$ \& SoS separation & Explicit monotone $H_n\in\mathrm{NC}^1$; $\THR_2^b$, fixed even $s\ge 2$ & $\max\{\SP_\R,(\Adv^\pm)^2\}=\Theta(n)$ vs.\ $\AT(H_n)=\Omega(n^{5/4}/\log^2 n)$; $\AT(\THR_2^b)=\Omega(b\log b/(\log\log b)^2)$ vs.\ $\SoS_s^{\mathrm{part}}(\THR_2^b)=\Theta_s(b)$ & Thms.~\ref{thm:f3-explicit}, \ref{thm:f3-sym-sos} \\
\addlinespace[4pt]
Unrestricted comp.\ \& Andreev & Nonconst.\ $f$, rand.\ $g$ (and dual); shared table & $\AT(f\diamond g)\ge\Omega(\lambda(f)^{3/2}\sqrt{N}/(b\log(2{+}\lambda))^{1/4})^*$; const.-$1$ potential $\widetilde{\Phi}_{1,\beta}$; $\min\{\AT(\mathrm{Andreev}_n),\AT(\mathrm{DualAndreev}_n)\}=\Omega(n^2/\log^2 n)$ & Thms.~\ref{thm:f4-unrestricted}, \ref{thm:f4-potential}, Cor.~\ref{cor:f4-andreev} \\
\addlinespace[4pt]
Coupling hierarchy \& OPT stability & $\XOR_m\diamond g$, nonconst.\ $g$ ($d$-local / soft); pow.-of-$2$ $m,b\ge 2^\dagger$ & $\chipart^{(d)}\ge m^2 T_g/K_{\mathrm{iso}}(d{+}1)$; sens.\ $K_{\mathrm{iso}}(d{+}1)$ (part.\ $2d{+}1$), deg.\ $(d{+}1)^2$; $\exists$ OPT $\sum q_i{=}m^\dagger$ vs.\ $\forall$ OPT $\sum\kappa_i\le 5/4+m2^{-(m-1)}$ & Thms.~\ref{thm:f4-quad}, \ref{thm:f4-opt} \\
\addlinespace[4pt]
Universal relation \& protocol bridges & Fixed $C>0$, field $\F$, nonconst.\ $f$; double-rand.\ $m{=}b^\dagger$ & $\SP_\F(\KW_f\diamond U_b)=\Theta_C(2^b\,\SP_\F(f))$ ($m\le C2^b$); for $h\le\alpha b$ ($\alpha<1/2$), with $h{=}k$ (private) or $h{=}2(d{+}1)$ (free-int.\ leaf), $D(\Pi)>(1+\varepsilon)b^\dagger$ & Thms.~\ref{thm:f4-ub}, \ref{thm:f4-bridge} \\
\addlinespace[4pt]
Pure-field collapse \& selector closure & Pure $\F_2$ $d=0$ (all $b$-bit $f,g$); outer $C_1(f)$ & Weyl averaging gives $S_{\F_2}^{(0)}(f,g)\le 2^{b/2+O(b^{2/3}(\log b)^{1/3})}$; polynomial recursion gives $C_D(f)\le C_1(f)\le C_1(\NEQ_m)\le 2^{O(\sqrt{m\log(2m)})}$ & Thms.~\ref{thm:f5-collapse}, \ref{thm:f5-selector} \\
\addlinespace[4pt]
Non-negative extractors \& double-rand.\ $d{=}0$ & $0\ne C\ge 0$; cond.\ cont.\ / $0$-$1$ $d{=}0^\ddagger$ & K\"onig $\mathcal{L}_+(D;C)=\RS_{\mathrm{bip}}(D,\rankp(C))$; fixed-dict.\ cont.\ $3/4{-}o(1)^\ddagger$; $0$-$1$ monomial graft $0.6195^\ddagger$; sparse co-firing $4/7{-}o(1)$ ($3/5{-}o(1)$ on $D_m$)$^\ddagger$ & Thms.~\ref{thm:f5-konig}--\ref{thm:f5-sparse} \\
\bottomrule
\end{tabularx}
\par\vspace{5pt}
\begin{minipage}{\linewidth}
\raggedright\scriptsize\setlength{\baselineskip}{9.6pt}
$^*$Fixed $\delta\in[0,1/2)$ and $\eta\in(0,1/2)$ (pair deletion forbids over-covering). Theorem~\ref{thm:f4-unrestricted}: w.p.\ $1-2^{-\Omega(N)}$ simultaneously for all nonconstant $f$; dual swaps $(\lambda(f),b,N)\leftrightarrow(\Adv^+(g),m,2^m)$ for random $m$-bit $f$ and all nonconstant $g$. $^{\dagger}$Theorem~\ref{thm:f4-opt} ($\XOR_m\diamond\XOR_b$): existence of pointwise $\sum q_i=m$ is guaranteed when $b\ge 1+\log(mb)$; quota $5/4$ sharp as $m\to\infty$. Theorem~\ref{thm:f4-bridge}: w.p.\ $1-2^{-\Omega(2^b)}$ simultaneously for all protocols $\Pi$ in the model, any fixed $0<\varepsilon<1-H_2(\alpha)$ and large $b$. $^{\ddagger}$Conditional exponents: Theorem~\ref{thm:f5-cross} assumes a $2^{o(N)}$ dictionary fixed before drawing $g$ subject to~\eqref{eq:f5-cut}, with $B_*\le 2^{o(b)}$ and $d,e\le S2^{o(b)}$. For the two binary composition bounds, take a full-rank minor of a block of binary rank $\rho\gtrsim\sqrt{N}/b$ in either orientation: Theorem~\ref{thm:f5-graft} assumes $\lfloor pb\rfloor$-locality ($0<p<p_*$; $p=0.02$ shown) on a $\delta=2^{-o(b)}$ negative fraction at $\gamma=(sh_k)^{-1/2}$; Theorem~\ref{thm:f5-sparse} assumes actual Bob co-firing average degree $2^{o(b)}$ at $\gamma=s^{-1/2}$ (separately, $3/5-o(1)$ holds on even $D_m=J_m-I_m$ with $m\asymp\sqrt{N}$).
\end{minipage}
\end{table}

\begin{table}[p]
\centering
\caption{Conditional reductions from $\AT$ and protocol depth to explicit super-quadratic bounds and $\mathrm{P}\not\subseteq\mathrm{NC}^1$ (Section~\ref{sec:f6}).}
\label{tab:m-roadmap}
\scriptsize
\renewcommand{\arraystretch}{1.18}
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{} >{\raggedright\arraybackslash}p{0.98in} >{\raggedright\arraybackslash}p{1.48in} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{1.56in} @{}}
\toprule
\textbf{Stage} & \textbf{Target} & \textbf{Proved Sufficient Condition} & \textbf{Remaining Obstruction} \\
\midrule
\textbf{Stage 1} (Explicit $\omega(n^2)\to\omega(n^3)$) & Break $O(n^2)$ classical ceiling (and H\aa stad $n^{3-o(1)}$) on explicit total functions & Fixed $\varepsilon>0$: for each large $n$, $\exists$ $k$-bit $f$ with $\AT(f\diamond\XOR_B)=\widetilde{\Omega}(B^{3/2+\varepsilon}2^{k/2})\implies\AT(\mathrm{Andreev}_n)=\widetilde{\Omega}(n^{2+\varepsilon})$ (Thm.~\ref{thm:f6-andreev-trigger}); const.-$m$ $\alpha_{\mathrm{eff}}>2,3$ for $\omega(n^2),\omega(n^3)$ (Thm.~\ref{thm:f6-iterable}(a))$^*$ & Fixed-table $\widetilde{O}(n^{5/2})$ upper bound; controlling support budget $W$ (Prop.~\ref{prop:f6-budget}) or scaling Thm.~\ref{thm:f3-explicit}'s restriction mechanism \\
\addlinespace[4pt]
\textbf{Stage 2} (Double-random $d=0$) & Unconditional $\chipart^{(0)}(\KW_{f\diamond g})\ge 2^{(1/2+\varepsilon)b}$ and $\AT^{(0)}\ge 2^{b/2+\omega(\log b)}$ & Structural Dichotomy (Thm.~\ref{thm:f6-conspiracy}, Cor.~\ref{cor:f6-cross})$^\dagger$: w.h.p.\ for each binary partition of size $S\le N^a$, ruling out dense co-firing $\wedge$ wide quotient rank on one qualifying minor closes $0$-$1$; for each fixed $A>0$, w.h.p.\ for each tiling of size $S\le\sqrt{N}b^A$, some submatching with $l/\Xi\ge b^{2A+2}$ closes $\AT^{(0)}$ & Coexistence of dense co-firing ($2^{\Omega(b)}$ deg.) and $\Omega(b)$-width entanglement; controlling crossed masses $\Xi$ \\
\addlinespace[4pt]
\textbf{Stage 3} (Unrestricted coupling) & Surpass $m^{3/2}T_g$ on $\XOR_m\diamond g$, $(2+\delta)T_g$ on $g\oplus g^\dagger$, and half-width bridges & Fixed $C$, $m\to\infty$: on some $S\le C T_J$ partition, $\sum\kappa_i=o(\sqrt{m})$ or $\E\sum q_i=o(\sqrt{m})\implies\omega(m^{3/2}T_g)$; on optimal $\Pi$ with strong depth $\ge(1+\sigma)b$, $B(\Pi)\le\rho b$ (fixed $\rho<\sigma$) lifts depth (Thm.~\ref{thm:f6-unrestricted-trigger}) & Global cross-block coupling past $m^{3/2}$ and hitting-certificate boundary at $h=\lfloor m/2\rfloor$ \\
\addlinespace[4pt]
\textbf{Stage 4} (Iterable KRW $\implies\mathrm{P}\not\subseteq\mathrm{NC}^1$) & Super-logarithmic depth $D(H^{\mathrm{it}}_{N'})=\omega(\log N')$ for explicit $H^{\mathrm{it}}_{N'}\in\mathrm{P}$ & Iterated Reduction (Thm.~\ref{thm:f6-iterable}(b), Cor.~\ref{cor:f6-depth})$^\ddagger$: $\forall$ large $m$, $\forall$ nonconst.\ $g$ of arity $\le 4^m$, $\exists$ $m$-bit $f$ with $\AT(f\diamond g)\ge G(m)\AT(g)$ ($\log G(m)=\omega(\log m)$) $\implies\mathrm{P}\not\subseteq\mathrm{NC}^1$ (compatible with~\cite{KK26}) & Replacing $\Adv^+(g)$ in Thm.~\ref{thm:f4-unrestricted} by an iterable $\AT(g)$ invariant across structured inner $g$ \\
\bottomrule
\end{tabularx}
\par\vspace{5pt}
\begin{minipage}{\linewidth}
\raggedright\scriptsize\setlength{\baselineskip}{9.6pt}
$^*$Stage~1 parameters: $k=\lfloor\log(n/2)\rfloor$, $B=\lfloor n/(2k)\rfloor$, fixed order across $n$ (fixed-table product upper bound $O(kB^2\sqrt{2^k})$ restricts single-table triggers to $\varepsilon\le 1/2$; super-cubic $\AT$ exponents route via Theorem~\ref{thm:f6-iterable}(a), choosing an $m$-bit $f$ for every nonconstant inner $g$). $^{\dagger}$Stage~2: $a=1/2+\varepsilon$, $0<p<p_*$, and $0<\varepsilon<\min\{1/14,(1-2H_2(p))/6\}$; continuous submatching $(u_i,v_i)_{i=1}^l$ as in Corollary~\ref{cor:f6-cross}. Stage~3 two-block target ($g\oplus g$): Remark~\ref{rem:f6-area} yields $T_{g\oplus g}>(2+1/9)T_g$ under the high-probability event of Theorem~\ref{app:thm-area} when $T_g\le 3.15\sqrt{N}$ and an optimal binary partition has a legal slice of varying-block area $\le 10^{-33}$. $^{\ddagger}$Stage~4 protocol alternative (Corollary~\ref{cor:f6-depth}): along a $t$-layer chain, $\sum_{j=1}^t(s_j-e_j-B(\Pi_j))=\omega(t\log m)$ directly yields $D(H^{\mathrm{it}}_{N'})=\omega(\log N')$ and $\mathrm{P}\not\subseteq\mathrm{NC}^1$.
\end{minipage}
\end{table}

\clearpage
\section{Preliminaries and Notation}
\label{sec:prelim}

All logarithms $\log$ are base~$2$, while $\ln$ denotes the natural logarithm; $H_2(p)=-p\log p-(1-p)\log(1-p)$ is the binary entropy function on $[0,1]$ (with $0\log 0=0$). For $n\in\N=\{1,2,\dots\}$ we write $[n]=\{1,\dots,n\}$ (and $[0]=\emptyset$). For a Boolean function $h:\{0,1\}^n\to\{0,1\}$, let $A_h=h^{-1}(1)$ and $B_h=h^{-1}(0)$, and write $D(h)=D(\KW_h)$ and $L(h)$ for its fan-in-$2$ De Morgan formula depth and leaf-size, respectively (with constant functions having depth $0$ and leaf-size $0$ by allowing constant leaves). An \emph{oriented literal} on $[n]$ is a pair $\ell=(j,\sigma)\in[n]\times\{0,1\}$; we write $\ell\in\KW_h(x,y)$ (or say $(x,y)$ \emph{admits} $\ell$) when $x_j=1-\sigma$ and $y_j=\sigma$ (so $x_j\neq y_j$). Let $\mathcal{L}_n=[n]\times\{0,1\}$ denote the set of $2n$ oriented literals, and for $\ell=(j,\sigma)$ define the literal indicator matrices $M_\ell(x,y)=\one[x_j=1-\sigma,\; y_j=\sigma]$ on $A_h\times B_h$, with support sets $X_\ell=\{x\in A_h:x_j=1-\sigma\}$ and $Y_\ell=\{y\in B_h:y_j=\sigma\}$.

\begin{definition}[Exact Non-Negative Algebraic Tilings and $0$-$1$ Partitions]
\label{def:m-at}
Let $h:\{0,1\}^n\to\{0,1\}$ be a total Boolean function.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=2pt]
\item An \emph{exact non-negative algebraic tiling} (or \emph{$\AT$-tiling}) of size $S$ for $\KW_h$ consists of $S$ slots $a\in[S]$, each assigned an oriented literal $\ell_a\in\mathcal{L}_n$ and non-negative vectors $u_a\in\R_{\ge 0}^{A_h}$, $v_a\in\R_{\ge 0}^{B_h}$ supported on $X_{\ell_a}$ and $Y_{\ell_a}$, respectively, such that
\begin{equation}\label{eq:m-exact}
  \sum_{a=1}^S u_a(x)\,v_a(y) \;=\; 1
  \qquad\text{for all }(x,y)\in A_h\times B_h.
\end{equation}
The \emph{exact non-negative algebraic tiling complexity} $\AT(h)$ is the minimum size $S$ of an $\AT$-tiling of $\KW_h$ (with $\AT(h)=0$ when $h$ is constant, so $A_h\times B_h=\emptyset$).
\item If every $u_a\in\{0,1\}^{A_h}$ and $v_a\in\{0,1\}^{B_h}$ is Boolean, then~\eqref{eq:m-exact} states that the monochromatic literal rectangles $\supp(u_a)\times\supp(v_a)$ form an \emph{exact disjoint rectangle partition} of $A_h\times B_h$; the minimum size is $\chipart(\KW_h)$, which we also abbreviate $T_h:=\chipart(\KW_h)$.
\item Let $\mathcal{P}_{\KW}(h)$ be the polytope of \emph{exact non-negative $3$-tensor completions} $T\in\R_{\ge 0}^{A_h\times B_h\times\mathcal{L}_n}$ satisfying $T(x,y,\ell)=0$ whenever $\ell\notin\KW_h(x,y)$ and $\sum_{\ell\in\mathcal{L}_n} T(x,y,\ell)=1$ for all $(x,y)\in A_h\times B_h$. Recall that the \emph{non-negative $3$-tensor rank} $\rankp(T)$ is the minimum $S$ such that $T=\sum_{a=1}^S u_a\otimes v_a\otimes w_a$ with $u_a,v_a,w_a\ge 0$.
\item More generally, consider a bipartite promise search problem specified by ambient input sets $A,B$, a promise domain $\mathcal{D}\subseteq A\times B$, an output alphabet $\mathcal{O}$, and for each output $o\in\mathcal{O}$ a full-domain legality mask $L_o\subseteq A\times B$ (for physical literal outputs, $L_o$ enforces only the oriented bit difference on $A\times B$ without imposing extra promise constraints outside $\mathcal{D}$). A tiling of size $S$ over a field $\F$ (resp.\ over $\R_{\ge 0}$, $\{0,1\}$) assigns each slot $a\in[S]$ an output $o_a\in\mathcal{O}$ and vectors $u_a\in\F^A$, $v_a\in\F^B$ (resp.\ $\R_{\ge 0}$-valued, $\{0,1\}$-valued) satisfying $\supp(u_a)\times\supp(v_a)\subseteq L_{o_a}$ on the full product $A\times B$ and $\sum_{a=1}^S u_a(x)v_a(y)=1$ for all promised pairs $(x,y)\in\mathcal{D}$. The resulting minimum sizes are denoted $\SP_\F(\mathcal{R})$, $\AT(\mathcal{R})$, and $\chipart(\mathcal{R})$ (with $\SP_\F(h):=\SP_\F(\KW_h)$, where $\mathcal{D}=A_h\times B_h$ and $L_\ell=X_\ell\times Y_\ell$).
\end{enumerate}
\end{definition}

For a nonconstant function $h:\{0,1\}^n\to\{0,1\}$, let $\Gamma_h$ denote the bipartite \emph{sensitivity matrix} on $A_h\times B_h$ with $\Gamma_h(x,y)=\one[d_H(x,y)=1]$, and let $\lambda(h)=\|\Gamma_h\|_{\op}$ be its spectral norm. Recall that the \emph{positive} and \emph{generalized (negative-weight) adversary bounds}~\cite{HLS07} are
\[
  \Adv^+(h)
  = \max_{\Gamma\in\R_{\ge 0}^{A_h\times B_h}\setminus\{0\}}
    \frac{\|\Gamma\|_{\op}}{\max_{j\in[n]}\|\Gamma\circ D_j\|_{\op}},
  \quad
  \Adv^\pm(h)
  = \max_{\Gamma\in\R^{A_h\times B_h}\setminus\{0\}}
    \frac{\|\Gamma\|_{\op}}{\max_{j\in[n]}\|\Gamma\circ D_j\|_{\op}},
\]
where $D_j(x,y)=\one[x_j\neq y_j]$ and $\circ$ denotes the Hadamard product.

\begin{definition}[Block Composition, Coupling Restrictions, and Outer-Inner Target Cost]
\label{def:m-comp}
For $f:\{0,1\}^m\to\{0,1\}$ and $g:\{0,1\}^b\to\{0,1\}$ (with $N:=2^b$), the \emph{block composition} $f\diamond g:(\{0,1\}^b)^m\to\{0,1\}$ is defined by $(f\diamond g)(X_1,\dots,X_m)=f(g(X_1),\dots,g(X_m))$. For a legal composed input pair $(X,Y)\in A_{f\diamond g}\times B_{f\diamond g}$, we call $u=g^{\otimes m}(X)\in A_f$ and $v=g^{\otimes m}(Y)\in B_f$ the \emph{outer evaluations}; a block $i\in[m]$ is \emph{active} if $u_i\neq v_i$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=2pt]
\item In a tiling of $\KW_{f\diamond g}$, a slot $a$ outputting an inner literal inside block $i_a\in[m]$ has \emph{physical block-dependence at most $D=d+1$} if there exists a subset $J_a\subseteq[m]$ with $i_a\in J_a$ and $|J_a|\le D$ such that $u_a(X)$ depends only on $(g^{\otimes m}(X),X_{J_a})$ and $v_a(Y)$ depends only on $(g^{\otimes m}(Y),Y_{J_a})$. The minimum tiling sizes under this constraint are denoted $\AT^{(d)}(f\diamond g)$ and $\chipart^{(d)}(\KW_{f\diamond g})$.
\item At $d=0$ ($J_a=\{i_a\}$), as shown in Section~\ref{sec:f5}, block-wise constancy over inner fibers splits the tiling into outer-polarity components indexed by $\lambda=(i,\sigma)\in\mathcal{L}_m$: each nonempty non-negative slot is supported on a unique outer polarity $\lambda$ (whereas field tilings with cancellation may duplicate a slot across both polarities at factor-$2$ cost). Specifically, for an outer target matrix $C\in\R_{\ge 0}^{U\times V}$ (resp.\ $\{0,1\}^{U\times V}$, $\mathbb{K}^{U\times V}$) and inner function $g$, let $S_{\AT}(C,g)$ (resp.\ $S_{01}(C,g)$, $S_{\mathbb{K}}(C,g)$) denote the minimum number of inner-literal-supported slots $(U_a,V_a)$ with $U_a\in\R_{\ge 0}^{U\times A_g}$, $V_a\in\R_{\ge 0}^{V\times B_g}$ (resp.\ $\{0,1\}$-valued, $\mathbb{K}$-valued) satisfying
\begin{equation}\label{eq:m-target}
  \sum_{a=1}^S U_a(u,x)\,V_a(v,y) \;=\; C(u,v)
  \qquad\text{for all }(u,v)\in U\times V,\ (x,y)\in A_g\times B_g,
\end{equation}
with value $+\infty$ if no such tiling exists. We write $S_{\F_2}^{(0)}(f,g)$ for the minimum total size of a $d=0$ $\F_2$-tiling of $\KW_{f\diamond g}$ (which allows arbitrary cancellation over $\F_2$).
\end{enumerate}
\end{definition}

\begin{definition}[Universal Iterated Composition $F_{t,m}$]
\label{def:m-iter}
For integers $m\ge 2$ and $t\ge 1$, the \emph{universal $t$-fold $m$-ary iterated composition} is the explicit Boolean function
\[
  F_{t,m}:\{0,1\}^{m^t}\times\bigl(\{0,1\}^{2^m}\bigr)^t\longrightarrow\{0,1\}
\]
on $N'=m^t+t\,2^m$ input bits that interprets its second argument as $t$ truth tables $f_1,\dots,f_t:\{0,1\}^m\to\{0,1\}$ and outputs
\[
  F_{t,m}(X;f_1,\dots,f_t)
  \;=\; (f_t\diamond f_{t-1}\diamond\cdots\diamond f_1)(X).
\]
Evaluated bottom-up on a complete $m$-ary tree of height $t$ with $m^t$ leaves, $F_{t,m}$ requires $(m^t-1)/(m-1)$ table lookups of size $2^m$ and is computable in time $O(m^t\,2^m)\le O((N')^2)$ given $(t,m)$ (hence in $\mathrm{P}$ for any polynomial-time recoverable parameter sequence $(t(N'),m(N'))$ with $2^{m(N')}\le\poly(N')$, and in logspace-uniform $\mathrm{NC}^1$ whenever $m$ is a fixed constant).
\end{definition}

\needlines{14}
\input{sections/sec3-foundations-auy-separations}
\needlines{14}
\input{sections/sec4-composition-and-coupling}
\needlines{14}
\input{sections/sec5-watershed-and-double-random}
\needlines{14}
\input{sections/sec6-roadmap-to-krw}

\appendix
\needlines{14}
\input{sections/appendix-supporting-constructions}

\end{document}

%% file: sections/sec3-foundations-auy-separations.tex
\section{Foundations, Depth Equivalence, and Explicit Separations}\label{sec:f3}

An exact tiling gives two kinds of information. Its factors provide short
orthogonal witnesses for each input, while its labels constrain which
witnesses can coexist. We use the first fact to recover a formula and
to count random functions. We use the second to distinguish an exact
partition from a cover, even one with few labels per cell. The distinction
between two lower-bound goals will matter throughout. On random tables
$\AT$ exceeds every polynomial in the input length. On an explicit
monotone family we separate $\AT$ polynomially from two measures that
are linear on that family. A superquadratic bound on an explicit family
remains a goal of the program.

\subsection{Non-Negative Tensor Rank, Restrictions, and Spectral Dominance}
\label{subsec:f3-tensor}

Write $u(x)=(u_a(x))_a$ and $v(y)=(v_a(y))_a$ for the two vectors
of slot values. Exactness says $u(x)^\top v(y)=1$ on $A_h\times B_h$.
For a restriction to an arbitrary set $U$ of inputs we impose the
same identity on $(A_h\cap U)\times(B_h\cap U)$, keeping the original
literal tests. Write $T_{h|_U}$ for the resulting Boolean cost.

\begin{theorem}[Tensor characterization and comparison]\label{thm:f3-tensor}
For every total Boolean function $h$,
\begin{align*}
 \AT(h)&=\min_{T\in\mathcal P_{\KW}(h)}\rankp(T)
 =\min_{\substack{\sum_\ell W_\ell=J,\ W_\ell\ge0\\
                   \supp W_\ell\subseteq X_\ell\times Y_\ell}}
                    \sum_\ell\rankp(W_\ell),\\
 \max\{\SP_\R(h),(\Adv^\pm(h))^2\}
 &\le\AT(h)\le\chipart(\KW_h)\le L(h).
\end{align*}
Here $J$ is all ones and the empty relation has cost and adversary
value zero. Under any restriction $\rho$,
$\AT(h|_\rho)\le\AT(h)$ and $\chipart(\KW_{h|_\rho})\le\chipart(\KW_h)$.
The inequalities also hold for substitution of literals and constants,
allowing repeated variables.
\end{theorem}

\begin{proof}
From slots form $T=\sum_a u_a\otimes v_a\otimes e_{\ell_a}$ and
group the matrices $u_av_a^\top$ by label to obtain $W_\ell$.
Conversely, in a non-negative decomposition of a completion discard
zero terms. For each $u\otimes v\otimes w$ choose any $\ell\in\supp w$.
Every cell of $\supp u\times\supp v$ has positive $\ell$-entry in $T$,
so the slot $(\|w\|_1u,v)$ is legal there. Summing these products
sums the last mode of $T$, giving $J$. Likewise every non-negative
rank-one term of $W_\ell$ is supported on its legal rectangle.
This proves both minima. Restricting the two sets of inputs preserves
all surviving products. Under substitution pull each factor back to
the new inputs, discard slots testing constants and reverse the
orientation for a complemented variable. These operations preserve
Boolean factors as well.

Allowing signs gives the real span-program bound. To see the
correspondence directly, use the vectors $(v_a(y))_{y\in B_h}$
as input vectors available when Alice's literal test holds, with
target the all-ones vector. On positive inputs the $u_a(x)$
represent the target. On a negative input $y$ every available vector
vanishes at coordinate $y$. Conversely, in a span program take
coefficients representing the target on each positive input and
on each negative input evaluate every vector by a linear functional
vanishing on the available span and taking value one on the target.
Such a functional exists by extending a basis of that span. The
resulting signed factors have the required masks and identity.
Free vectors, if present, can first be quotiented out.

Boolean factors are non-negative. A formula yields a partition by
descending at each OR
to the first child true on Alice's input and at each AND to the first
child false on Bob's. Each decision restricts just one side, preserving
the two output values. A reached leaf supplies a legal literal.

For the spectral bound take a nonzero real adversary matrix $\Gamma$
and unit vectors $p,q$ with $p^\top\Gamma q=\|\Gamma\|_{\op}$.
Write $\gamma=\max_i\|\Gamma\circ D_i\|_{\op}>0$ and let slot $a$
test coordinate $i_a$. For $S$ slots, legality and exactness give
\begin{align*}
 \|\Gamma\|_{\op}
 &=\sum_a(p\circ u_a)^\top(\Gamma\circ D_{i_a})(q\circ v_a)\\
 &\le\gamma\sum_a\|p\circ u_a\|_2\|q\circ v_a\|_2
 \le\gamma\sqrt{S\sum_{x,y}p_x^2q_y^2
                        \sum_a(u_a(x)v_a(y))^2}.
\end{align*}
The inner sum is at most one since its unsquared terms are
non-negative and sum to one. Maximizing the ratio proves the claim.
In particular $\lambda(h)\le\Adv^+(h)\le\Adv^\pm(h)$ since each
coordinate mask of the sensitivity matrix is a partial matching.
\end{proof}

\subsection{Continuous AUY Equivalence and Per-Cell Label Complexity}
\label{subsec:f3-auy}

The classical AUY argument~\cite{AUY83} exploits disjointness. For
continuous tilings the projection onto a witness space supplies a
different way to recover depth.

\begin{theorem}[Unconditional continuous AUY]\label{thm:f3-auy}
For every total $h$,
\[
 \log\max\{1,\AT(h)\}\le D(h)\le O\bigl(\log^2(\AT(h)+1)\bigr).
\]
\end{theorem}
\begin{proof}
Constants have depth zero. Otherwise $1\le S=\AT(h)\le L(h)\le2^{D(h)}$
by Theorem~\ref{thm:f3-tensor} and binary branching. Normalize each
nonzero slot by dividing $u_a$ by its maximum and multiplying $v_a$
by the same number. Both factors then lie in $[0,1]$ since every
product is at most one. Put $d=S+1$ and append $1,-1$ to the
respective factor vectors to get
$p_x=(u(x),1)$ and $n_y=(v(y),-1)$ in $\R^d$. Their squared norms
are at most $d$ and $p_x^\top n_y=0$ for every pair.
Let $P$ project orthogonally onto the span of all $p_x$.

On input $t$ let $E$ be the diagonal projection retaining the last
coordinate and the slots legal for Alice at $t$. Put $A=EPE$,
$e=e_d$. Then $0\preceq A\preceq I$. If $h(t)=1$, $Ap_t=p_t$, so
$1=p_t^\top A^k e\le\sqrt d\,\|A^k e\|_2$ for every $k\ge1$.
If $h(t)=0$, then $En_t=-e$ and $Pn_t=0$. As $EA=AE=A$,
\[
 \|A^ke\|_2^2\le d\|A^k E(I-P)\|_{\op}^2
 =d\|A^{2k}-A^{2k+1}\|_{\op}\le\frac{d}{2k+1}.
\]
The equality multiplies the operator by its transpose. The inequality
uses $(2k+1)z^{2k}\le\sum_{j=0}^{2k}z^j$ on $[0,1]$.
Thus for $q=\lceil\log(8d^2)\rceil$ and $2k=2^q$ the last diagonal
entry of $A^{2^q}$ is at least $1/d$ or at most $1/(8d)$, respectively.

Hardwire $P$ rounded to $B=\lceil\log(16d^2\,3^{q+1})\rceil$
fractional bits. Apply the masks and square $q$ times, rounding to
$B$ places after each exact square. Each rounding costs at most
$\epsilon=d2^{-B}$ in operator norm by the Frobenius bound. The
error $\eta_j$ relative to $A^{2^j}$ satisfies $\eta_0\le\epsilon$
and $\eta_{j+1}\le 2\eta_j+\eta_j^2+\epsilon$. Inductively
$\eta_j\le(3^{j+1}-1)\epsilon/2<1/(8d)$ for $j\le q$,
so comparison with $1/(2d)$ decides $h$.

Each entry has magnitude below two. Each dot product uses $O(\log d)$
bits including signs, the $2B$ fractional places and guard bits for
the sum of $d$ products. Generate shifted partial products in parallel,
summing positive and negative contributions separately. In each layer
a full adder at each bit turns three words into two (sum and shifted
carry) in constant fan-in-two depth. After $O(\log d)$ layers a
ripple addition, subtraction and rounding also take $O(\log d)$
depth. The final comparison uses a hardwired integer threshold at
this precision. Unfolding the circuit and pushing negations to leaves
gives De Morgan depth $O(\log^2 d)$.
\end{proof}

To control the \emph{mass} on an outer label we need a quantitative
version of the witness argument. We give two precisions of the same
code. Throughout, a random table has independent
fair bits, and $N=2^b$ for a $b$-bit table. For a nonempty product domain
write $\alpha_a,\beta_a$ for the means of the two factors under the
respective uniform laws and set $R=\sum_a\sqrt{\alpha_a\beta_a}$.
Exactness gives $\sum_a\alpha_a\beta_a=1$, hence $1\le R\le\sqrt s$
for $s$ slots. The same identities hold for any product law.

\begin{lemma}[Area and size under vertex deletion]\label{lem:f3-area}
Fix $0\le\delta<1/2$. Except with probability $2^{-\Omega_\delta(N)}$
over $g$, every set $U$ of at least $(1-\delta)N$ inputs meets both
colors, and every continuous tiling of $g|_U$ with $s$ slots satisfies
\begin{equation}\label{eq:f3-area}
 sR^2\ge c_\delta N/b,\qquad s^2\log(2b)\ge c_\delta N
\end{equation}
for some $c_\delta>0$. The same event works for $\neg g$.
\end{lemma}

\begin{proof}
For $0\le p\le1/2$ a Hamming ball of radius $pN$ has size at most
$2^{NH_2(p)}$, since under independent Bernoulli-$p$ errors each
pattern in it has probability at least $2^{-NH_2(p)}$. This excludes
monochromatic restrictions by using the two constant centers.
Transposition and reversing labels treat $\neg g$. Assume $1\le s\le N$,
as larger $s$ suffice. Put $\epsilon=(1/2-\delta)/6$ and $d=s+1$.
Zero out unused factors and scale each other pair reciprocally so
both means are $\sqrt{\alpha_a\beta_a}$. Append $1,-1$ as above,
obtaining orthogonal families $u_x,v_y$ of mean $\ell_1$ norm $1+R$.
Retain vectors of norm at most $L=\lceil(1+R)/\epsilon\rceil$ in
$\ell_1$, losing at most an $\epsilon$ fraction on each side.
Let $P$ project onto the retained row span.

\emph{A discrete record.}
Fix $\tau\in\{1,1/b\}$. Round a retained vector $z$ toward zero
in multiples of $\tau/L$ to get $q(z)$ with
$\|z-q(z)\|_2^2\le(\tau/L)\|z\|_1\le\tau$.
There are at most $\binom{2d+m}{m}$ such vectors for
$m=\lfloor L^2/\tau\rfloor$, by counting non-negative integer
multiplicities of signed unit increments with total at most $m$.
Record $n_0=\lceil4d/\epsilon\rceil$ rounded rows with sum of outer
products $A$ such that
$u_x^\top(\tau I+A)^{-1}u_x\le4$ except on an $\epsilon$ fraction
of retained rows. Indeed sample the list and one extra rounded row
$q$ independently and uniformly from the retained row indices.
For $\alpha=q^\top(\tau I+A)^{-1}q$ and $A'=A+qq^\top$,
\[
 \E\frac{\alpha}{1+\alpha}
 =\E q^\top(\tau I+A')^{-1}q
 =\frac{\E\operatorname{tr}((\tau I+A')^{-1}A')}{n_0+1}
 \le\frac{d}{n_0+1}.
\]
The inverse applied to $q$ is $(\tau I+A)^{-1}q/(1+\alpha)$,
and the second equality uses exchangeability. Some list therefore
has $\alpha\le1$ except on the allowed fraction. Rounding adds at most
one in the induced norm. Record a column list giving $B$ analogously.

\emph{A decoder independent of the table.}
Minimize over real matrices the quadratic
\[
 \mathcal E(Z)=\tau\|Z\|_F^2+\|A^{1/2}(Z-I)\|_F^2+\|ZB^{1/2}\|_F^2 .
\]
At $P$ it is at most $(d+2n_0)\tau$, by the rounding bounds and
$Pu_x=u_x$, $Pv_y=0$. Use fixed orthonormal eigenbases of $A,B$
on the left and right with eigenvalues $a_i,b_j$. In these coordinates
the unique minimizer $C$ satisfies
$\mathcal E(Z)-\mathcal E(C)=\sum_{ij}(\tau+a_i+b_j)(Z_{ij}-C_{ij})^2$
by completing squares. Decode with
\[
 \widehat P_{ij}=C_{ij}+G_{ij}/\sqrt{\tau+a_i+b_j},\qquad
 G_{ij}\ \text{independent } \mathcal N(0,\sigma^2),\quad
 \sigma^{-2}=128L^2\ln(8d/\epsilon).
\]
For analysis shift $G$ by $F_{ij}=\sqrt{\tau+a_i+b_j}(P_{ij}-C_{ij})$.
Then $\|F\|_F^2\le(d+2n_0)\tau$ and the estimate has mean $P$.
For a good row and any unit vector $e$, the variance of
$u_x^\top(\widehat P-P)e$ is
$\sigma^2\sum_{ij}(u_x)_i^2 e_j^2/(\tau+a_i+b_j)\le4\sigma^2$
in the two bases. Dropping $a_i$ instead gives the column estimate.
A Gaussian tail bound and a union bound over original coordinates
give probability at most $2d\exp(-1/(128L^2\sigma^2))=\epsilon/4$
of sup norm error above $1/(4L)$ on either type of good vector.
By Markov's inequality, with probability at least $1/2$ at most
another $\epsilon$ fraction on each side fails.

At input $t$ allow all $u,v$ with the respective legal masks,
last entries $1,-1$, and $\ell_1$ norms at most $L$. Always
$u^\top v=-1$. Predict one if some allowed $u$ satisfies
$u^\top\widehat P v\le-1/2$ for every allowed $v$. These compact
optimizations are continuous in the matrix before thresholding.
A surviving row $u_t$ gives at most $-1+1/4$ against every $v$,
while a surviving column $v_t$ gives at least $-1/4$ against every
$u$. Thus the shifted law attains at most $pN$ errors with probability
at least $1/2$, where $p=\delta+3\epsilon<1/2$. Under the centered
law the same success probability is at least
$\exp(-\|F\|_F^2/\sigma^2)/4$. Indeed the likelihood ratio
$\exp((\langle F,G\rangle-\|F\|_F^2/2)/\sigma^2)$ has second moment
$\exp(\|F\|_F^2/\sigma^2)$ by completing the Gaussian square, so
Cauchy--Schwarz applies.

\emph{Counting.}
For fixed $s,L,\tau$ and any draw, each record including the labels
decodes within $pN$ of at most $2^{NH_2(p)}$ tables. Average over
the centered draw, sum over records and divide by the success bound.
The logarithm of the number of encodable tables is at most
\[
 NH_2(p)+s\log(2b)+O_\delta\left(
 d\log\binom{2d+m}{m}+d\tau L^2\log(2d)\right).
\]
For $\tau=1$, listing the increments costs $O_\delta(bR^2)$ per
vector. For $\tau=1/b$, $m=O_\delta(bd)$ and
$\binom{2d+m}{2d}\le(e(2d+m)/(2d))^{2d}$. The excess over
$NH_2(p)$ is thus $O_\delta(bsR^2)$ or $O_\delta(s^2\log(2b))$,
respectively. For a violation of either bound in~\eqref{eq:f3-area}
use the corresponding precision and take $c_\delta$ sufficiently
small. Since $L=O_\delta(\sqrt N)$, summing over the polynomially
many records of parameters $s,L,\tau$ leaves exponentially small
failure probability. No description of $U$ is needed.
\end{proof}

\begin{theorem}[Per-cell label-count AUY and label masses]\label{thm:f3-cell-auy}
Suppose $R_0$ single-literal rectangles cover $\KW_f$ for a nonconstant
$m$-bit $f$, with at most $K$ distinct labels at each cell. Overlap
within a label is unrestricted. Truncate $K$ to $\min\{K,m,R_0\}$.
Then
\[
 D(f)\le O\bigl(K\log(eR_0/K)\log(2R_0)\bigr).
\]
For random $f$, except with probability $2^{-\Omega(2^m)}$, every
such cover simultaneously satisfies
$R_0\ge\max\{2m,2^{\Omega(\sqrt{m/K})}\}$.

For independent random $b$-bit $f,g$ ($m=b$), except with probability
$2^{-\Omega(N)}$, the following holds for every exact non-negative
$d=0$ tiling of $f\diamond g$ of size $S$. Write $C_\lambda(u,v)$
for the total mass of outer literal $\lambda$ at $(u,v)$ and put
$L_0=\log(2+Cb^3(1+S^2/N))$. For suitable absolute $C,c>0$, if
$L_0\le c\sqrt b$, a single outer cell has $\Omega(b/L_0^2)$ different
labels each of mass at least $2^{-O(L_0^2)}$. In particular, for
$S\le\sqrt N\,\poly(b)$ the same cell carries
$\Omega(b/\log^2 b)$ labels of mass at least $2^{-O(\log^2 b)}$,
with constants depending only on the fixed polynomial budget.
\end{theorem}

\begin{proof}
\emph{Counting intersections.}
Write the rectangles as $A_a\times B_a$. In the public rectangle
$U\times V$ of remaining inputs, count all subsets $I\subseteq[R_0]$
whose labels are distinct and for which
$U\cap\bigcap_{a\in I}A_a$ and $V\cap\bigcap_{a\in I}B_a$ are
nonempty. These witnesses form a common cell, so $|I|\le K$.
The count $P$ includes the empty set and distinguishes index sets
even if their intersections coincide.

Alice sends an index $a$ with $u\in A_a$ if intersecting $U$ with
$A_a$ leaves at most $3P/4$ sets. If she skips, Bob tries the
analogous step for $v$. Use public tie breaking and restart after
each reduction. If both skip, consider any actual hit $a$ of label
$\lambda$. More than $P/2$ sets survive imposing both sides of $a$.
Among these, sets without label $\lambda$ inject by adjoining $a$
into the counted sets with that label. Thus more than $P/4$ counted
sets contain $\lambda$. Fewer than $4K$ labels can have this
property since the sum of all incidences is at most $KP$. Alice
sends her bits at their coordinates and Bob reports a disagreement,
which exists by the hit. Alice's bit fixes its orientation.

The last exchange costs $O(K)$ bits. Each reduction costs
$O(\log(2R_0))$, and initially
$P\le\sum_{j\le K}\binom{R_0}j\le(eR_0/K)^K$ by weighting the
binomial expansion by $(K/R_0)^j$. A protocol gives a formula of
the same depth by taking OR at Alice nodes, AND at Bob nodes and
the output literal at leaves. Induction gives one on the current
rows and zero on the current columns (prune unreachable branches).
This proves the upper bound. A depth-$t$ formula can be specified
by $O(2^t\log(2m))$ bits by marking nodes of a complete binary
tree. For $t=\lfloor m/2\rfloor$ this is $o(2^m)$, so random $f$
has $D(f)>t$ except with probability $2^{-\Omega(2^m)}$. Each
oriented literal is forced on one of its $2^{m-1}$ disjoint cube
edges except with probability $(3/4)^{2^{m-1}}$. A union bound
gives $R_0\ge2m$ and absorbs the factor two in $\log(2R_0)$.
Both random events depend on $f$ alone.

\emph{From physical slots to outer rectangles.}
Assume this event for $f$ and Lemma~\ref{lem:f3-area} at $\delta=0$
for $g$. Fix $u\in A_f,v\in B_f$. At $d=0$ the sum for output block
$i$ depends only on its physical pair once $u,v$ are fixed. Varying
that pair alone in the exact identity shows the sum is constant.
If $u_i=v_i$, equal physical inputs make it zero. Consequently in
any nonzero slot the sets of possible outer bits on its two positive
supports are disjoint, since the two witnesses could be combined.
They are opposite singletons, assigning a unique outer literal
$\lambda=(i,\sigma)$ to the slot. This defines $C_\lambda$ as the
corresponding group sum, with $\sum_\lambda C_\lambda=J$.

Average the two factors of slot $a$ separately over the appropriate
inner fibers at $u,v$, giving $F_a(u,v)=\alpha_a(u)\beta_a(v)$.
Then $\sum_{a\in\lambda}F_a=C_\lambda$. At a cell with $C_\lambda>0$,
dividing the products in this group by $C_\lambda$ gives a scalar
tiling of $g$ or $\neg g$. For group size $s_\lambda$, applying
\eqref{eq:f3-area} and summing at this cell yields
\[
 \sum_a\sqrt{F_a}\ \ge\
 \sqrt{c_0N/b}\sum_{\lambda:C_\lambda>0}\sqrt{C_\lambda/s_\lambda}
 \ \ge\ W:=\sqrt{c_0N/(bS)} .
\]
Discarding $F_a<\tau=W^2/(4S^2)$ loses at most $W/2$. Since
$\sum_a F_a=1$, Cauchy--Schwarz leaves at least $T=W^2/4$ slots
with $F_a\ge\tau$ at every cell.

Normalize each nonzero outer product to factors in $[0,1]$ as in
Theorem~\ref{thm:f3-auy}. For each $j\ge0$ take the rectangle
\[
 2^{-j-1}<\alpha_a(u)\le2^{-j},\qquad \beta_a(v)\ge2^j\tau .
\]
These cover $F_a\ge\tau$, lie in $F_a\ge\tau/2$ and retain the
label. There are $O(b)$ nonempty rectangles per slot since
$L_0\le c\sqrt b$ implies $\log S=O(b)$ and $\log(1/\tau)=O(b)$.
Sample $M=\lceil(2b+4)(\ln2)S/T\rceil$ slots independently with
replacement, keeping all their rectangles. A given cell is missed
with probability at most $\exp(-MT/S)\le2^{-2b-4}$.
With probability at least $15/16$ we have a cover of size
$O(bM)\le Cb^3(1+S^2/N)$ for a large enough $C$.

\emph{Keeping the masses on one cell.}
Put $k=\lfloor c' b/L_0^2\rfloor$. Choose $c'$ small enough that
the cover lower bound with $K\le2k$ would force $\log R_0>L_0$,
then $c$ small enough that $k\ge2$. Every successful cover has a
cell with at least $2k$ labels. For any cell, one draw hits label
$\lambda$ there with probability at most $2C_\lambda/(S\tau)$,
since each hit uses a slot of mass at least $\tau/2$. Call the
label light there if
\[
 C_\lambda<\mu:=\frac{S\tau}{4bM}\,2^{-(2b+5)/k}.
\]
Hitting $k$ distinct light labels requires distinct draw positions.
A union bound over cells, label sets and assignments of positions
bounds the probability by
$2^{2b}\binom{2b}{k}(2M\mu/(S\tau))^k\le1/32$.
Thus some successful cover has fewer than $k$ light labels at
every cell. At its cell with at least $2k$ labels, at least $k$
have mass at least $\mu$. Finally $S\tau=c_0N/(4bS^2)$ gives
$\log(1/\mu)=O(L_0+b/k)=O(L_0^2)$, as required.
\end{proof}

At a fixed pair of outer inputs all labels share one unit of mass.
The triple-conspiracy argument in the roadmap uses the fact that
many labels receive a quantitative share at the same pair.

\subsection{Single-Function Partitions, Sorted Bases, and Deletion Thresholds}
\label{subsec:f3-single}

Deleting a vertex removes a whole row or column. Deleting a pair
allows just one cell to lose mass. For $0<\delta<1/2$ let
$P_\delta^{01}(g)$ and $P_\delta^+(g)$ be the least counts of
legal Boolean and non-negative slots, respectively, whose sum lies
in $[0,1]$ everywhere on $A_g\times B_g$ and equals one on at
least a $1-\delta$ fraction of cells.

\begin{theorem}[Sorted bases and the two deletion models]\label{thm:f3-single}
For a uniform $b$-bit $g$, $N=2^b$, and fixed $0\le\delta<1/2$,
except with probability $2^{-\Omega_\delta(N^{9/10})}$,
\begin{align*}
 T_g&\ge (2\sqrt2-O(bN^{-1/10}))\sqrt N,\\
 \min_{|U|\ge(1-\delta)N}T_{g|_U}
 &\ge\bigl(2\sqrt2\sqrt{1-H_2(\delta)}-o(1)\bigr)\sqrt N .
\end{align*}
On the same event, simultaneously for every $0<\eta<1/2$,
\begin{align*}
 P_\eta^{01}(g)&\ge\Omega\bigl(\min\{\sqrt N,1/\eta\}\bigr),\\
 P_\eta^+(g)&\ge\Omega\bigl(\min\{\sqrt{N/\log(2b)},1/\eta\}\bigr),\\
 P_\eta^+(g)&\le P_\eta^{01}(g)\le O\bigl(\min\{b\sqrt N,1/\eta\}\bigr).
\end{align*}
Thus either pair cost is $\widetilde\Theta(\min\{\sqrt N,1/\eta\})$,
up to factors polynomial in $b$.
\end{theorem}

\begin{proof}
\emph{One basis for all thresholds.}
Use the binary descriptions below, with a fixed number of bits for
the decoding rule and side, and $O(b)$ bits per integer bounded by
$N^{O(1)}$. Except on a fraction at most $2^{1-\xi}$ of all tables,
no description of length below $N-\xi$ decodes $g$, by counting
binary strings. Take $\xi=N^{9/10}$, $\theta=N^{-1/5}$ and
$\zeta=\sqrt\theta$. Work on this event for large $b$.
For any allowed $U$ a monochromatic restriction would encode $g$
by one color and at most $\delta N$ corrections, using
$NH_2(\delta)+O(b)$ bits by the Hamming ball bound. We may assume
a partition of the restricted domain with $s\le3\sqrt N$ slots.

On the two sides $A=A_g\cap U$, $B=B_g\cap U$ write the incidences
as binary rows $u(x),v(y)$ and append a one to each. The two families
are orthogonal over $\F_2$ by exactness. Call a slot heavy on a side
if its incidence density there is at least $\theta$. With $h_A,h_B$
the two heavy counts, $\sum_a\alpha_a\beta_a=1$ gives
$h_A+h_B\le s+\theta^{-2}$. Discard on each side the rows with
more than $s\zeta$ light ones. Their fraction is at most $\zeta$
by the mean bound $s\theta$. The remaining augmented ranks satisfy
$k_A+k_B\le s+1$ by orthogonality.

Fix side $I$ and write $h=h_I$. At every cube point $z$ let $c(z)$
be the fraction of its $h$ heavy slots legal on this side, or zero
if $h=0$. Scan retained rows in increasing order of $c$, breaking
ties lexicographically, and accept each row that increases rank.
For every $t\in[0,1]$ the accepted prefix of cost at most $t$ spans
every retained row in $D_t=\{z:c(z)\le t\}$, since each rejected
row was already spanned. If the accepted inputs are $z_j$, put
\[
 C_I(t)=h\sum_{j:c(z_j)\le t}c(z_j).
\]
Send the labels, heavy mask, $\lfloor th\rfloor$, prefix length and
names of its inputs. Send each light support by its index among
subsets of $[s]$ of size at most $s\zeta$, and only the legal heavy
bits, costing $C_I(t)$ bits in total for the latter. Apart from those
bits the cost is $O(b(s+1))+s(s+1)H_2(\zeta)$, including rounding.

At $z\in D_t$ predict color $I$ if the prefix span contains a vector
with last entry one and legal support elsewhere. Retained inputs of
color $I$ pass. Any opposite input in $U$, even a discarded one,
has an augmented row orthogonal to this span, yet its dot product
with such a vector would be one since legal supports at $z$ are
disjoint. Thus for \emph{all} thresholds the possible errors lie
in the same set of at most $(\delta+\zeta)N$ deleted or discarded
inputs. If $h=0$, taking $t=1$ and correcting these errors costs
at most $NH_2(\delta+\zeta)+o(N)$ bits in all, a contradiction.

\emph{Integrating the full table.}
For $U$ the full cube, transmit actual errors in $D_t$ by a Hamming
ball index of cost at most $NH_2(\zeta)+1$ and the raw table outside
$D_t$. Incompressibility forces, for every $t$,
\[
 C_I(t)\ge |D_t|-\Delta,\qquad
 \Delta=\xi+(N+s(s+1))H_2(\zeta)+O(b(s+1))=O(bN^{9/10}),
\]
using $H_2(z)\le z\log(e/z)$. Each literal is legal on half the
cube, so $\sum_z c(z)=N/2$. Since the prefixes use a single basis,
\[
 \frac{hk_I}{4}\ge h\sum_j c(z_j)(1-c(z_j))
 =\int_0^1 C_I(t)\,dt\ge\sum_z(1-c(z))-\Delta=N/2-\Delta .
\]
Cauchy--Schwarz now gives
\begin{equation}\label{eq:f3-basis}
 (s+N^{2/5})(s+1)\ge
 \bigl(\sqrt{h_Ak_A}+\sqrt{h_Bk_B}\bigr)^2\ge 8N-16\Delta .
\end{equation}
Taking square roots proves the first bound.

\emph{Nonuniform deletion.}
For $\delta>0$, partition the full cube into layers $hc(z)=j$,
of sizes $n_j$, omitting empty layers. Let $d_j$ be the fraction
of possible errors in layer $j$, capped at $1/2$. Then
$\sum_j n_jd_j\le(\delta+\zeta)N$. In each layer inside $D_t$,
send the actual error count and the index of the error set if
at most half are wrong, or the raw layer otherwise. Since
$\binom{n}{k}\le2^{nH_2(k/n)}$ by the binomial expansion, the
layer costs at most $n_jH_2(d_j)+O(b)$ bits. There are at most
$s+1$ layers. Enlarging the absolute constant in $\Delta$ gives
\[
 C_I(t)\ge \sum_{j:j/h\le t}n_j(1-H_2(d_j))-\Delta .
\]
Integrate against a unit atom at one plus $t^{-2}\,dt$ on $[\tau,1]$,
where $\tau=N^{-1/20}$. Its tail at $u$ is $1/\max(u,\tau)$,
so each accepted row contributes at most $h$. For
$x_j=\max(j/h,\tau)$ we obtain
\[
 hk_I\ge\sum_j n_j\frac{1-H_2(d_j)}{x_j}-\Delta/\tau,
 \qquad N^{-1}\sum_j n_jx_j\le1/2+\tau .
\]
For $a\ge0$ the minimum of $1-H_2(d)+ad$ on $[0,1/2]$ is
$F(a)=1-\log(1+2^{-a})$ at $d=(1+2^a)^{-1}$ by differentiation.
For $\mu>0$,
\[
 \frac{1-H_2(d)}x\ge\frac{F(\mu x)}x-\mu d,\qquad
 \frac{F(\mu x)}x=\mu\int_0^1\frac{dt}{1+2^{\mu xt}} .
\]
The integral decreases and is convex in $x\ge0$, since
$(1+e^z)^{-1}$ has second derivative $e^z(e^z-1)/(1+e^z)^3$
for $z\ge0$. Jensen's inequality therefore gives
\[
 \frac{hk_I}{N}\ge
 \frac{F(\mu(1/2+\tau))}{1/2+\tau}
 -\mu(\delta+\zeta)-\frac{\Delta}{N\tau}
 =2F(\mu/2)-\mu\delta-o(1).
\]
Taking $\mu=2\log((1-\delta)/\delta)$ gives $2(1-H_2(\delta))-o(1)$.
Combining the two sides as in~\eqref{eq:f3-basis} proves the
vertex bound without any uniformity assumption on the deleted set.

\emph{Pair deletion.}
Use the vertex bound also at $\delta=1/4$, and
Lemma~\ref{lem:f3-area} there. For a candidate with $S$ slots let
$F$ be $J$ minus their sum. Then $\rank F\le S+1$ and the number
$D$ of its nonzeros is at most $\eta N^2/4$. Any matching of size
$\nu>0$ in its support gives a square submatrix with nonzero diagonal.
On these indices join two whenever either cross entry is nonzero.
There are at most $D-\nu$ edges. Taking vertices preceding all their
neighbors in a uniform random order gives an independent set of
expected size $\sum_i(1+\deg i)^{-1}\ge\nu^2/(2D)$ by Cauchy--Schwarz.
Its diagonal submatrix has full rank, so $\nu^2\le2(S+1)D$.
If $S+1\le1/(32\eta)$, deleting both endpoints of a maximum matching
removes at most $N/4$ vertices and leaves an exact tiling, since
no uncovered edge could remain. The two vertex bounds apply.
Otherwise $S\ge1$ gives $S>1/(64\eta)$. This works for all $\eta$
on the same event.

For the upper bound split $x=(a,c)$, $y=(a',c')$ into halves of
lengths $p=\lfloor b/2\rfloor$ and $q=b-p$. If $g(a,c')=1$,
partition by $a$ and the first difference of $a,a'$. Once $a$ is
specified the remaining tests concern Bob alone. If $g(a,c')=0$,
partition by $c'$ and the first difference of $c,c'$, leaving tests
on Alice alone. The differences exist since $g(x)=1$, $g(y)=0$.
This gives $p2^p+q2^q=O(b\sqrt N)$ rectangles.
Also $|A_g|,|B_g|\ge N/4$ on our event, since otherwise a
monochromatic restriction survives deletion of $N/4$ vertices.
Take $k=\min\{b,\lceil\log(4/(3\eta))\rceil\}$. Partition pairs
differing in the first $k$ bits by first difference, common prefix
and orientation, using $\sum_{j=1}^k2^j=O(1/\eta)$ rectangles.
If $k=b$ no cells remain. Otherwise each prefix class leaves at most
$(N/2^k)^2/4$ cells, so the missed fraction is at most
$(4/3)2^{-k}\le\eta$ since $|A_g||B_g|\ge3N^2/16$.
\end{proof}

\begin{remark}[Small separation between partitions and formulas]\label{rem:f3-finite}
The four-bit table $h=\mathtt{0x1bd8}$ separates
partitions from formulas. With bit $z$ giving $h(z)$, one has
$\AT(h)=T_h=8<10=L(h)$. Here is a small certificate. Write each
set of inputs as a string of hexadecimal digits. In increasing bit
order from the least significant, taking Bob's bit $0,1$ in turn,
the eight rectangles (rows/columns) are
\[
 \mathtt{379b/2a},\ \mathtt{468c/5d},\ \mathtt{37/015d},\
 \mathtt{8c/2aef},\ \mathtt{46/012a},\ \mathtt{9b/5def},\
 \mathtt{89bc/01},\ \mathtt{3467/ef}.
\]
They partition the $8$-by-$8$ domain, and each contains a sensitive
edge forcing its literal. To reproduce the leaf count, enumerate
formulas with literal leaves. Start $E_1$ with the eight literal
masks. For $j=2,\ldots,10$ take all bitwise
ANDs and ORs of $E_i$ with $E_{j-i}$ for $1\le i\le j/2$, deleting
all previously seen masks. Splitting a minimum formula at its root
justifies the recurrence (constants can be simplified away).
The successive sizes including $E_1$ are
$8,50,256,940,2048,5248,8672,11768,10592,11536$, with
$\mathtt{1bd8}$ first in $E_{10}$.
\end{remark}

\subsection{Explicit Monotone Separations and Fixed-Degree SoS Collapse}
\label{subsec:f3-explicit}

The next construction uses a random table only to
choose a restriction in the lower bound. Supplying the table as
input makes the entire family uniform. The key to the separation
is that a signed representation can compare two tables at an address
assembled from opposite sides of the input matrix.

\begin{theorem}[Explicit polynomial separation]\label{thm:f3-explicit}
There is a logspace-uniform family of total monotone $n$-bit functions
$H_n\in\mathrm{NC}^1$ with every variable essential and
\[
 \max\{\SP_\R(H_n),(\Adv^\pm(H_n))^2\}=\Theta(n),\qquad
 \AT(H_n)=\Omega\left(\frac{n^{5/4}}{\log^2 n}\right).
\]
\end{theorem}
\begin{proof}
\emph{A hard restriction.}
For every sufficiently large $m$, put $M=2^m$ and fix one
nonconstant $m$-bit $f$ satisfying Lemma~\ref{lem:f3-area} with
$\delta=0$. We claim that for every integer $k\ge1$,
\begin{equation}\label{eq:f3-parity}
 \AT(f\diamond\XOR_k)\ge (c_0/27)^{1/2}k^{3/2}\sqrt{M/m}.
\end{equation}
In each block independently draw a uniform odd string and flip a
uniform coordinate to obtain an even string. Use this common pair
on both sides to represent outer bits one and zero. A physical
slot of an $S$-slot tiling can survive only if its tested coordinate
is flipped. In that case it gives a single outer literal, with the
orientation determined by the pair. Counting even empty slots on
this event gives a restricted tiling with $\E s=S/k$.

Let $\alpha_a,\beta_a$ be the two means for slot $a$ when uniform
positive and negative outer inputs, respectively, are lifted by
independent uniform strings of the required parities. Conditional
on flipping slot $a$'s coordinate, every fixed outer input still
has this marginal lift law because flipping a fixed bit bijects
the parity classes. Thus the two restricted means have conditional
expectations $\alpha_a,\beta_a$. By Cauchy--Schwarz their geometric
mean has conditional expectation at most $\sqrt{\alpha_a\beta_a}$.
Taking the two original lifts independently gives
$\sum_a\alpha_a\beta_a=1$, so the area parameter of the restriction
satisfies $\E R\le\sum_a\sqrt{\alpha_a\beta_a}/k\le\sqrt S/k$.
Markov's inequality gives one restriction with both $s\le3S/k$
and $R\le3\sqrt S/k$. Now
$c_0 M/m\le sR^2\le27S^2/k^3$, proving~\eqref{eq:f3-parity}.

\emph{Comparison bounds.}
A convenient upper certificate for the adversary square consists
of real vectors $a_i(x),b_i(y)$ satisfying
\[
 \sum_{i:x_i\ne y_i}\langle a_i(x),b_i(y)\rangle=1,\qquad
 \sum_i\|a_i(x)\|_2^2\le A,\qquad \sum_i\|b_i(y)\|_2^2\le B.
\]
It gives $(\Adv^\pm)^2\le AB$. Indeed normalize
$\max_i\|\Gamma\circ D_i\|_{\op}=1$ and insert the identity into
$p^\top\Gamma q$ for unit top singular vectors. Applying the norm
bound for each coordinate mask and then Cauchy--Schwarz gives
\[
 \|\Gamma\|_{\op}\le\sum_{i,j}
 \|(p_xa_{ij}(x))_x\|_2\|(q_yb_{ij}(y))_y\|_2\le\sqrt{AB}.
\]
A depth-$t$ decision tree has
$A=B=t$ by using a visit indicator for each query node in the
vector of its coordinate. Only the first diverging query contributes.
In particular the adversary square is at most $n^2$ on $n$ bits.

Product bounds $AB$ add at an AND. Rescale each child's vectors
reciprocally to give column bound one, concatenate row vectors,
and keep only the first rejecting child's column vectors, padding
with zeros. At an OR normalize row bounds, selecting the first
accepting child on the row side. Each selected child sees opposite
outputs, so the identities persist even on overlapping inputs.
The same selections without rescaling add signed slot counts.
A literal has both bounds one.

\emph{The address function.}
Take even $m=2p\ge4$ and $k=\lfloor\sqrt M/m\rfloor$, so
$\sqrt M/(2m)\le k\le\sqrt M/m$ since $2^{m/2}\ge m$.
Let $G(T,X)=T(a)$ for an $M$-bit table $T$ and address
$a_j=\XOR_k(X_j)$ on $m$ disjoint blocks. Fixing $T$ to the hard
table in~\eqref{eq:f3-parity} gives
$\AT(G)=\Omega(M^{5/4}/m^2)$ by Theorem~\ref{thm:f3-tensor}.
Reading all blocks and one table entry gives adversary product
bound $(mk+1)^2=O(M)$.

For the signed bound, let $(T,X)$ be positive, $(U,Y)$ negative,
with addresses $a=(a_L,a_R)$ and $b=(b_L,b_R)$. At $w=(b_L,a_R)$
use the identity
\[
 1=(1-T(w))+(T(w)-U(w))+U(w).
\]
The middle difference uses two signed slots per table location $z$,
one for each $c\in\{0,1\}$, with product
\[
 (1-2c)\one[a_R=z_R]\one[T(z)=1-c]\ \cdot\
       \one[b_L=z_L]\one[U(z)=c].
\]
Only $z=w$ contributes. Let $d_j(a',z)$ indicate that $a',z$
first differ at $j$. The first and last terms respectively are
the sums over $z\in\{0,1\}^p$ and $j\in[p]$ of the products
\begin{align*}
 &d_j(a_L,z)(1-T(z,a_R))\ \cdot\ \one[b_L=z],\\
 &\one[a_R=z]\ \cdot\ d_j(b_R,z)U(b_L,z).
\end{align*}
Whenever the desired term is nonzero, $T(a)=1$ or $U(b)=0$
forces the corresponding first difference. On each product's
support the tested block has opposite parities. For its physical
strings $x,y$ put $\sigma_l(x)=(-1)^{\sum_{t\le l}x_t}$.
Multiply the product by
\[
 \sum_{l=1}^k\sum_{c=0}^1
 \sigma_{l-1}(x)\one[x_l=1-c]\,\sigma_{l-1}(y)\one[y_l=c]
 =\frac{1-\sigma_k(x)\sigma_k(y)}2 .
\]
The sum over $c$ is half the drop of the prefix sign product.
The multiplier is one on the support and splits the term into $2k$
legal slots. Thus $\SP_\R(G)\le2M+2km2^p\le4M$.

\emph{All lengths and monotonicity.}
For $t\ge32$ choose the largest even $m$ with $M=2^m\le t/2$.
Then $t/8<M\le t/2$, $m\ge4$ and $M+mk\le M+\sqrt M<t$.
Let $F_t$ be the AND of $G$ and the OR of the remaining $t-M-mk$
bits. Fixing those bits to one retains the lower bound, and the
comparison bounds are $O(t)$. Define
\[
 H_{2t}(x,z)=
 \bigvee_{i=1}^t(x_i\wedge z_i)\ \vee\
 \left(\bigwedge_{i=1}^t(x_i\vee z_i)\ \wedge\ F_t(x)\right).
\]
A double one forces acceptance. Without one, acceptance requires
a complementary encoding, and any strict increase from it creates
a double one. This proves monotonicity. Substituting $z_i=\neg x_i$
recovers $F_t$, and the added gates charge at most $4t$ to either
comparison bound. Each bit is essential by setting its partner to
one, another pair to zero and all remaining pairs complementary.
For $H_{2t+1}$ take the AND with a fresh bit. It is essential since
$H_{2t}$ accepts the all-ones input, and fixing it to one preserves
the previous restrictions. Use OR for $n<64$. Every essential bit
forces a separate slot even with signs, by its sensitive edge.
Hence $\SP_\R(H_n)\ge n$, and $M=\Theta(n)$, $m=\Theta(\log n)$
give the stated lower bound for all sufficiently large $n$.

For uniformity, compute parities by balanced binary trees, test
each address in parallel by a balanced conjunction of literals of
the address bits, and OR the selected entries. All remaining gates
use balanced trees as well. This gives polynomial size and bounded
fan-in depth $O(\log n)$. A logspace transducer can compute $m,M,k$
by integer doubling and division ($\sqrt M=2^p$), then enumerate
gates and wires by address, block, level and position using a
constant number of $O(\log n)$-bit counters. No hard table is
part of the wiring.
\end{proof}

\paragraph{A constraint on triples of coordinates.}
Identify inputs with their supports. The threshold $\THR_2^b$ accepts
sets of size at least two and $\EXACT_1^b$ accepts singletons. Use
singleton rows and pair columns, transposing the threshold restriction
and reversing its labels. At row $\{j\}$ and column $\{i,k\}$, let
$M_i(j,k)$ be the contribution from slots labelled $(i,1)$.
Writing their number as $r_i$ gives, for $j,k\ne i$,
\begin{equation}\label{eq:f3-directed}
 \begin{aligned}
 M_i(j,k)&=u_i(j)^\top v_i(k),\qquad u_i(j),v_i(k)\in\R_{\ge0}^{r_i},\\
 M_i(j,j)&=1,\qquad M_i(j,k)+M_k(j,i)\le1\quad(j\ne k).
 \end{aligned}
\end{equation}
Indeed the diagonal cell forces $i$, and the two terms off the
diagonal are disjoint groups of non-negative contributions.

\begin{lemma}[Descent on directed pairs]\label{lem:f3-descent}
If \eqref{eq:f3-directed} holds on $n$ vertices with $r_i\le r$
for an integer $r\ge1$, then $\log n=O(r\log^2(2r))$.
\end{lemma}
\begin{proof}
Pad to dimension $r$. Every individual rank-one contribution is at
most one, so normalize the factors to $[0,1]$. Set $R=8\max\{2,r\}$
and $J=2\lceil\log(8r)\rceil+4$. On a current set $S$ maintain
upper bounds $u_{ia}(j)\le H_{ia}\le1$ for distinct $i,j\in S$,
initially all one. Define
\begin{align*}
 \beta_{ij,a}&=H_{ia}v_{ia}(j),&
 n_l(i,j)&=\#\{a:\beta_{ij,a}\ge R^{-l}\},\\
 F_t(i,j)&=\sum_{l=1}^t n_l(i,j),&
 \Phi_i&=\sum_{a=1}^r\min\{J+2,\log_R(1/H_{ia})\}.
\end{align*}
A zero bound contributes $J+2$. Since $\sum_a\beta_{ij,a}\ge1$
by the diagonal, $1\le n_1\le n_l\le r$. Orient each pair in a
direction $i\to j$ having some $1\le t\le J$ with
\begin{equation}\label{eq:f3-orient}
 F_{t+2}(i,j)\le8F_t(j,i).
\end{equation}
If neither direction worked, the sum of the two $F$ values would
grow by a factor greater than eight every two levels starting at
one. After $J/2$ steps it would exceed $2\cdot8^{J/2}>2r(J+2)$.

For $|S|\ge2$ pick $i$ with at least $(|S|-1)/2$ out-neighbors.
Group them by the chosen $t$ and the dyadic interval $[K,2K)$
containing $F_{t+2}(i,j)$. In a largest group record
$\lfloor R^{t+2}\beta_{ij}\rfloor$ coordinatewise. If a coordinate
first counts at level $l\le t+2$, its recorded integer is at most
$R^{t+3-l}$. List just nonzeros, using a fixed-width address and
the binary value preceded by its length in unary, with a continuation
bit. This costs $O((t+3-l)\log R)$ per entry, hence
$O(F_{t+2}(i,j)\log R)=O(K\log R)$ bits. Keep a largest class $S'$
of identical records. The initial $O(J\log(2Jr))$ groups and
out-degree loss are absorbed in
$\log(|S|/|S'|)=O(K\log R)$.

For distinct $j,k\in S'$ the two unrounded $\beta$ vectors differ
by at most $R^{-t-2}$ per entry. Multiply by $u_{ia}(k)/H_{ia}\le1$
and sum, omitting zero denominators. By~\eqref{eq:f3-directed},
\[
 M_i(k,j)\ge M_i(k,k)-rR^{-t-2}\ge1-R^{-t-1},
 \qquad M_j(k,i)\le R^{-t-1}.
\]
At each $j\in S'$ replace $H_{ja}$ by
$\min\{H_{ja},R^{-t-1}/v_{ja}(i)\}$ when $v_{ja}(i)>0$.
The second inequality and non-negativity make this valid for all
remaining rows, vacuously so for a singleton. A coordinate of
$\beta_{ji}$ first counted at $l\le t$ had $H_{ja}\ge R^{-l}$
and shrinks in bound by a factor at least $R^{t+1-l}$. Since
$l+(t+1-l)\le J+2$, the cap permits this whole increment.
Thus $\Phi'_j-\Phi_j\ge F_t(j,i)\ge K/8$
by~\eqref{eq:f3-orient}. We lost $i$, so iterating reaches a
singleton. Following its vertex through all steps gives
$\sum K\le8r(J+2)$, proving the claimed bound on $\log n$.
\end{proof}

\paragraph{The fixed-label relaxation.}
Fix a list of $S$ oriented literals and use variables $U_a(x),V_a(y)$
only on their legal sides, with zeros elsewhere. Put
$P_a(x,y)=U_a(x)V_a(y)$. Impose for all variables $z$ and all cells
\begin{equation}\label{eq:f3-sos}
 z^2=z,\qquad \sum_a P_a(x,y)=1,\qquad
 P_a(x,y)P_{a'}(x,y)=0\quad(a\ne a').
\end{equation}
For even $s\ge2$ a degree-$s$ pseudoexpectation is a linear
functional $\widetilde{\E}$ on real polynomials of degree at most
$s$, normalized at one, non-negative on $p^2$ for $\deg p\le s/2$,
and zero on $qE$ for each equation $E=0$ and $\deg q\le s-\deg E$.
The quartics are absent at $s=2$. Minimize $S$ admitting such a
functional over all fixed lists to define $\SoS_s^{\mathrm{part}}$.
A square may mix arbitrarily many slots and inputs.

\begin{theorem}[Symmetric functions and fixed-degree collapse]\label{thm:f3-sym-sos}
For either $h=\THR_2^b$ or $h=\EXACT_1^b$,
\[
 \AT(h)=\Omega\left(\frac{b\log b}{(\log\log b)^2}\right),\qquad
 \SoS_s^{\mathrm{part}}(h)=\Theta_s(b)=o(\AT(h))
\]
for every fixed even $s\ge2$ as $b\to\infty$.
\end{theorem}

\begin{proof}
Let $\bar r=b^{-1}\sum_i r_i$ in~\eqref{eq:f3-directed} for a
tiling of either function. At least $b/2$ vertices have
$r_i\le\lfloor2\bar r\rfloor$, and restriction preserves all the
constraints. If $\bar r\ge\log b$ we are done. Otherwise
Lemma~\ref{lem:f3-descent} gives
$\log(b/2)=O(\bar r(\log\log b)^2)$, proving the first bound.
For $b\ge2$ the forced singleton-pair cells already require $b$
different labels under the coverage equations, even in degree two.
For exact weight one the zero input forces the other $b$ orientations.

\emph{Local variables.}
Fix $s$ and choose a sufficiently large integer $r$ depending only
on $s$. Give vertex $i$ a name $x_i\in\{0,1\}^r$, and each unordered
pair $i,j$ a witness $w_{ij}\in[r]$ at which the names differ.
Call such configurations legal. For a threshold row $X$, take its
two least elements $i,j$. Use slots $(a,c)\in[b]\times[r]$ labelled
$(a,0)$ with factors
\begin{equation}\label{eq:f3-names}
 \begin{aligned}
 U_{a,c}(X)&=\one[a\in\{i,j\}]\one[w_{ij}=c],\\
 V_{a,c}(\{k\})&=\one[x_{a,c}\ne x_{k,c}],&
 V_{a,c}(\varnothing)&=x_{a,c}.
 \end{aligned}
\end{equation}
The row selects two opposite bits at the witness position. Exactly
one selected slot fires on any column, including the empty one,
and $V_{a,c}(\{a\})=0$. For exact weight one transpose the singleton
part, reverse its labels and add $b$ singleton-row slots for the
empty column.

We will give permutation-invariant laws on legal configurations on
up to $2s$ vertices, consistent under restriction. Evaluate a monomial
of degree at most $s$ by expectation on the vertices it actually
uses after substitution. There are at most two per variable. This
defines a normalized linear functional. All allowed multiples of
\eqref{eq:f3-sos} vanish. Indeed a coverage sum after removing zeros
uses only $i,j,k$, and the multiplier adds at most $2(s-2)$ vertices.
The other identities and their multiples use at most twice their
degree in vertices. Consistency allows all terms to be evaluated
together. A half-degree monomial uses at most $s$ vertices and for
fixed witnesses has bit degree at most $s$, since a bit inequality
is $x+y-2xy$.

\emph{A criterion for positivity of the entire moment matrix.}
For $0\le h\le s$ consider tests $f$ on $h$ ordered vertices called
roots and $u=s-h$ additional vertices, symmetric in the latter
and of bit degree at most $s$ for fixed witnesses. Ignored vertices
are allowed. Let $G_I(f,g)$ be the expected product of two tests
on copies sharing exactly the roots indexed by $I\subseteq[h]$,
all other vertices distinct. Put
\[
 Q_h(f,g)=\sum_{I\subseteq[h]}(-1)^{h-|I|}G_I(f,g).
\]
It suffices that each $Q_h$ be positive semidefinite. To see this,
let $p_\alpha$ be a half-degree monomial on vertices $J_\alpha$.
For $H\subseteq J_\alpha$, order the roots in $H$ increasingly,
pad to $s$ vertices with ignored ones, and symmetrize over nonroots
to get $p_{\alpha,H}$. Invariance preserves the product expectation
when only specified roots are shared. Thus for
$J=J_\alpha\cap J_\beta$,
\[
 \widetilde{\E}(p_\alpha p_\beta)=
 \sum_{H\subseteq J} Q_{|H|}(p_{\alpha,H},p_{\beta,H}).
\]
Indeed the coefficient of the expectation sharing exactly $I$
is $\sum_{I\subseteq H\subseteq J}(-1)^{|H|-|I|}=\one[I=J]$.
The quadratic form for $\sum_\alpha c_\alpha p_\alpha$ is therefore
a sum over concrete $H$ of $Q_{|H|}$ applied on both sides to
$\sum_{\alpha:H\subseteq J_\alpha}c_\alpha p_{\alpha,H}$.
Temporary vertices for padding may have fresh indices even if $b<2s$.

\emph{One family of local laws.}
Take $r\ge3s$ with $D=2^{r-3s}>2s$. Choose $q$ uniformly in
$\{s,\ldots,2s\}$. For each pair of $q$ groups prescribe a witness,
choosing uniformly among all jointly realizable prescriptions.
Distinct strings show existence. Choose uniformly a satisfying
bit assignment on the incident group positions, at most
$2B$ positions for $B=\binom{2s}{2}$. Among the free positions
choose uniformly a subset of size at most $s$, and independently
fix fair bits there. These data form the template. Each group has
a subcube of at least $D$ names since fewer than $3s$ of its
positions were fixed. Distinct groups differ at their prescribed
witnesses.

Choose $n_j$ independently and uniformly from $\{1,\ldots,s+1\}$
for each group and set $w_j=n_j/\sum_l n_l$. Assign each vertex
independently to a group according to $w$. In each group draw the
assigned names uniformly without replacement, independently between
groups. Use the prescribed witnesses across groups and the first
differing bit within a group. The resulting laws are invariant
and consistent since a sublist of a uniform injection is uniform
and witnesses depend only on the template and the two endpoints.

\emph{Controlling the cost of sampling without replacement.}
For a test $f$, take two distinct copies $r_j^0,r_j^1$ of each
root, collectively $R$, and disjoint fresh lists $Y,Z$ of $u$
vertices each. Define
\[
 \Delta f(R,Y)=\sum_{\omega\in\{0,1\}^h}(-1)^{|\omega|}
 f((r_j^{\omega_j})_{j=1}^h,Y).
\]
Exactly $2^h$ pairs of choices agree precisely on each given $I$,
all with sign $(-1)^{h-|I|}$. Hence
$2^h Q_h(f,f)=\E[\Delta f(R,Y)\Delta f(R,Z)]$.
Let $B_f$ be the maximum of $|\Delta f(R,Y)|$ over legal configurations
on $s+h$ vertices. If $B_f=0$ we are done. Condition on the template,
weights, root groups and root names. Write $p$ for the conditional
mean of $\Delta f(R,Y)$. Drawing the lists independently from
the remaining names, without replacement within each list, gives
conditional product mean $p^2$. To recover the joint law, fix
both lists of group choices. In any group with a collision between
lists redraw the second list in that group uniformly avoiding
the first. Conditional on avoidance it was already uniform.
The chance of any redraw is at most $u^2/(D-2h)$ by a union bound.
Each list separately remains legal, so
\begin{equation}\label{eq:f3-psd}
 2^hQ_h(f,f)\ge\E p^2-\frac{2s^2}{D-2s}B_f^2 .
\end{equation}

\emph{A uniform positive margin.}
Take a configuration attaining $B_f$. Require $q=s+h$, one dedicated
group for each of its vertices, and prescribe all its witnesses and
their incident bits. This initial template event has probability at
least $(s+1)^{-1}r^{-B}2^{-2B}$. Temporarily draw one name per group
by independent fair bits on the remaining positions. With witnesses
fixed, $\Delta f$ is a multilinear polynomial of degree at most $s$
after Boolean reduction. Writing bits as $(1-(-1)^x)/2$ expands it
in at most $F=(s+1)(2sr)^s$ products of signs. Its value at the
maximizer implies a coefficient of magnitude at least $B_f/F$.
Each coefficient is the expectation against its sign product by
orthogonality. Conditioning on the at most $s$ bits of this product,
some assignment must thus give conditional mean $a$ with
$|a|\ge B_f/F$. The second template step selects this very subset
and assignment with probability at least $1/(F2^s)$.

Fix a favorable template and require the root copies to enter their
dedicated groups. Average $p$ over their names to obtain $P(w)$.
Expanding over the $u$ group choices for $Y$ defines a homogeneous
polynomial of degree $u$ in $w$, since conditional name laws are
independent of the weights. The monomial using every dedicated
nonroot group once has coefficient $u!a$ by symmetry in $Y$,
including the empty product when $u=0$. Interpolate in each variable
on $\{1,\ldots,s+1\}$. Each coefficient is bounded by
$C_s\max_n|P(n)|$ on this grid, since the Lagrange polynomials
$\prod_{l\ne j}(z-l)/(j-l)$ and their tensor products in at most
$2s$ variables form a fixed finite list. At a maximizing grid
point homogeneity and $\sum n_j\le2s(s+1)$ imply
$|P(w)|\ge c_s B_f/F$ for some $c_s>0$. This point and the required
root groups have joint conditional probability at least
$(s+1)^{-2s}(2s(s+1))^{-2s}$.

Jensen's inequality over the root names and multiplication of these
probabilities give $\E p^2\ge c'_s r^{-B-3s} B_f^2$ with
$c'_s>0$ independent of $f,h,r,b$. Only the event used to bound
this expectation depends on $f$. Choose $r$ large enough that
$2s^2/(2^{r-3s}-2s)\le c'_s r^{-B-3s}$. Then~\eqref{eq:f3-psd}
proves positivity for every test simultaneously. The full moment
criterion yields the upper bounds $rb$ and $(r+1)b$, respectively.
Since $\log b/(\log\log b)^2\to\infty$, this proves the separation.
\end{proof}

\begin{remark}[Matching logarithmic upper bound]\label{rem:f3-sos}
Splitting the $b$ coordinates into halves $A\sqcup B$ of sizes
$\lfloor b/2\rfloor$ and $\lceil b/2\rceil$ gives the identity
$\THR_2^b(x)=\THR_2(x_A)\lor\THR_2(x_B)\lor(\mathrm{OR}(x_A)\land\mathrm{OR}(x_B))$,
which yields the recurrence
$L(\THR_2^b)\le L(\THR_2^{\lfloor b/2\rfloor})+L(\THR_2^{\lceil b/2\rceil})+b$
with $L(\THR_2^1)=0$. Induction on $b$ gives
$\AT(\THR_2^b)\le\chipart(\KW_{\THR_2^b})\le L(\THR_2^b)\le b\lceil\log b\rceil$,
matching Theorem~\ref{thm:f3-sym-sos} up to a factor of $(\log\log b)^2$.
\end{remark}

%% file: sections/sec4-composition-and-coupling.tex
\section[Composition Lower Bounds, Coupling Restrictions, and Protocol Bridges]%
{Composition Lower Bounds, Coupling Restrictions,\texorpdfstring{\\}{ }and Protocol Bridges}\label{sec:f4}

A physical difference can occur even in a block on which the two inner
outputs agree. This freedom is the main difficulty in passing from a
tiling of $f\diamond g$ to tilings of its factors. We first restrict
the two inputs together, controlling the number and areas of surviving
slots. We then ask how many blocks can each supply an answer after a
change confined to that block. Finally we study two settings in which
one can recover outer information from physical inputs, using dimension
over a field and certificates along a protocol tree, respectively.

\subsection{Unrestricted Composition, Two-Sided Potentials, and Shared Tables}
\label{subsec:f4-unrestricted}

Write $N=2^b$, where $b$ is the arity of $g$, and let $f$ have arity $m$.
Both functions are nonconstant. For independent laws $\nu=(\nu_1,\nu_0)$
on the two classes of a function, put
\[
 a_r=\E_{\nu_1}U_r,\qquad c_r=\E_{\nu_0}V_r,\qquad
 R_\nu(\Pi)=\sum_{r\in\Pi}\sqrt{a_rc_r}
\]
for a tiling with factors $U_r,V_r$. Exactness gives $\sum_r a_rc_r=1$,
so $1\le R_\nu(\Pi)\le\sqrt{|\Pi|}$. The subscript $\mathrm{unif}$
means uniform within each class. To \emph{lift} outer laws by inner
laws, sample an outer string on each side and then sample each block
independently from the inner law indexed by its outer bit.

For nonnegative unit vectors $p,q$ on $A_f,B_f$, let
\[
 E_i=\{(u,v)\in A_f\times B_f:u\oplus v=e_i\},\qquad
 W_i=\sum_{(u,v)\in E_i}p_uq_v,\qquad
 \lambda_\theta(f)=\sup_{p,q}\sum_i W_i^\theta
 \quad(0\le\theta\le1),
\]
with $0^0=0$. Each $E_i$ is a matching, so $W_i\le1$. Taking absolute
values of singular vectors shows $\lambda_1(f)=\lambda(f)$.

\begin{lemma}[Two restrictions]\label{lem:f4-restrict}
Let $\Pi$ tile $f\diamond g$ with $S$ slots. Under a lift $\mu$ write
$s_i,R_i$ for the number of slots labelled in block $i$ and their
contribution to $R_\mu(\Pi)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,nosep]
\item Lift $p^2,q^2$ by any inner laws $\nu$. For $W_i>0$ a restriction
gives a tiling of $g$ with at most $s_i$ slots and $R_\nu\le R_i/W_i$.
\item For any outer laws $\nu$ there are a lift $\mu$ and a random
restriction to a tiling $\Pi'$ of $f$ such that, for $\gamma=\Adv^+(g)$,
\[
 \E|\Pi'|\le S/\gamma,\qquad
 \E R_\nu(\Pi')\le R_\mu(\Pi)/\gamma .
\]
\end{enumerate}
The lifts are independent of the tiling.
\end{lemma}
\begin{proof}
For $(u,v)\in E_i$ use a single sample $Z$ of the other blocks
according to their common bits. Only block $i$ can answer. Let $A_r,B_r$
be the means of its restricted factors under $\nu_{u_i},\nu_{v_i}$,
depending on the edge and $Z$. Cauchy--Schwarz gives
\[
 \sum_{E_i}p_uq_v\E_Z\sqrt{A_rB_r}
 \le\Big(\sum_{E_i}p_u^2\E_Z A_r\Big)^{1/2}
    \Big(\sum_{E_i}q_v^2\E_Z B_r\Big)^{1/2}
 \le\sqrt{a_rc_r},
\]
where the last means use $\mu$ and each endpoint occurs at most once.
Sum over slots in $i$ and average with edge weights $p_uq_v/W_i$.
Some edge and background give $R_\nu\le R_i/W_i$ after transposing
and reversing polarities if $u_i=0$.
Exactness holds on the whole fiber, even for laws of partial support.

For (b) choose $\Gamma\ge0$ attaining norm $\gamma$ with
$\|\Gamma\circ D_j\|_{\op}\le1$ for all $j$. Each entry is bounded
by some mask, so the feasible set is compact. Take nonnegative unit
singular vectors $l,r$ with $\Gamma r=\gamma l$ and
$\Gamma^\top l=\gamma r$, and lift by $l^2,r^2$. Independently in
each block choose representatives $(x,y)\in A_g\times B_g$ with
probability $l_x\Gamma_{xy}r_y/\gamma$, whose marginals are $l^2,r^2$.
Use the same representatives on both sides for bits $1,0$ respectively.
A slot with physical literal $(j,\sigma)$ in block $i$ survives only
if $x_j\ne y_j$ there, of probability
$l^\top(\Gamma\circ D_j)r/\gamma\le1/\gamma$. On this event it has
a unique outer polarity, giving the size bound.

Fix the other representatives and extend factors by zero outside
their input classes. For this slot let $A_t(z)$ be the
outer mean of its Alice factor with block $i$ set to $z\in g^{-1}(t)$,
including the indicator $u_i=t$ inside the mean. Define $B_t(z)$
likewise on Bob's side. Let $G_+$ and $G_-$ restrict $\Gamma$ to
$(x_j,y_j)=(1-\sigma,\sigma)$ and $(\sigma,1-\sigma)$ respectively.
Both are row and column restrictions of the mask. The conditional
expected contribution to $R_\nu$, multiplied by $\gamma$, is
\begin{align*}
 &(l\sqrt{A_1})^\top G_+(r\sqrt{B_0})
   +(r\sqrt{A_0})^\top G_-^\top(l\sqrt{B_1})\\
 &\hspace{1cm}\le
 \sqrt{\E_{l^2}A_1\,\E_{r^2}B_0}
 +\sqrt{\E_{r^2}A_0\,\E_{l^2}B_1},
\end{align*}
with entrywise vector products. Average over the other representatives
and apply Cauchy--Schwarz jointly over them and the two polarities.
The two Alice means then sum in expectation to the full lifted mean,
as do Bob's. Thus each slot costs at most its lifted square root of
area divided by $\gamma$. Summing proves (b).
\end{proof}

\begin{lemma}[Area cost of a random table]\label{lem:f4-area}
With probability $1-2^{-\Omega(M)}$ a uniform $n$-bit table, $M=2^n$,
is nonconstant and every nonnegative tiling of it with $s$ slots and
$R=R_{\mathrm{unif}}$ satisfies
\begin{equation}\label{eq:f4-area}
 M\le O\!\left(s\log(2n)+sR^2\sqrt{\log(2s)\log(2+s/R^2)}\right).
\end{equation}
\end{lemma}
\begin{proof}
Exclude the two constant tables and assume $s\le M$. We give a
projection argument with one choice of precision.
Zero both factors of empty slots and rescale each other pair
reciprocally to give both means $\sqrt{a_rc_r}$. Append coordinates
$1,-1$ to the two lists of factor values at each respective input.
The resulting vectors $U_x,V_y$ in dimension $d=s+1$ are orthogonal
across classes and have mean $\ell_1$ norm $1+R$ on each side. Put
\[
 L=\lceil32(1+R)\rceil,\qquad
 \tau=\sqrt{\log(2+d/L^2)/\log(4d)}\in(0,1].
\]
Discard norms above $L$, losing at most $1/32$ of each class. Let $P$
project orthogonally onto the span of the retained $U_x$.

Round a retained vector $w$ toward zero to multiples of $\tau/L$,
obtaining $Q(w)$ with squared error at most $(\tau/L)\|w\|_1\le\tau$.
On each side select $k=128d$ rounded samples with replacement. Their
respective sums $A,B$ of outer products can be chosen so that, except
on at most $1/32$ of each retained class,
\[
 U_x^\top(\tau I+A)^{-1}U_x\le4,\qquad
 V_y^\top(\tau I+B)^{-1}V_y\le4 .
\]
Indeed take $k+1$ independent uniform samples on the first side, form
$A$ from the first $k$, and write $w$ for the last rounded sample and
$a=w^\top(\tau I+A)^{-1}w$. Multiplication by $\tau I+A+ww^\top$
verifies that its inverse sends $w$ to $(\tau I+A)^{-1}w/(1+a)$.
Exchangeability therefore gives
\[
 \E\frac{a}{1+a}
 =\frac{\E\operatorname{tr}((\tau I+A+ww^\top)^{-1}(A+ww^\top))}{k+1}
 \le\frac d{k+1}.
\]
Thus $\Pr[a>1]\le 2d/(k+1)<1/32$, so some list works for the
rounded vectors. Undoing the rounding increases the transformed norm
by at most $\|(\tau I+A)^{-1/2}\|_{\op}\sqrt\tau\le1$.
The second list follows identically.

Choose orthogonal eigenbases $Q_1,Q_2$ for $A,B$ deterministically
from the lists, with eigenvalues $a_i,b_j$. Set
\[
 D_{ij}=\tau+a_i+b_j,\qquad C_{ij}=a_i(Q_1^\top Q_2)_{ij}/D_{ij},
 \qquad F_{ij}=\sqrt{D_{ij}}\big((Q_1^\top P Q_2)_{ij}-C_{ij}\big).
\]
Completing squares in the coordinates of $Q_1^\top P Q_2$ gives
\[
 \|F\|_{\mathrm F}^2
 \le\tau\|P\|_{\mathrm F}^2+\|A^{1/2}(P-I)\|_{\mathrm F}^2
      +\|PB^{1/2}\|_{\mathrm F}^2\le(d+2k)\tau .
\]
The omitted constants are $(a_i-a_i^2/D_{ij})(Q_1^\top Q_2)_{ij}^2\ge0$.
The last bound holds because $P$ fixes the first family and kills
the second, so each rounded sample costs at most $\tau$.

Reconstruct $\widehat P(H)=Q_1[C_{ij}+H_{ij}/\sqrt{D_{ij}}]Q_2^\top$.
First use $H=F+G$ with independent centered Gaussian entries of $G$
of variance $\sigma^2=1/(128L^2\ln(128d))$. For $E=\widehat P(H)-P$
and a good $U$ as above,
\[
 \operatorname{Var}(U^\top E e_j)
 =\sigma^2\sum_{i,l}\frac{(Q_1^\top U)_i^2(Q_2^\top e_j)_l^2}{D_{il}}
 \le\sigma^2 U^\top(\tau I+A)^{-1}U\le4\sigma^2.
\]
The same bound holds for $e_j^\top E V$ using $B$. The Gaussian tail
bound (apply Markov to the exponential moment $e^{t^2/2}$ of a standard
normal) and a union bound give probability at most
$2d\exp(-1/(128L^2\sigma^2))=1/64$ of exceeding $1/(4L)$ in any
coordinate for each vector. With probability at least $1/2$ at most
$M/32$ additional points fail.

At a cube point consider all possible vectors $u,v$ of norm
$\|\cdot\|_1\le L$ with the respective last coordinates and allowed
literal supports there. Decode one if some $u$ satisfies
$u^\top\widehat P(H)v\le-1/2$ for every such $v$. This is a measurable
test by compactness. At a good positive point use $U_x^\top P v
=U_x^\top v=-1$ by disjoint supports at the same point. At a good
negative point use $u^\top P V_y=0$. The perturbation costs at most
$1/4$ in either test. Hence at most $3M/32$ bits are wrong with
probability at least $1/2$.

Under the common law $H=G$ this success probability is at least
$\tfrac14\exp(-\|F\|_{\mathrm F}^2/\sigma^2)$. Indeed the shifted
density divided by the common density is
$\exp((\langle H,F\rangle-\|F\|_{\mathrm F}^2/2)/\sigma^2)$,
whose second moment is $\exp(\|F\|_{\mathrm F}^2/\sigma^2)$.
Apply Cauchy--Schwarz to this ratio times the success indicator.
For $K=\lfloor L^2/\tau\rfloor$ each sample admits at most
$\binom{2d+K}{K}$ descriptions by counting positive and negative
integer units. Thus the list length in bits plus the negative log
success probability is at most
\[
 O\!\left(dK\log(2+d/K)+d\tau L^2\log(4d)\right)
 =O\!\left(sR^2\sqrt{\log(2s)\log(2+s/R^2)}\right).
\]
Here $\binom{a}{k}\le(ea/k)^k$ follows by comparing the $k$th term
of $(1+k/a)^a$ to $e^k$, and $K\ge L^2$ and $L=\Theta(R)$ yield
the last estimate by the choice of $\tau$.
The labels cost $s\log(2n)+O(1)$ bits. For each fixed description
and $H$, at most $2^{M H_2(3/32)}$ tables succeed by the binomial
bound $\sum_{j\le pM}\binom Mj\le2^{M H_2(p)}$ for $0<p\le1/2$
(weight each term by $p^j(1-p)^{M-j}\ge2^{-M H_2(p)}$).
Sum these counts in expectation under the common law and divide by
the success lower bound. For fixed $s,L$ the exponent is at most
$M H_2(3/32)$ plus the two costs above. If their sum is a sufficiently
small fraction of $M$, even summing over the polynomially many $s,L$
leaves probability $2^{-\Omega(M)}$. This proves \eqref{eq:f4-area}.
\end{proof}

\begin{theorem}[Unrestricted composition]\label{thm:f4-unrestricted}
With probability $1-2^{-\Omega(N)}$ over a uniform $g$, simultaneously
for every nonconstant $f$ of any arity,
\[
 \AT(f\diamond g)\ge
 \Omega\!\left(\frac{\lambda(f)^{3/2}\sqrt N}
 {(b\log(2+\lambda(f)))^{1/4}}\right).
\]
Conversely, with probability $1-2^{-\Omega(2^m)}$ over a uniform $f$,
simultaneously for every nonconstant $g$ of any arity,
\[
 \AT(f\diamond g)\ge
 \Omega\!\left(\frac{\Adv^+(g)^{3/2}2^{m/2}}
 {(m\log(2+\Adv^+(g)))^{1/4}}\right).
\]
\end{theorem}
\begin{proof}
Let the random table have $n$ bits and $M=2^n$ entries, and assume
Lemma~\ref{lem:f4-area} for this table alone. From any tiling of size
$S$ obtain a random tiling $\Pi'$ of the table with
\[
 \E|\Pi'|\le S/t,\qquad \E R_{\mathrm{unif}}(\Pi')\le\sqrt S/t .
\]
For the first assertion take $t=\lambda(f)$ and maximizing $p,q$ for
$\lambda_1$. Choose block $i$ with probability $W_i/t$ and use
Lemma~\ref{lem:f4-restrict}(a) with uniform inner laws. Indeed
$\sum_i W_i s_i\le S$ and $\sum_i R_i\le\sqrt S$. For the second
take $t=\Adv^+(g)$ and use part (b) with uniform outer laws.

Here $t\ge1$ by a sensitive edge and $S\ge t^2$ since every $R$ is at
least one. This suffices if $t>M$ or $S>M^2$ (in the latter case
we may assume $t\le M$). Otherwise, averaging the sum of the two
quantities normalized by their bounds gives a restriction which, padded
with zeros to $s=\lceil2S/t\rceil$, has $R\le2\sqrt S/t$.
Thus $R^2/s\le2/t$. The function $x\sqrt{\log(2+1/x)}$ increases
for $x>0$, since $2\ln(2+1/x)>1/(2x+1)$. As $\log(2s)=O(n)$,
\eqref{eq:f4-area} yields
\[
 M\le O\!\left(\frac S t\log(2n)
       +\frac{S^2}{t^3}\sqrt{n\log(2+t)}\right).
\]
Either term gives $S=\Omega(t^{3/2}\sqrt M/(n\log(2+t))^{1/4})$,
using $t\le M$ and $\log(2n)=O(n^{1/4})$ for the first.
\end{proof}

The dual estimate allows an arbitrary inner function. Its dependence
on that function is through $\Adv^+(g)\le b$, since a feasible
nonnegative matrix is dominated entrywise by the sum of its $b$
masks, each of norm at most one. Applying the estimate again therefore
loses the previous layer's tiling lower bound. This is the obstacle
to iterating it directly to obtain $\mathrm{P}\not\subseteq\mathrm{NC}^1$.
Section~\ref{sec:f6} formulates the gain in $\AT(g)$ that would
survive this iteration.

\begin{theorem}[Two-sided potential with constant one]\label{thm:f4-potential}
For $\beta\ge0$ put $\theta=\beta/(1+\beta)$,
$\xi=(1+\beta)/(1+\beta/2)$ and define
\[
 F_\nu(h)=\inf_{\Pi\text{ tiling }h}|\Pi|R_\nu(\Pi)^\beta,\qquad
 \widetilde\Phi_{1,\beta}(h)=
       \big(\sup_\nu F_\nu(h)\big)^{1/(1+\beta/2)} .
\]
Write $\Phi=\widetilde\Phi_{1,\beta}$, setting $\Phi=0$ for constants.
Then
\[
 \max\{\lambda_\theta(f)^\xi\Phi(g),\,\Adv^+(g)^\xi\Phi(f)\}
 \le\Phi(f\diamond g)\le\AT(f\diamond g)\le\AT(f)\AT(g).
\]
\end{theorem}
\begin{proof}
The middle upper bound follows by testing a minimum tiling and using
$R\le\sqrt S$. For the last, multiply each outer slot by a copy of the
inner tiling at its labelled block, transposed with reversed labels
for the opposite polarity and extended by zero. The copy sums to one
wherever the outer product is positive.

For $\beta>0$ fix $p,q,\nu$ and the lift $\mu$ in
Lemma~\ref{lem:f4-restrict}(a). Each $W_i>0$ gives
$F_\nu(g)\le s_i(R_i/W_i)^\beta$. Hence by H\"older,
\[
 F_\nu(g)^{1-\theta}\sum_iW_i^\theta
 \le\sum_i s_i^{1-\theta}R_i^\theta
 \le S^{1-\theta} R_\mu(\Pi)^\theta .
\]
In part (b), fixing outer laws and their lift instead, H\"older gives
\[
 F_\nu(f)^{1-\theta}\le
 \E\big[|\Pi'|^{1-\theta}R_\nu(\Pi')^\theta\big]
 \le(\E|\Pi'|)^{1-\theta}(\E R_\nu(\Pi'))^\theta
 \le S^{1-\theta}R_\mu(\Pi)^\theta/\gamma .
\]
In each inequality raise to $1+\beta$, take the infimum at the fixed
lift, then the suprema over the initial choices and normalize. At
$\beta=0$ we have $\Phi=\AT$, and $\lambda_0$ counts essential
coordinates by taking strictly positive $p,q$. Each requires a copy
of $g$ by (a), and (b) gives $\AT(f)\le S/\gamma$.
\end{proof}

In particular, for $H=f_1\diamond\cdots\diamond f_k\diamond g_0
\diamond h_1\diamond\cdots\diamond h_l$ we obtain
\begin{equation}\label{eq:f4-sandwich}
 \widetilde\Phi_{1,2}(g_0)
 \prod_{j=1}^k\lambda_{2/3}(f_j)^{3/2}
 \prod_{i=1}^l\Adv^+(h_i)^{3/2}
 \le\AT(H)\le
 \AT(g_0)\prod_{j=1}^k\AT(f_j)\prod_{i=1}^l\AT(h_i).
\end{equation}
Indeed, start with $\AT(H)\ge\widetilde\Phi_{1,2}(H)$, remove
$h_l,\ldots,h_1$ from the right and $f_1,\ldots,f_k$ from the left
by Theorem~\ref{thm:f4-potential}, and iterate its product upper bound.
The central table is charged only once, independently of the number
of layers.

\paragraph{Shared tables.}
Let $k=\lfloor\log(n/2)\rfloor$, $B=\lfloor n/(2k)\rfloor$ and
$T$ be one input table of length $2^k$. Ignoring unused bits, set
\begin{align*}
 \mathrm{Andreev}_n(T,X)&=T(\XOR_B(X_1),\ldots,\XOR_B(X_k)),\\
 \mathrm{DualAndreev}_n(T,Y)&=\bigoplus_{i=1}^B T(Y_i),
 \qquad X_j\in\{0,1\}^B,\quad Y_i\in\{0,1\}^k .
\end{align*}
\begin{corollary}[The shared-table threshold]\label{cor:f4-andreev}
For all sufficiently large $n$,
\[
 \min\{\AT(\mathrm{Andreev}_n),\AT(\mathrm{DualAndreev}_n)\}
 \ge \Omega(n^2/\log^2 n).
\]
\end{corollary}
\begin{proof}
Fix the same table on both sides satisfying Lemma~\ref{lem:f4-area}.
Every table literal vanishes. For $s\le2^k$ both logarithms under
the radical in \eqref{eq:f4-area} are $O(k)$, so
$sR_{\mathrm{unif}}^2=\Omega(2^k/k)$, also true for larger $s$.
Thus $\widetilde\Phi_{1,2}(T)=\Omega(2^{k/2}/\sqrt k)$.
For $\XOR_B$ the uniform unit vectors give every $W_i=1$, and the
sum of the flip matchings has norm $B$ with each mask of norm one.
Apply Theorem~\ref{thm:f4-potential} in the respective orders to
obtain $\Omega(B^{3/2}2^{k/2}/\sqrt k)=\Omega(n^2/\log^2 n)$.
\end{proof}

\subsection{Bounded Block Dependence, Soft Coupling, and Optimal Stability}
\label{subsec:f4-coupling}

Let $\Pi_i$ contain the $S_i$ slots labelled in block $i$ and put
$F_a(X,Y)=U_a(X)V_a(Y)$, $M_i=\sum_{a\in\Pi_i}F_a$. At a legal cell
with outer strings $u,v$, define
\begin{equation}\label{eq:f4-replacement}
 q_i(X,Y)=\max_{g(x)=u_i,\ g(y)=v_i}
       M_i\big((X_{-i},x),(Y_{-i},y)\big).
\end{equation}
The maximum also tests inactive blocks. Choose all maximizing pairs
before sampling and let $Z^R$ denote the cell obtained by applying
those replacements in $R\subseteq[m]$. Every $Z^R$ is legal.
For replacement bounds write $K_{\mathrm{iso}}(1)=1$ and
$K_{\mathrm{iso}}(D)=D(1-1/D)^{1-D}\le eD$ for $D>1$, by $\ln(1+x)\le x$.

\begin{lemma}[Simultaneous replacement]\label{lem:f4-replace}
Pointwise, $\sum_i q_i\le K_{\mathrm{iso}}(d+1)$ for nonnegative tilings with
physical dependence $D=d+1$ as in Definition~\ref{def:m-comp}.
The following alternatives also give pointwise bounds.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,nosep]
\item At every positive point of each $a\in\Pi_i$, sum over $j\ne i$
the maximum relative drop $(1-F'_a/F_a)_+$ from changing block $j$
on either or both sides while preserving outer bits. If this sum is at
most $d$, then $\sum_i q_i\le K_{\mathrm{iso}}(d+1)$, improved to $2d+1$ for
partitions.
\item Let $d\ge 0$ be an integer. If for every $i\in[m]$, every legal
outer pair, every compatible physical pair at block~$i$, and every
two-choice restriction of the remaining block pairs, each $F_a$ for
$a\in\Pi_i$ has real multilinear degree at most $d$, then
$\sum_i q_i\le(d+1)^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
Sample $R$ by independent coins of bias $t$. A physically bounded slot
$a\in\Pi_i$ retains its value at $Z^{\{i\}}$ whenever $R\cap J_a=\{i\}$,
of probability at least $t(1-t)^d$. By nonnegativity,
$1=\E\sum_a F_a(Z^R)\ge t(1-t)^d\sum_iq_i$. Take $t=1/(d+1)$,
replacing everything when $d=0$.

Force $i$ into $R$ and write $F(z)$ for one slot's value on the
remaining replacement bits. Set $p_a(t)=\E_t F(z)$. For (a),
differentiate the expectation in each bias before equating them.
Conditioning each differentiated bit to zero gives
\[
 (1-t)p_a'(t)=\E_t\sum_{j:z_j=0}\big(F(z+e_j)-F(z)\big)
 \ge-dp_a(t).
\]
At zeros there is no loss, and elsewhere the hypothesis bounds it by
$dF(z)$. Thus $p_a(t)/(1-t)^d$ is nondecreasing for $0\le t<1$.
Since $\sum_{a\in\Pi_i}p_a(0)=q_i$, we obtain
\[
 Q(t)=t\sum_i\sum_{a\in\Pi_i}p_a(t)
     =\E_t\sum_{i\in R}M_i(Z^R)\in[0,1].
\]
In particular $1\ge Q(t)\ge t(1-t)^d\sum_i q_i$. Optimize as
before, using continuity at $t=1$ if $d=0$.
In a partition choose the unique winning slot at $Z^{\{i\}}$ for each
of the $l$ indices with $q_i=1$. For each pair of these indices at
least one winner dies when both are replaced. Charge it the other
index, a sensitive block at its single replacement. No charge repeats,
so $\binom l2\le ld$ and $\sum_i q_i=l\le2d+1$.

For (b) each monomial averages to a power of $t$, so $\deg Q\le d+1$
and $Q'(0)=\sum_i q_i$. To see the endpoint derivative bound, put
$k=d+1$ and $H(x)=1-2Q((1-x)/2)$. Interpolate at
$x_j=\cos(j\pi/k)$, $0\le j\le k$. The derivative at $1$ of the
$j$th Lagrange basis polynomial has sign $(-1)^j$ by the product
formula (for $j=0$ it is $\sum_{l>0}(1-x_l)^{-1}$).
Since $|H|\le1$, its derivative there is at most that of the
interpolant of $(-1)^j$, namely $T_k(\cos t)=\cos(kt)$ by the cosine
recurrence. Taking the limit at $t=0$ gives $Q'(0)=H'(1)\le k^2$.
\end{proof}

\begin{theorem}[Quadratic amplification]\label{thm:f4-quad}
For every nonconstant $g$, $m\ge1$ and $D=d+1\ge1$,
\[
 \chipart^{(d)}(\KW_{\XOR_m\diamond g})
 \ge\frac{m^2}{K_{\mathrm{iso}}(D)}T_g\ge\frac{m^2}{e(d+1)}T_g .
\]
At $d=0$ the first bound is an equality for powers of two $m$.
Under the respective soft hypotheses of Lemma~\ref{lem:f4-replace},
the partition lower bounds are $m^2T_g/(2d+1)$ and $m^2T_g/(d+1)^2$.
For a nonnegative tiling of size $S$ with $\E\sum_iq_i\le B$ under
the law below, one has
\[
 S\ge\frac{m^2}{B}\Theta_g(S),\qquad
 \Theta_g(S)=\inf_{\substack{\mathcal P\text{ tiling }g\\|\mathcal P|\le S}}
               \sum_{a\in\mathcal P}\|F_a\|_\infty .
\]
One may take $B=K_{\mathrm{iso}}(D)$ for physical dependence or relative drops
and $B=(d+1)^2$ for exact degree.
\end{theorem}
\begin{proof}
Draw independent uniform odd and even outer strings and lift by the
uniform laws in each $g$-class. Deleting block $i$ leaves independent,
identically distributed backgrounds $Z=X_{-i}$ and $W=Y_{-i}$,
since deleting a coordinate from either parity class gives a uniform
string. Each background forces the missing outer bit on either side.
At $(Z,Z)$ those bits are opposite and only block $i$ can answer.
The resulting partition of $g$ or its transpose therefore uses at least
$T_g$ slots. Choose any deterministic quota $C_i(Z)$ of exactly $T_g$
active slots. A slot common to $C_i(Z),C_i(W)$ can combine its Alice
witness at $Z$ and its Bob witness at $W$ by rectangularity, so
$q_i(X,Y)=1$ in that case.

Writing $\kappa_i$ for the block-$i$ quota overlap and $S=\sum_i S_i$, we have
\begin{align}
 \kappa_i&=\min_{C_i}\frac{\E|C_i(Z)\cap C_i(W)|}{T_g}
 =\min_{C_i}\frac1{T_g}\sum_{a\in\Pi_i}\Pr[a\in C_i(Z)]^2,
 \label{eq:f4-quota}\\
 \frac{m^2T_g}{S}&\le\sum_i\frac{T_g}{S_i}
 \le\sum_i\kappa_i\le\E\sum_i q_i . \label{eq:f4-overlap}
\end{align}
Indeed, the selection probabilities sum to $T_g$ per block, giving
the lower bounds by Cauchy--Schwarz. The upper bound follows from the
common witness. Lemma~\ref{lem:f4-replace} proves the partition
inequalities.

For real weights let $A_a(Z),B_a(Z)$ be the two maxima of the factors
on the respective sides of the common-background fiber. Their product
$c_a(Z)$ is the maximum contribution on this fiber. Thus
$\sum_{a\in\Pi_i}c_a(Z)\ge\Theta_g(S)$, and normalizing gives a
probability vector $\pi(Z)$. Writing $q_i(Z,W)$ for the maximum
at the indicated backgrounds, it is at least $A_a(Z)B_a(W)$ for
each slot. Hence
\[
 \sqrt{q_i(Z,W)q_i(W,Z)}
 \ge\max_a\sqrt{c_a(Z)c_a(W)}
 \ge\Theta_g(S)\sum_a\pi_a(Z)\pi_a(W),
\]
since $\sum_a\sqrt{\pi_a(Z)\pi_a(W)}\le1$. The arithmetic--geometric
mean inequality and independence now give
$\E q_i\ge\Theta_g(S)\sum_a(\E\pi_a)^2\ge\Theta_g(S)/S_i$.
Sum over $i$ and apply Cauchy--Schwarz as in \eqref{eq:f4-overlap}.

For parity on $l$ bits with $l$ a power of two, arrange the bits in a
complete balanced binary tree. At a subtree with unequal parities
descend to the unique child with unequal parities. For each leaf,
prescribing the common parity of each sibling on its path defines a
rectangle, since these conditions are separate on the two inputs and
the root parities force opposite oriented leaf bits. Every pattern is
realized by filling the disjoint siblings and then the leaf. This gives
$l$ rectangles per leaf and $l^2$ in total. At $l=m$ refine each
outer rectangle by an optimal partition of $g$ on the selected block,
reversing sides and polarities as needed. This attains $m^2T_g$ at $d=0$.
\end{proof}

\begin{theorem}[Stability at the exact optimum]\label{thm:f4-opt}
Let $m,b\ge2$ be powers of two and $g=\XOR_b$. The unrestricted
partition optimum for $\XOR_m\diamond g$ is $(mb)^2$. If
$b\ge1+\log(mb)$, some optimum has $\sum_i q_i=m$ at every cell.
Every optimum satisfies
\[
 1\le\sum_i\kappa_i\le\tfrac54+m2^{-(m-1)} .
\]
The constant $5/4$ is asymptotically sharp, even with $\sum_iq_i=m$
pointwise.
\end{theorem}
\begin{proof}
On $l$-bit parity let a rectangle have relative side sizes $a,c$
within the two classes. Sensitive edges in it form a matching in the
labelled direction, so it contains at most $2^{l-1}\sqrt{ac}$ such
edges. There are $l2^{l-1}$ edges in total. Thus $\sum\sqrt{ac}\ge l$
and $\sum ac=1$ force at least $l^2$ rectangles. The tree construction
above attains this for $l=b,mb$, giving $T_g=b^2$ and the asserted
optimum. The lower quota bound follows from \eqref{eq:f4-overlap}.

\emph{Forcing any row.}
Regard the $m$ blocks as rows. In the balanced tree on $mb$ bits,
a leaf of row $i$ can be forced by replacing that row if every sibling
subtree on the path contains a bit of row $i$. Use one such bit in
each sibling on each side to equalize the sibling parities, then the
leaf to restore each prescribed row parity. The opposite root parities
force descent to the leaf. To arrange this for every row, number the
rows and consecutive groups of $b$ leaves from $0$ to $m-1$. In group
$i$ reserve its first leaf and one position in each of the $\log b$
siblings within the group for row $i$. Put one bit of row
$i\oplus 2^s$ in another position for each $0\le s<\log m$, using
bitwise XOR, and fill the rest with row $i$. The size condition gives
room, each row occurs $b$ times, and group $i\oplus 2^s$ supplies
a bit of row $i$ in the corresponding higher sibling.
Grouping entire rows together makes the output row depend only on
the outer strings and gives $\sum_i q_i=1$ everywhere.

\emph{Equality and quota selection.}
For any optimum, on the common background $(Z,Z)$ for block $i$
write $t_a(Z)$ for the square root of the product of the relative
side sizes of $a\in\Pi_i$ on this fiber. We have $\sum_{a\in\Pi_i}t_a^2=1$
and $\sum_{a\in\Pi_i}t_a\ge b$ there by the matching argument.
The two side sizes average separately to the original marginal
incidences of $a$ under the lift in Theorem~\ref{thm:f4-quad}.
Thus $(\E t_a)^2$ is at most its global rectangle probability by
Cauchy--Schwarz. Summing over slots, each with its own background,
\[
 mb\le\sum_a\E t_a
 \le\sqrt{(mb)^2\sum_a(\E t_a)^2}\le mb .
\]
Consequently $\E t_a=1/(mb)$ for every slot and $\sum_{a\in\Pi_i}t_a=b$
on every fiber, since all backgrounds have positive probability.

On a single fiber use the distribution $\nu(a)=t_a/b$ on positive
coordinates. Set $x_a=bt_a$, so $\E_\nu x=1$. Choose $\alpha\in[1,2]$
so that $y=\min(\alpha,1/x)$ has $\E_\nu y=1$. This follows by
continuity from $\min(2,1/x)\ge2-x$. The fractional choices
$z_a=x_ay_a$ (zero off the support) lie in $[0,1]$ and sum to $b^2$.
Their cost is controlled by
\[
 \E_\nu y^2=2\alpha-\alpha^2+\E_\nu(\alpha-1/x)_+^2
 \le2\alpha-\alpha^2+4\alpha^3/27\le5/4 .
\]
Indeed $(\alpha-1/x)_+^2/x$ peaks at $x=3/\alpha$ by differentiation,
and the cubic has derivative $4(\alpha-3/2)(\alpha-3)/9$.
Thus $\sum_{a\in\Pi_i}z_a^2/t_a\le5b^3/4$ with $0/0=0$ here.
Cauchy--Schwarz within each slot gives
\[
 \sum_a(\E z_a)^2\le\sum_a(\E t_a)\E(z_a^2/t_a)
 \le \frac{m}{mb}\cdot\frac{5b^3}{4}=\frac54 b^2 .
\]
Round independently once per block and background to a $b^2$-subset
with these inclusion probabilities. Such a distribution exists by
varying two fractional entries in opposite directions to the boundary
in both directions and mixing the endpoints recursively. A lone
fractional entry is impossible. For distinct backgrounds the expected
intersection is $\sum_a z_a(Z)z_a(W)$ within that block. At equality
the excess is at most $b^2$, and $\Pr[Z=W]\le2^{-(m-1)}$ by the
uniform outer bits. Averaging and fixing an outcome gives
$\sum_i\kappa_i\le5/4+m2^{-(m-1)}$ by \eqref{eq:f4-quota}.

\emph{Sharpness.}
Take $m=h$, $b=2h$ with $h\ge2$ a power of two. In each group of
$2h$ leaves put one bit of each row in the first half and $h$ bits
of the group's own row in the second half. The latter leaves have
the sibling property, so all $q_i=1$. Fix a row. At its leaf $j$
exactly $D_j=2^{l_j}$ rectangles are active on a common background,
where $l_j$ counts siblings containing that row. Their parities are
free and the leaf fixes the root parity. All $\log h$ siblings above
the groups contain the row. A first-half leaf has one further such
sibling at home and none away, while a second-half leaf has all of
them. Thus the pairs (number of leaves, $D_j$) are
\[
 (h-1,h),\qquad (1,2h),\qquad (h,2h^2).
\]
If $c_j$ is the mean number selected at $j$, then $c_j\le D_j$,
$\sum_j c_j=4h^2$, and the $mb$ slots there contribute at least
$c_j^2/(mb)$ to the sum of squared selection probabilities. The
minimum of $\sum_j c_j^2$ fills to a common level subject to the caps,
since shifting mass from a larger entry to a smaller uncapped one
decreases the cost. The three values are $h,2h,3h-1$.

Take all active slots of the first two types. Their probabilities
are equal within each leaf because the fixed sibling parities are
independent fair bits under the uniform physical background. For each
remaining leaf take $3h-1$ consecutive slots cyclically, starting at
the background index modulo $mb$. This is uniform since
$mb=2h^2$ divides $2^{2h(h-1)}$ (use $\log h\le h-1$). The quota
holds on every background and all the squared-sum bounds are tight.
Summing over rows and normalizing gives
\[
 \sum_i\kappa_i=
 \frac{(h-1)h^2+4h^2+h(3h-1)^2}{(2h)^3}
 =\frac54-\frac{3}{8h}+\frac1{8h^2} .\qedhere
\]
\end{proof}

Thus even an optimal tree can make the last term of
\eqref{eq:f4-overlap} as large as possible. The quota retains the
cost of supplying an entire inner partition on every common background,
which a single possible output in \eqref{eq:f4-replacement} cannot detect.

\subsection{All-Field Multiplicativity for Universal-Relation Composition}
\label{subsec:f4-ub}

We next give each block a separate pair of colors from
$[N]=\{0,1\}^b$. In $\KW_f\diamond U_b$ the inputs are $(u,X)$ and
$(v,Y)$ in $A_f\times[N]^m$ and $B_f\times[N]^m$, with promise
\[
 u_i\ne v_i\ \Longrightarrow\ X_i\ne Y_i\qquad(i\in[m]).
\]
Any oriented physical difference is a valid answer, even on an inactive
block. A field slot must obey its literal on the full respective input
domains. Only the sum-to-one identity is limited to promised pairs.
Write $S_{\F,A}(D)$ for the minimum number of slots when Alice's factor
in slot $a$ may use $u$ and $X_{J_a}$, with $J_a$ containing its
output block and $D_a=|J_a|\le D$. Bob is unrestricted.

\begin{theorem}[One-sided multiplicativity]\label{thm:f4-ub}
For every fixed $C>0$, every field $\F$ and nonconstant $f$,
\[
 S_{\F,A}(D)=\Theta_C(N\,\SP_\F(f))\quad(1\le D\le CN).
\]
In particular $\SP_\F(\KW_f\diamond U_b)=\Theta_C(2^b\,\SP_\F(f))$
whenever $m\le C2^b$. The constants are uniform in the field.
\end{theorem}
\begin{proof}
Refine each outer slot on its labelled block by the first differing
bit, its orientation and the common prefix. This partitions unequal
colors into $\sum_{j=1}^b2^j=2N-2$ rectangles. The promise ensures
that the refinement preserves the sum, proving the upper bound.

For $S$ slots define the column vectors
\[
 P(u,X)=(1,U_1,\ldots,U_S)^\top,\qquad
 Q(v,Y)=(1,-V_1,\ldots,-V_S)^\top .
\]
Their pairing vanishes on the promise and equals one whenever $X=Y$.
We extract an outer tiling by expanding diagonal rows in subspaces
labelled by the coordinates on which the physical colors agree.

\emph{Labelled increments.}
Choose nonempty $T_i\subsetneq[N]$ and $z_i\notin T_i$. Use subscripts
for products of color sets and $-I$ for the complement of $I$.
For $I\subseteq[m]$ and $c\in\{0,1\}^I$ put
\begin{align*}
 V_{I,c}&=\operatorname{span}\{P(u,X):u_I=c,\ X_I=z_I,\ X_{-I}\in T_{-I}\},\\
 W_{I,c}&=\sum_{L\subsetneq I} V_{L,c_L},\qquad
 \delta_{I,c}=\dim(V_{I,c}+W_{I,c})-\dim W_{I,c}.
\end{align*}
For each label choose $\delta_{I,c}$ generating rows forming a basis
modulo $W_{I,c}$. Expand $P(u,z)$ first modulo $W_{[m],u}$ and
recursively expand each remainder in the proper-subset spaces. Sizes
decrease strictly, so every coefficient can be fixed as a function
of $u$ supported on $u_I=c$. Each chosen row pairs to zero with
$Q(v,z)$ if $v_I=c$, because colors agree precisely on $I$ and the
promise holds. Empty labels thus vanish. Split each other Bob factor
according to the first $i\in I$ with $v_i\ne c_i$. The pieces have
outer literals $(i,1-c_i)$ and sum with their Alice coefficients to
$P(u,z)^\top Q(v,z)=1$. Hence
\begin{equation}\label{eq:f4-increments}
 \SP_\F(f)\le Z:=\sum_{I,c}|I|\delta_{I,c}.
\end{equation}

\emph{Charging different colors together.}
Write $B_j=T_j\cup\{z_j\}$, fix $y_j\in T_j$ and let $\Delta_J$
be the product over $j\in J$ of the commuting operators subtracting
the value with $X_j$ replaced by $y_j$. For fixed $J,c_J$ set
\[
 E_J=\operatorname{span}\{\Delta_J P(u,X):u_J=c_J,\ X_J\in B_J,\
                                       X_{-J}\in T_{-J}\}.
\]
The empty product is the identity. For $i\notin J$ let $D_i^J$ be the
dimension increase when $T_i$ alone is enlarged to $B_i$. Put
$r_\varnothing=S+1$ and $r_J=|\{a:J\subseteq J_a\}|$ for $J\ne\varnothing$.
Then
\[
 \dim E_J\le r_J,\qquad D_i^J\le r_{J\cup\{i\}} .
\]
Indeed, a mixed difference cancels every coordinate missing a required
block, also in characteristic two. Modulo $E_J$ each new generator
can further be differenced at $i$ by subtracting its old value at $y_i$.

For $I=J\cup\{i\}$ and either fixed $c_i$, vary $z_J=w$ over
$\Omega_J=\prod_{j\in J}(B_j\setminus\{y_j\})$, taking
$T_j=B_j\setminus\{w_j\}$ there. Keep all other data fixed. We claim
\begin{equation}\label{eq:f4-joint}
 \sum_{w\in\Omega_J}\delta_{I,c}(w)\le D_i^J .
\end{equation}
Apply $\Delta_J$ to the chosen representatives for each $w$. They
lie in the same enlarged space. Suppose a combination lies in $E_J$.
For fixed $w^*$ reduce modulo $W_{I,c}(w^*)$. Each term of an old
generator misses $i$, and has all the required labels wherever its
colors match $w^*$ on $J$. Hence it lies in this proper-subset sum.
In a chosen difference, every term using a base color misses that
coordinate of $w^*$, and the undifferenced term from any $w\ne w^*$
also misses a coordinate. Every missed color lies in the corresponding
old set for $w^*$. Only the original representatives for $w^*$ remain,
so all their coefficients vanish. This works for every $w^*$, proving
independence modulo $E_J$ and hence \eqref{eq:f4-joint}.

\emph{A random walk on the color sets.}
Independently permute the colors at each coordinate. Start $T_i$ with
the first $N/2$ colors and take $L=\lceil mN/8\rceil$ independent
uniform coordinate choices. On choosing $i$ adjoin the next color
unless $|T_i|=N-1$, called saturation. Always let $z_i$ be the next
color and $y_i$ the first one. Observe the walk after a uniform number
of steps in $\{0,\ldots,L-1\}$ independent of everything else.

Expand $|I|$ in \eqref{eq:f4-increments} by distinguishing $i\in I$
and writing $J=I\setminus\{i\}$. Condition on the observation time,
the choice history, the permutations outside $J$, and the unordered
$B_j$ and first colors on $J$. The last color of each such initial
segment is uniform among its nonfirst colors, independently. The
space $E_J$ and increase $D_i^J$ are fixed. By \eqref{eq:f4-joint}
the conditional mean of $\delta_{I,c}$ is at most
$(2/N)^{|J|}D_i^J$.

For fixed $J,c_J$, follow the same $E_J$ throughout the walk.
Its defining sets only grow. Given the permutations and choices
through step $t$, choosing any unsaturated $i\notin J$ next increases
its dimension by $D_i^J(t)$. Each such choice has probability $1/m$.
Sum the expected increments over $t=0,\ldots,L-1$ and average to get
\[
 \E\sum_{\substack{i\notin J\\ |T_i|<N-1}}D_i^J
 \le\frac mL\,\E[\dim E_J(L)-\dim E_J(0)]\le 8r_J/N .
\]
Let $n_i$ count selections of $i$ in the first $L-1$ steps.
Saturation at observation requires $n_i\ge N/2-1$. Thus
\[
 \Pr[|T_i|=N-1]\le2^{1-N/2}\E 2^{n_i}
 =2^{1-N/2}(1+1/m)^{L-1}\le2e^{-\eta N},
\]
where $\eta=(\ln2)/2-1/8>0$. This bound includes $N=2$.

There are $2^{|J|+1}$ choices of labels. Use the telescoping estimate
for unsaturated $i$ and $D_i^J\le r_{J\cup\{i\}}$ for saturated $i$.
With $x=4/N$ this yields
\begin{align*}
 \E Z
 &\le \frac{16}{N}\sum_J x^{|J|}r_J
       +4e^{-\eta N}\sum_J x^{|J|}\sum_{i\notin J}r_{J\cup\{i\}}\\
 &=\frac{16}{N}\Big(1+\sum_a(1+x)^{D_a}\Big)
       +4e^{-\eta N}\sum_a D_a(1+x)^{D_a-1}.
\end{align*}
The equality counts subsets of each $J_a$, with one distinguished
element outside the subset in the second sum. Since $D_a\le CN$,
$(1+x)^{D_a}\le e^{4C}$ and $N D_a e^{-\eta N}=O_C(1)$.
Thus $\SP_\F(f)\le\E Z=O_C(S/N)$, using $S\ge1$. Only integer
dimensions were averaged. Taking $D=m$ proves the unrestricted claim.
\end{proof}

\subsection{Plain-to-Strong Protocol Bridges Under Linear Access Budgets}
\label{subsec:f4-bridge}

Return to the full product of input classes of $f\diamond g$. A plain
protocol reports a differing physical bit $(i,j)$. A strong protocol
must also have $u_i\ne v_i$. In a deterministic binary tree the
transcript determines the speaker, whose bit splits only that side
of the current rectangle. Thus at a nonempty leaf the physical
difference has a fixed orientation, since the two sets of possible
bit values are disjoint. We consider two models of physical access,
with each party's own outer string always available.

\begin{itemize}[leftmargin=*,nosep]
\item Under a \emph{private path budget} $k$, each party privately
reads whole rows of its own input. The outer string, public transcript
and previous private reads determine all its actions, including read
addresses and timing. Only sent bits are public. On each execution the
union of row indices read by either side has size at most $k$.
An unread output row need not be charged.
\item Under \emph{per-leaf dependence} $d$, each nonempty leaf
$\ell$ reporting row $i$ has a set $J_\ell\ni i$ of size at most
$d+1$. Membership in each side of its rectangle on the full input
class depends only on that party's outer string and rows in $J_\ell$.
Internal messages are unrestricted.
\end{itemize}

\begin{theorem}[Linear budgets]\label{thm:f4-bridge}
Let $m=b$ and take independent uniform $f,g$. With probability
$1-2^{-\Omega(2^b)}$ every plain protocol $\Pi$ in either model
satisfies, for $h=k$ and $h=2(d+1)$ respectively, whenever $h\le b/2$,
\[
 D(\Pi)\ge 2b-\log\binom bh-O(\log b)
 \ge \big(2-H_2(h/b)\big)b-O(\log b).
\]
For fixed $0\le\alpha<1/2$ and $h\le\alpha b$ this exceeds
$(1+\varepsilon)b$ for every fixed $0<\varepsilon<1-H_2(\alpha)$
and sufficiently large $b$.
\end{theorem}
\begin{proof}
We show that a long enough prefix can be followed by an entire inner
problem in which every valid output is strong. The alternative would
give a short description of the outer truth table.

\emph{The inner problem.}
Alice holds $(a,c)\in A_g\times B_g$ and Bob holds
$(a',c')\in B_g\times A_g$. Find a differing bit in either pair,
specifying which pair. Write $D_{\mathrm{mix}}(g)$ for the minimum
depth. A protocol gives a formula on $2b$ bits separating the two
input classes. Prune empty branches and contract unary nodes. Use
oriented literals at leaves, OR at Alice nodes and AND at Bob nodes.
Indeed at an Alice node every positive input belongs to one child
side and each negative input to both, with the dual rule for Bob.
The same induction works with arbitrary separators at a cut of a tree.

A fixed formula separates these classes for at most $N+1$ tables.
Their positive sets form a chain, since for incomparable $U,V$ and
$x\in U\setminus V$, $y\in V\setminus U$, the pair $(x,y)$ would
have to be both accepted and rejected. There are at most $(32b)^s$
formulas with $s$ leaves, by recording fewer than $4^s$ ordered shapes
in preorder, at most $2^{s-1}$ gate choices and $(4b)^s$ literals.
Smaller formulas can be padded by duplicating a literal under OR.
Taking $s=\lfloor N/(4\log(32b))\rfloor$ and excluding constants,
the failure probability is at most $(N+1)2^{-3N/4}+2^{1-N}$.
Outside this event, $2^{D_{\mathrm{mix}}(g)}>s$ and hence
\begin{equation}\label{eq:f4-mix}
 D_{\mathrm{mix}}(g)\ge b-\log\log(32b)-2 .
\end{equation}

\emph{Certificates of arrival.}
Fix representatives $z^t\in g^{-1}(t)$ and put $Z(u)_i=z^{u_i}$.
At any node $w$ with physical rectangle $\mathcal X_w\times\mathcal Y_w$,
the representative inputs induce the outer rectangle $A\times B$
of strings whose representatives lie on the respective sides.
Consider only nonempty such rectangles. For each $u\in A$ a certificate
$P_u$ means
\[
 g^{\otimes m}(X)=u,\quad X_{P_u}=Z(u)_{P_u}
 \quad\Longrightarrow\quad X\in\mathcal X_w .
\]
Define $Q_v$ for $v\in B$ analogously. We can arrange
$|P_u\cup Q_v|\le h$ for every pair.

In the private model, use the rows read up to this transcript on
representatives. Given $u$ and the transcript, Alice's successive
actions are determined. Fixing those rows replays all her private
reads and messages up to $w$, giving the certificate. The same holds
for Bob. Every representative pair in the rectangle reaches $w$
together, so both histories occur in one execution and the joint
bound is $k$. In the leaf model fix $v_0\in B$ and for each $u$ take
$J_\ell$ at the leaf reached by $(Z(u),Z(v_0))$. The prescribed
values ensure membership in Alice's leaf side and hence her side at
$w$. Fixing $u_0\in A$ gives Bob's certificates. These two leaves
may differ, accounting for the factor two.

Call the certificates \emph{hitting} if $u,v$ differ somewhere on
$P_u\cup Q_v$ for every pair. If they fail to hit at depth $t$, fix
a witnessing pair publicly. On arbitrary mixed inputs substitute
simultaneously in every row
\[
 (X_i,Y_i)=
 \begin{cases}
 (z^{u_i},z^{u_i}) & u_i=v_i,\\
 (a,a') & (u_i,v_i)=(1,0),\\
 (c,c') & (u_i,v_i)=(0,1).
 \end{cases}
\]
Each side constructs its own input. The certificates are preserved,
so the whole mixed rectangle reaches $w$. Private states can be
recovered by local replay of the fixed prefix. All inactive rows
coincide physically, forcing a strong output whose row determines
the tag. Consequently
\begin{equation}\label{eq:f4-suffix}
 D(\Pi)\ge t+D_{\mathrm{mix}}(g).
\end{equation}
This always holds at $t=0$ by taking empty certificates.

\emph{Encoding a hitting rectangle.}
For $h\le m/2$ we exhibit a separator of $A$ from $B$ describable
in $O(m^2\binom mh)$ bits using a decoder depending only on $m,h$.
Hitting is impossible at $h=0$. Otherwise a uniform $2h$-set $T$
contains any given set of size at most $h$ with probability at least
$p=\binom{2h}h/\binom mh$, by extending the latter to size $h$.
A list of $\lceil(m\ln2+1)/p\rceil$ independent samples misses some
such set with probability at most $2^m e^{-m\ln2-1}<1$. Fix the
lexicographically first successful list $\mathcal T$ for the decoder.

Record which sets of size at most $h$ actually occur in
$\mathcal P=\{P_u:u\in A\}$, and for each $T$ on the list store
the $2h$-bit-input table
\[
 F_T(y)=\one[\text{some }u\in A\text{ has }P_u\subseteq T,\ u_T=y].
\]
The decoded function is
\[
 F(x)=\bigvee_{P\in\mathcal P}
       \ \bigwedge_{T\in\mathcal T:\,P\subseteq T} F_T(x_T).
\]
Every $u\in A$ is accepted using $P_u$. For $v\in B$ and each
occurring $P$, the joint width gives $|P\cup Q_v|\le h$. Some $T$
covers this union. A witness to $F_T(v_T)=1$ would agree with $v$
on the union of its own certificate and $Q_v$, contradicting hitting.
Thus $F$ rejects $B$. The occurrence bits cost at most
$(h+1)\binom mh$. The tables cost $4^h\lceil(m\ln2+1)/p\rceil$
bits, within the claimed bound since
$4^h\le(2h+1)\binom{2h}h$ by the largest binomial coefficient.

\emph{Counting prefixes.}
Let $c_{m,h}$ be the preceding description length (zero for $h=0$)
plus $6+\lceil\log(2m)\rceil$, and set
\[
 t=\max\{0,\lfloor m-\log c_{m,h}-2\rfloor\}.
\]
If $t>0$, cut the representative tree at depth $t$, keeping earlier
leaves. Every actual leaf separates its outer rectangle by a literal,
since equal outer bits give identical representative rows. If every
remaining cut node has hitting certificates, insert the encoded
separators there. Prune empty branches and contract unary nodes.
Joining by OR and AND as above computes all of $f$. With at most
$2^t$ terminals this takes at most $2^t c_{m,h}\le2^{m-2}$ bits.
Indeed two preorder bits per node specify OR, AND, literal or encoded
separator, followed at terminals by the corresponding fixed-length
data. There are fewer than twice as many nodes as terminals. Pad to
the length bound. Neither the representatives nor message functions
enter the decoder.

Thus for fixed $h$ this possibility has probability at most
$2^{-3\cdot2^m/4}$ over $f$. Excluding constants and taking a union
bound over all widths, some cut node fails to hit for every such
protocol with $t>0$, except with probability $2^{-\Omega(2^m)}$.
Together with the root case, \eqref{eq:f4-suffix} now gives
\[
 D(\Pi)\ge D_{\mathrm{mix}}(g)+m-\log\binom mh-O(\log(m+1)).
\]
Intersect with \eqref{eq:f4-mix} and set $m=b$. The binomial bound
in Lemma~\ref{lem:f4-area} gives $\log\binom bh\le bH_2(h/b)$,
also at zero. Finally $H_2'(x)=\log((1-x)/x)>0$ for $0<x<1/2$,
giving the strict gain claimed.
\end{proof}

\begin{remark}[The half-width boundary]\label{rem:f4-half}
At $h=\lfloor m/2\rfloor$, $m\ge2$, a short prefix can already hit
everywhere on representatives. For $m=2h$ exchange the Hamming weights
$p=|u|$, $q=|v|$. If equal, Alice chooses the positions of a minority
symbol in $u$ (break ties arbitrarily). Agreement there would force
equality. If $p<q\le h$, Bob chooses his ones. If $p<q$ and $q>h$,
Alice chooses $\min(h,m-p)>m-q$ zeros. Reverse roles for $p>q$.
The other set is empty. For odd $m$ exchange the first bits and use
that singleton if different, otherwise apply the even rule to the
rest. The chooser can check the selected rows against representatives
and send one success bit. These are hitting certificates at the
resulting representative nodes. This limits the prefix argument
without bounding the cost of finishing the protocol.
\end{remark}

%% file: sections/sec5-watershed-and-double-random.tex
\section{Pure-Field Collapse and Non-Negative Double-Random Bounds}
\label{sec:f5}

At zero cross-block dependence a single inner table must serve many
outer cells.  In the cancellation-allowing field relaxation below,
cancellation lets the same slots transmit
all those answers at essentially the worst-case cost of one scalar
problem.  Non-negativity changes the geometry of coefficient extraction.
Disjointness further lets us count exactly how many slots fire together.

Write $N=2^b$ and use binary logarithms except for $\ln$.
Random tables have independent fair entries, and
double-random means independent uniform $b$-bit functions $f,g$.
We write $\lesssim$ for an inequality up to an absolute constant.
On $A_h=h^{-1}(1)$ and $B_h=h^{-1}(0)$, literal $(j,c)$ requires
Alice's bit $1-c$ and Bob's bit $c$.  A slot is a product of two
functions supported on the respective sides of its literal.
For a matrix target $C$ on $X\times Y$ the equation for $s$ slots is
\begin{equation}\label{eq:f5-target}
 U(x)V(y)^\top=C\qquad(x\in A_h,\ y\in B_h).
\end{equation}
The two matrices have sizes $|X|\times s$ and $|Y|\times s$, with
columns corresponding to slots.  We use non-negative entries for
$S_{\AT}(C,h)$, binary entries with integer addition for $S_{01}(C,h)$,
and field entries and arithmetic for $S_{\mathbb K}(C,h)$.  These
quantities minimize $s$.  In particular $T_h=S_{01}([1],h)$ and
$\SP_{\mathbb K}(h)=S_{\mathbb K}([1],h)$.

\paragraph{The outer blocks.}
The composition $f\diamond g$ applies $f$ to the vector of block
values of $g$.  At $d=0$, a slot reporting a bit in block $i$ sees
on each side just that side's entire vector of block values and the
physical input in block $i$.  Write $S_{\mathbb K}^{(0)}(f,g)$ for
the least number of such literal slots summing to one over $\mathbb K$
on every positive-negative input pair.
Assume $g$ is nonconstant.  Fix the outer pair $(u,v)\in A_f\times B_f$.
The sum in each block is constant on the corresponding inner fibers,
since varying them leaves all other contributions fixed.  If $u_i=v_i$,
identical inner inputs give zero.  Thus splitting by $\lambda=(i,c)$
gives
\begin{equation}\label{eq:f5-blocks}
 \sum_\lambda C_\lambda=J,\qquad
 \supp C_\lambda\subseteq\{(u,v):u_i=1-c,\ v_i=c\},
 \qquad h=g\oplus c
\end{equation}
with \eqref{eq:f5-target} in each block, padding by zero outside its
outer rectangle.  Here $J$ is all ones.  For non-negative factors
each nonempty slot has a unique polarity.  Indeed the sets of possible
outer bits on its two supports are disjoint, since witnesses at equal
bits could be combined to make a zero block positive.  Over a field
one may copy a slot into both polarities at cost at most two.
Conversely, restricting the factors to the indicated outer sides and
using them in their respective physical blocks realizes any such sum.

\subsection{Pure-\texorpdfstring{$\F_2$}{F2} Collapse and Outer Selector Covers}
\label{subsec:f5-collapse}

For $1\le K\le D$ let $\mathcal L_0(D,K)$ be the largest number of
addresses admitting matrices $B_j$ of order $D$ and ends $P_i,Q_i$
of sizes $K\times D,D\times K$ over $\F_2$ with
\[
 P_i B_j Q_i=\one[i=j]I_K,\qquad P_i Q_i=0 .
\]
The second condition is neutrality.  Applying the readouts to a linear
relation shows that the $B_j$ are independent, giving the ceiling $D^2$.

\begin{theorem}[Pure-field collapse]\label{thm:f5-collapse}
For every sufficiently large $D$ there is a $K=D^{1-o(1)}$ with
$\mathcal L_0(D,K)=D^{2-o(1)}$.  For every pair of $b$-bit Boolean
functions,
\begin{equation}\label{eq:f5-collapse}
 S_{\F_2}^{(0)}(f,g)\le 2^{b/2+O(b^{2/3}(\log b)^{1/3})}.
\end{equation}
The same size bound holds with unrestricted cancellation over any field.
Consequently no lower bound valid for all solutions of these field
equations can gain a fixed positive exponent over $1/2$, even on
double-random inputs.
\end{theorem}

\begin{proof}
\emph{Address tests.}
For integers $t,w\ge1$, $R\ge2$, put
$e=\lceil\log(2tR^{w+1}+2)\rceil$, $q=2^e-1$, and $G=\Z/q\Z$.
Partition the nonzero points of $\{0,\ldots,R^w-1\}^{2t}$ into shells
$\mathcal A_H$ of squared Euclidean norm $H$.  Some shell contains
at least $(R^{2tw}-1)/(2tR^{2w})$ points.  Write
$x=\sum_{j=0}^{w-1}R^jx^{(j)}$ in base $R$.  For $x\in\mathcal A_H$
and $y\in\mathcal A_H\cup\{0\}$,
\begin{equation}\label{eq:f5-shell}
 \langle x^{(j)},y-x\rangle=0\pmod q\quad(0\le j<w)
 \quad\Longleftrightarrow\quad y=x .
\end{equation}
Indeed each integer product sum has modulus below $2tR^{w+1}<q$.
Vanishing gives $\langle x,y\rangle=H>0$, excluding zero and giving
$\|x-y\|_2^2=0$ on the shell.  The converse is immediate.

\emph{Weyl averaging.}
In $E=\F_{2^e}$ choose $\omega$ of order $q$.  To recall existence,
the roots of $T^{2^e}-T$ in a splitting field are distinct and closed
under addition, multiplication and nonzero inversion, hence form $E$.
A finite multiplicative subgroup of a field is cyclic since its exponent
is attained by multiplying elements of maximal prime-power orders,
and the root bound for $T^n-1$ forces that exponent $n$ to be the
group size.  The geometric sum $\sum_{s\in G}\omega^{sc}$ equals
$\one[c=0]$ for $c\in G$, as $q=1$ in $E$.

On the basis indexed by $z\in G^t$ put
$W(a,b')e_z=\omega^{\langle b',z\rangle}e_{z+a}$.
Multiplying on a basis vector gives the factor
$\omega^{\langle d,a\rangle}$ in
$W(c,d)W(a,b')=\omega^{\langle d,a\rangle}W(a+c,b'+d)$.
Thus for $\ell_x(s)=\sum_j s_jx^{(j)}=(u,v)$, $s\in G^w$, the
matrix $T_{x,s}=W(-v,u)$ conjugates $W(y)$ to
$\omega^{\langle\ell_x(s),y\rangle}W(y)$.  Put
$B_y=I_{q^w}\otimes W(y)$ and form a block row and column from
\[
 P_{x,s}=\omega^{-\langle\ell_x(s),x\rangle}W(x)^{-1}T_{x,s},
 \qquad Q_{x,s}=T_{x,s}^{-1}.
\]
On each shell, including $y=0$ as a possible table entry,
\begin{align*}
 P_x B_y Q_x
 &=W(x)^{-1}W(y)\prod_{j=0}^{w-1}
    \sum_{a\in G}\omega^{a\langle x^{(j)},y-x\rangle}
 =\one[x=y]I_{q^t}
\end{align*}
by \eqref{eq:f5-shell}.  Since $B_0=I$, this is neutral.
Replacing each scalar by its matrix of multiplication on $E$ over
$\F_2$ preserves products and identities.  We obtain
$D_t=e q^{t+w}$ and $K_t=e q^t$ using the largest shell.

Take $R=t\ge4$, $w=\lceil\sqrt t\rceil$.  Then
$\log q=(w+2)\log t+O(1)$, so $\log D_t=t^{3/2}\log t+O(t\log t)$,
$\log K_t=\log D_t-O(t\log t)$, and the log shell size is at least
$2\log D_t-O(t\log t)$.  Consecutive log dimensions differ by
$O(t\log t)$.  Taking the largest $t$ with $D_t\le D$ and padding the
ends with zeros and the middle matrices by direct sums with identities
proves the capacity assertion.

\emph{From all shells to a local product.}
We need a single representation of $I_K$ in \eqref{eq:f5-target}
for $h=g$ with $K\ge\sqrt N$.  Set
\[
 n=b+1,\quad l=\lceil\log(2n)\rceil,\quad R=2^l,\quad
 w=\lceil(n/l)^{1/3}\rceil,\qquad t=\lceil n/(2wl)\rceil .
\]
Prepend a one to the input $x$, pad with zeros to $2twl$ bits,
and read $t$ successive blocks of $2wl$ bits as pairs of $w$-digit
base-$R$ integers.  Grouping the first and second coordinates gives
an injective nonzero address $\widehat x$.  Its squared norm
$H(x)=\sum_{j=1}^t h_j(x_{[j]})$ adds the local sums of squares and
is at most $H_*=2tR^{2w}$.  With $q,e$ as above set
\[
 F_H=\sum_{z:H(z)=H}g(z)W(\widehat z),\qquad
 g(x)I_{q^t}=\sum_{H=1}^{H_*}\sum_{s\in G^w}
       \one[H(x)=H]P_{\widehat x,s}F_HQ_{\widehat x,s}.
\]
The identity follows by the shell readout.  For fixed $H,s$, the
two ends factor over the $t$ coordinates by the Weyl formula and
additivity of the phase.  Write them as products of $P_j,Q_j$
acting on tensor coordinate $j$ and by identity elsewhere, each
depending only on $x_{[j]}$.  On states $0,\ldots,H$ let $N_j$
shift by $h_j(x_{[j]})$, killing overflow.  The summand equals
\[
 (e_H^\top\otimes I)\,
 \prod_{j=1}^t(N_j\otimes P_j)\,(e_0\otimes F_H)
 \prod_{j=1}^t Q_j .
\]
Indeed all increments are non-negative.  Intermediate dimensions
are at most $(H_*+1)q^t$.

\emph{Telescoping.}
Subtract the evaluations at $x\in A_g$ and $y\in B_g$.  In each
product replace factors from left to right, going from $y$ to $x$.
Every nonzero difference has an $x$ prefix, a local difference
$A_j(x_{[i]})-A_j(y_{[i]})$, and a $y$ suffix.  Enumerate the at most
$R^{4w}$ ordered pairs of distinct realizable patterns $(a,c)$
in that block.  Multiply the prefix by $\one[x_{[i]}=a](A_j(a)-A_j(c))$
and the suffix by $\one[y_{[i]}=c]$.  Expanding their product along
the shared dimension gives at most $(H_*+1)q^t$ slots.  Each uses any
differing bit with Bob's value from $c$, necessarily a physical bit
since padding is fixed.  Restricting scalars splits each field outer
product into $e$ binary ones by expanding the new intermediate
dimension.  Hence $K=e q^t\ge2^{twl}>\sqrt N$ and
\[
 S_{\F_2}(I_K,g)
 \le e H_*q^w(2t)R^{4w}(H_*+1)q^t
 \le 12 e t^3R^{8w}q^{t+w}.
\]
Here $twl=n/2+O(wl)$ and $\log q=(w+1)l+\log t+O(1)$.
The logarithm of the last bound is at most
$b/2+O((t+w^2)\log b)=b/2+O(b^{2/3}(\log b)^{1/3})$.

\emph{Attaching the outer function.}
Constant functions give empty domains.  Otherwise split outer inputs
as $(a,c),(a',c')$ into halves of lengths $\lfloor b/2\rfloor$ and
$\lceil b/2\rceil$.  When $f(a,c')=1$ specify $a$ and the first
difference of $a,a'$.  Bob can check the branch and this difference.
Otherwise specify $c'$ and the first difference of $c,c'$, checked
by Alice.  The required difference exists by the endpoint values.
The specified string fixes the polarity, so these are disjoint literal
rectangles totaling $O(b\sqrt N)$.  Group by literal and batch at most
$K$ rectangles at a time.  Each batch is $AB^\top$ with $K$ columns
of side indicators, padded by zeros.  Multiplying the inner factors
of $I_K$ on the left by $A,B$ realizes the batch, transposing and
reversing literals for $\neg g$.  There are at most
$2b+O(b\sqrt N/K)=O(b)$ batches.  Equation~\eqref{eq:f5-blocks}
gives \eqref{eq:f5-collapse}.

Over any other field choose an invertible integer $q$ among
$2tR^{w+1}+1,2tR^{w+1}+2$.  The $q$ distinct roots of $T^q-1$ in a
splitting field form a cyclic group as above.  Adjoining a generator
costs degree at most $q$.  Insert $q^{-w}$ in the block row to
normalize the sums.  Scalar restriction now costs at most $q$,
adding only $O(w\log b)$ bits to the log size, and the same
telescoping and batching apply.
\end{proof}

A strong $D$-label cover uses rectangles with nonempty sets of at most
$D$ literals valid throughout the rectangle.  Intersecting rectangles
must have a common label.  Write $C_D$ for minimum cover size, also
on $\NEQ_m$, the relation on all unequal ordered $m$-bit strings.

\begin{theorem}[Pure outer selector closure]\label{thm:f5-selector}
For every $m$-bit $f$ and $D\ge1$,
\[
 C_D(f)\le C_1(f)\le C_1(\NEQ_m)\le2^{O(\sqrt{m\log(2m)})}.
\]
\end{theorem}
\begin{proof}
The first inequalities follow by allowing singleton sets and
restricting the domain.  Write $R(m)=C_1(\NEQ_m)$, nondecreasing
by padding both inputs with the same zeros.  For $m\le3$ use singleton
cells.  Split larger inputs $u,v$ into left and right halves of lengths
$a=\lfloor m/2\rfloor$, $c=m-a$, and write
$u\oplus v=(x,y)$.  Put $e=\lceil\log(2m)\rceil$,
$k=\lceil\sqrt{c/e}\rceil$, $h=\lceil c/(ke)\rceil\le k$.
Pack a right string $z$ linearly into a $k\times h$ coefficient
matrix over $\F_{2^e}$ by zero padding.  Its rows give polynomials
$p_{z,j}$ of degree below $h$.  Write $E_i(z)$ for their vector of
values at the $i$th of $a$ distinct field points $\alpha_i$.

Branch left if some $x_i=1$ has $E_i(y)=0$.  Certify this by $i$,
the oriented difference and the common value $E_i(u_R)=E_i(v_R)$.
These are rectangle tests with $2a\,2^{ke}$ choices.  Intersect each
with the recursive left cover and inherit its label.

Otherwise $y\ne0$, since $y=0$ would force $x=0$.  Specify $j$ and
the two distinct polynomials $p_{u_R,j},p_{v_R,j}$, each checked by
its own party.  Their difference has at most $h-1$ roots among the
$\alpha_i$.  At each such $i$ certify either a common left bit or a
differing bit of the two $ke$-bit evaluations, with orientation.
There are $2+2ke$ choices.  At every other point the evaluations
already differ.  Thus the tests certify exactly the right branch
collectively, and every pair in it admits such a certificate by
injectivity.  Intersect with the recursive right cover and inherit
its label.  Different branches cannot meet, and within either branch
consistency follows from the same recursive cover regardless of
certificate.  Hence
\[
 R(m)\le\bigl(2a\,2^{ke}+k\,2^{2he}(2+2ke)^{h-1}\bigr)R(c).
\]
The log multiplier is $O(\sqrt{m\log(2m)})$ since $h\le k$ and
$ke=O(\sqrt{m\log(2m)})$.  Until the base case, $c\le 2m/3$,
so the log costs sum geometrically.
\end{proof}

\begin{remark}[Half rank and one-sided approximation]\label{rem:f5-switch}
The shell construction has $K/D=q^{-w}$ before padding.  At $D=2K$
the minimum-storage regenerating (MSR) subspace bound is
$\mathcal L_0(D,K)\le2\ln D/\ln(4/3)$.  Indeed $H_i=\operatorname{im}Q_i=\ker P_i$,
$B_iH_i\oplus H_i=\F_2^D$, and $B_jH_i\subseteq H_i$ for $j\ne i$.
In the algebra $\mathcal A$ preserving the first $i-1$ spaces let
$\pi(T)$ be $T|_{H_i}$ modulo $H_i$.  The four images under $\pi$ of
$T,TB_i,B_iT,B_iTB_i$ determine $T$.  If all vanish, $T$ and $B_iT$
both map the whole space into $H_i$, forcing $T=0$.
Thus $\rank\pi\ge\dim\mathcal A/4$ and imposing $H_i$ contracts
dimension by a factor at most $3/4$.  The identity survives.

A separate existence obstruction proved in Theorem~\ref{app:thm-switching}
uses two dictators and a genuine $O(b\sqrt N)$-slot binary partition.  An inner input bit
controls each layer of wire swaps on $2^{\lfloor b/5\rfloor}$ wires.
The resulting permutations of Walsh columns give terminal slices
with flat nonzero spectra after projection.  In a block on $X\times Y$
with $r\sigma_r(C/\sqrt{|X||Y|})=\Theta(1)$ at $r=\Theta(\sqrt N)$,
keeping $V$ fixed forces every literal-supported real fit $\widetilde U$
of total slice rank $\sum_a\rank(\widetilde U_a)=o(N^{7/10})$ to incur
nuclear norm $\Omega(b)$ for the matrix of residual blocks
$(\widetilde U(x)-U(x))V(y)^\top/\sqrt{|A_g||B_g||X||Y|}$ stacked
over $x,y$.  A transposed copy on disjoint rows and columns obstructs
either choice of fixed side.  This example concerns fitting a given
factorization, leaving joint retiling open.
\end{remark}

\subsection{Non-Negative Matrix Extractors and Cross-Address Barriers}
\label{subsec:f5-geometry}

For $0\ne C\in\R_{\ge0}^{u\times v}$ define $\mathcal L_+(D;C)$
by the readouts $P_iB_jQ_i=\one[i=j]C$ with all three factors
non-negative, middle dimension $D$, and no neutrality requirement.
Use $\mathcal L_{0,+}$ for the neutral version.  Write
$\RS_{\mathrm{bip}}(D,K)$ for the maximum number of edge-disjoint
$K$-edge matchings on two copies of $[D]$, each induced in their
union.  A superscript $\mathrm{disj}$ requires the two endpoint
sets of each matching to be disjoint as index sets.

\begin{theorem}[Universal K\"onig equivalence]\label{thm:f5-konig}
For $K=\rankp(C)$,
\[
 \mathcal L_+(D;C)=\RS_{\mathrm{bip}}(D,K)\le D^2/K,\qquad
 \mathcal L_{0,+}(D;C)=\RS_{\mathrm{bip}}^{\mathrm{disj}}(D,K).
\]
Both vanish for $K>D$.  In particular at $K=D^{1-o(1)}$ even the
first capacity is at most $D^{1+o(1)}$.
\end{theorem}
\begin{proof}
Let $R_i,T_i$ index the nonzero columns of $P_i$ and rows of $Q_i$.
For $j\ne i$ each entry of $B_j$ on $R_i\times T_i$ must vanish,
since a positive entry there contributes positively to some output.
Similarly neutrality forces $R_i\cap T_i=\varnothing$.
A vertex cover of the support of $B_i[R_i,T_i]$ yields a non-negative
decomposition with one term per vertex, by taking covered rows and then
remaining portions of covered columns.  Multiplying by the ends shows
the cover has size at least $K$.

To see the matching implication, start from unmatched left vertices
of a maximum matching and traverse unmatched edges to the right and
matched edges back.  No unmatched right vertex is reached, by
maximality of the size.  Unreached left and reached right vertices
cover all edges and include exactly one endpoint of each matched
edge and no unmatched vertices.  Thus we can keep $K$ matched edges
of each color.  Exclusion of the other colors gives inducedness.
Conversely put unit weights on each matching in its own $B_i$ and
zeros elsewhere.  Selecting the ordered left rows and paired right
columns reads $\one[i=j]I_K$, neutrally for disjoint index sets.
Pre- and postmultiply the selectors by non-negative factors of $C$
of inner dimension $K$.  Counting the distinct edges gives the bound.
\end{proof}

\begin{corollary}[Even half rank]\label{cor:f5-half}
For even $D$ and $\rankp(C)=D/2$, both capacities are $\Theta(\log D)$.
\end{corollary}
\begin{proof}
For $M$ matchings encode left vertices by their color incidence
strings and right vertices by complemented incidence strings.  The
two original color sets on an edge share exactly its own color.
Thus the Hamming distances $h_{uv}$ on the edge set $E$ satisfy
\[
 \sum_{uv\in E} h_{uv}=(M+2)|E|-\sum_v\deg(v)^2\le2|E|
\]
by average degree $M/2$.  Split all $2D$ vertices recursively by
bits in uniform random order.  An edge is first split by its own
color with probability $1/h_{uv}$, so at least $|E|/2$ edges are
counted in expectation by convexity.  At a node of size $s$ split
in proportions $p,1-p$, counted edges form a matching of size at
most $s\min(p,1-p)\le sH_2(p)/2$ by concavity.  Subtracting child
values of $s\log s$ from the parent gives $sH_2(p)$, so summing
gives $|E|/2\le D\log(2D)$ and $M\le4\log(2D)$.

For large even $D$ take the largest power of two $a\le(\log D)/3$.
On the $a$-cube use the $2a$ directed coordinate flips, one color per
coordinate and starting bit.  Only that flip crosses its directed cut.
On the $B=\binom{2a}a$ subsets of size $a$ of $[2a]$, color $i$
matches sets containing $i$ to those omitting it by replacing $i$
with one new element.  The allowed graph is $a$-regular on equal
shores, hence has a perfect matching by the cover argument since
each vertex covers at most $a$ edges.  Only color $i$ loses $i$.
Both constructions are neutral.  Counting factors of two in the
factorials gives $\sum_{j\ge1}(\lfloor2a/2^j\rfloor-
2\lfloor a/2^j\rfloor)=1$, so $B/2$ is odd.  Choose
$0\le j<2^{a-1}$ with $jB\equiv D\bmod 2^a$.
As $jB\le2^{3a}\le D$, disjoint copies of the two constructions
fill $D$, merging like colors.  Each matching still has size $D/2$,
and $2a=\Omega(\log D)$.
\end{proof}

\paragraph{A common cut through the table.}
A product $H(x)=P_xFQ_x$ yields a difference by telescoping.
With the $x$ prefix and $y$ suffix, all terms to the right of $F$
sum to $H(x)-P_xFQ_y$.  Direct sums combine chains with the same cut.
We bound this aggregate, allowing cancellation within it.  We use
$\|\cdot\|_F$ for Frobenius norm, $\|\cdot\|_{\max}$ for the largest
absolute entry, $\|\cdot\|_*$ for the sum of singular values, and
$+$ as a superscript for the Moore--Penrose inverse.

\begin{theorem}[Global cross-address barrier for a fixed dictionary]
\label{thm:f5-cross}
For each $f$ fix, before drawing $g$, a dictionary of $2^{o(N)}$
choices in total (uniform in $f$) of real matrix families
$P_z\in\R^{X\times d}$, $Q_z\in\R^{e\times Y}$, $z\in\{0,1\}^b$,
where $1\le |X|,|Y|\le N$.  Here $d,e$ denote cut widths and
$B_*\ge 0$ denotes the cross-error budget.
Consider double-random continuous $d=0$ tilings of size $S$.
Require each nonzero block $C=C_\lambda$ in \eqref{eq:f5-blocks}
on its outer rectangle to admit dictionary ends and a real $d\times e$
table $F$ such that, for $A=A_h,B=B_h$ in its polarity,
\begin{equation}\label{eq:f5-cut}
 \begin{split}
 H(z)&=P_zFQ_z,\qquad H(x)-H(y)=C\quad(x\in A,\ y\in B),\\
 \sum_{x\in A,\,y\in B}\|H(x)-P_xFQ_y\|_F^2
 &\le N^2|X||Y| B_*^2 .
 \end{split}
\end{equation}
Zero padding to the full outer domain is also allowed.  With probability
$1-2^{-\Omega(N)}$, simultaneously even for $C,F$ chosen after $g$,
some block satisfies
\[
 (B_*+1)\sqrt{de}\gtrsim N^{3/4}/b^{11/4}.
\]
In particular, for uniform budgets $B_*\le2^{o(b)}$ and
$d,e\le S2^{o(b)}$ in every block, $S\ge2^{(3/4-o(1))b}$.
\end{theorem}
\begin{proof}
\emph{1. An outer block with many singular values.}
We first prove a scalar coding bound for random $f$.  Suppose $s\le N$
signed literal slots with factors bounded by $N$ give a product
$UV^\top$ whose residual from $J$, divided by $\sqrt{|A_f||B_f|}$,
has nuclear norm $\nu\le10^{-6}$.  Assume both fibers nonempty,
an event of probability $1-2^{1-N}$.  Form columns
$p_x=(U(x),1)^\top$, $n_y=(V(y),-1)^\top$ from the respective
factor rows.  Set
\[
 G=\E_x p_xp_x^\top,\quad M=\E_y n_yn_y^\top,\quad
 L=(M^{1/2}GM^{1/2})^{1/2}+N^{-3}I,\qquad D=M^{1/2}L^{-1/2}.
\]
The trace of the square root in $L$ equals $\nu$.  Indeed the
normalized residual is the product of the two row stacks scaled by
the inverse square roots of their sizes, the second transposed.
Its squared singular values are the nonzero eigenvalues of
$M^{1/2}GM^{1/2}$ with zeros appended as needed.  With
$z_y=L^{1/2}(M^+)^{1/2}n_y$ we have $Dz_y=n_y$ since
$n_y\in\operatorname{im}M$.  Taking traces gives
\[
 \E_x\|D^\top p_x\|_2^2
 =\sum_j\frac{\sigma_j^2}{\sigma_j+N^{-3}}\le\nu,\qquad
 \E_y\|z_y\|_2^2\le\operatorname{tr}L\le2\cdot10^{-6},
\]
where $\sigma_j$ are the residual singular values.
Except on a $10^{-3}$ fraction of each fiber both respective norms
are at most $1/4$ by Markov's inequality.  At a good negative $y$
any candidate $p$ legal for Alice there with last entry one has
$p^\top n_y=-1$, hence $\|D^\top p\|_2\ge4$.
Round $D$ to mesh $N^{-6}$.  Its norm is at most
$N^{3/2}\sqrt{\operatorname{tr}M}\le 2N^3$, and the change in
$\|D^\top p\|_2$ is below $1/4$ for all candidates bounded by $N$,
by the Frobenius error bound.  Accept if any such legal candidate
has rounded norm at most one.  The matrix and labels cost
$O(b(s+1)^2)$ bits.

For $0<a<1/2$ write $H_2(a)=-a\log a-(1-a)\log(1-a)$.
Then $\sum_{j\le an}\binom nj\le2^{nH_2(a)}$ because each such
string has probability at least $2^{-nH_2(a)}$ under independent
Bernoulli bits of parameter $a$.  Each description thus covers
at most $2^{NH_2(10^{-3})}$ tables.  Counting strings gives
$s\ge c\sqrt{N/b}$ except with probability $2^{-\Omega(N)}$, for
some absolute $c>0$.  Put $r_0=\lfloor c\sqrt{N/b}\rfloor$ and
$\sigma=10^{-7}/(br_0)$.  Truncate the singular expansions of all
$C_\lambda/\sqrt{|A_f||B_f|}$ below $\sigma$.  If fewer than $r_0$
terms survive in total, the error in their sum has rank at most $r_0$
(including $J$) and operator norm at most $2b\sigma$.  Its nuclear
norm is at most $2br_0\sigma$.  Undoing normalization and splitting
each singular value evenly gives legal signed slots since the nonzero
singular vectors respect the outer rectangle.  Each factor is bounded
by $N$ since $0\le C_\lambda\le J$.  This contradicts the scalar
bound.  Hence some block satisfies
\begin{equation}\label{eq:f5-spectrum}
 \sigma_r(\bar C)\ge\sigma,\qquad
 \bar C=C/\sqrt{|X||Y|},\qquad
 r=\lfloor r_0/(2b)\rfloor\asymp\sqrt N/b^{3/2}.
\end{equation}
Restricting to its rectangle can only improve the normalization.

\emph{2. Recording a covariance.}
Given $n$ fixed vectors in $\R^d$, any sum $G$ of a subset of their
outer squares has a record of $O(d\log(2n))$ bits specifying
$G/4\preceq H\preceq9G$.  We give the details because the fibers used
below depend on the random table.

First consider $\sum_i v_iv_i^\top=I_m$.  Starting with $Z=0$ and
barriers $l=-4m,u=4m$, keep $lI\prec Z\prec uI$ and both potentials
$\Phi^u=\operatorname{tr}((uI-Z)^{-1})$,
$\Phi_l=\operatorname{tr}((Z-lI)^{-1})$ at most $1/4$.
Set $u'=u+4$, $l'=l+1$, $D=u'I-Z$, $E=Z-l'I$.
Every old lower gap is at least four, so $E\succ0$ and
$\Phi_{l'}\le1/3$.  Differences of reciprocal gaps give
$\Delta_u=\Phi^u-\Phi^{u'}\ge4\operatorname{tr}D^{-2}$ and
$\Delta_l=\Phi_{l'}-\Phi_l\le\operatorname{tr}E^{-2}$.  Put
\[
 U(v)=\frac{v^\top D^{-2}v}{\Delta_u}+v^\top D^{-1}v,\qquad
 L(v)=\frac{v^\top E^{-2}v}{\Delta_l}-v^\top E^{-1}v .
\]
The identity sum gives $\sum_i U(v_i)\le1/2$ and
$\sum_i L(v_i)\ge2/3$.  Choose $v=v_i$ and $t>0$ with
$U(v)<1/t<L(v)$.  Adding $tvv^\top$ increases the shifted upper
potential by $v^\top D^{-2}v/(1/t-v^\top D^{-1}v)<\Delta_u$
and decreases the shifted lower one by
$v^\top E^{-2}v/(1/t+v^\top E^{-1}v)>\Delta_l$.
These identities follow by multiplying out
$(D-tvv^\top)^{-1}=D^{-1}+D^{-1}vv^\top D^{-1}/(1/t-v^\top D^{-1}v)$
and its plus version.  The first denominator ensures positive
definiteness by conjugation with $D^{-1/2}$.  Thus after $8m$
updates the barriers are $4m,36m$.  Divide by $4m$ and undo whitening
on the image to approximate any covariance between factors one and
nine using at most $8d$ weighted terms.

For nonzero $G$ first discard summands with $v_i^\top G^+v_i<1/(4n)$.
Each is bounded by $G/(4n)$ by whitening, so at least $3G/4$ remains.
Apply the preceding construction and combine repeated terms.
Each weight is at most $36n$ since $a_iv_iv_i^\top\preceq9G$
implies $a_iv_i^\top G^+v_i\le9$.  Discard weights below $1/(4n)$
at cost at most $G/4$ and round the others down to powers of two.
This yields the claimed bounds using only indices and dyadic exponents.
Use the empty record for zero.

\emph{3. The centered identity test.}
For a random $h$ on $N$ addresses consider a fixed dictionary of
$2^{o(N)}$ ends of shapes $K\times d,e\times K$ with
$(d+e)\log(2NK)=o(N)$ uniformly.  We claim that except with
probability $2^{-\Omega(N)}$ every table $F$ satisfies
\begin{equation}\label{eq:f5-centered}
 \begin{split}
 \max_z\|P_zFQ_z-(h(z)-1/2)I_K\|_{\op}\le1/100
 \quad\Longrightarrow\quad
 \left(\sum_{A\times B}\|P_xFQ_y\|_F^2\right)^{1/2}
 \gtrsim\frac{(NK)^{3/2}}{\sqrt{de}} .
 \end{split}
\end{equation}
Record $G_A=\sum_{x\in A}P_x^\top P_x$ and
$G_B=\sum_{y\in B}Q_yQ_y^\top$ by $H_A,H_B$ from step~2 using
the $NK$ rows and columns.  Including the ends there are $2^{o(N)}$
records.  For each fixed record put
\[
 X_z=P_z(H_A^+)^{1/2},\qquad Y_z=(H_B^+)^{1/2}Q_z,\qquad C_*=1024.
\]
Let $T_A$ require the transposed rows of $P_z$ to lie in
$\operatorname{im}H_A$ and $\|X_z\|_F^2\le C_*d/N$.
Define $T_B$ analogously for columns of $Q_z$ with bound $C_*e/N$.
For a valid record $\sum_{x\in A}\|X_x\|_F^2=
\operatorname{tr}(H_A^+G_A)\le4d$ and the range condition holds
on $A$.  Hence $|A\setminus T_A|\le N/256$, and likewise
$|B\setminus T_B|\le N/256$.  For any fixed record with
$|T_A^c|>N/16$, that few positives there has probability
$2^{-\Omega(N)}$ by the binomial bound.  Applying the same argument
to $T_B$ and taking a union bound gives $|T_A\cap T_B|\ge7N/8$
for every valid record.

Write $T=T_A\cap T_B$ and $Z=H_A^{1/2}FH_B^{1/2}$.
On $T$ we have $X_z ZY_z=P_zFQ_z$, while positivity inside the
trace gives
\[
 \|Z\|_F^2\le81\operatorname{tr}(F^\top G_AF G_B)
       =81\sum_{A\times B}\|P_xFQ_y\|_F^2 .
\]
For $z\in T$ remove the eigenvectors of $X_zX_z^\top$ and
$Y_z^\top Y_z$ above $4C_*d/(NK)$ and $4C_*e/(NK)$ respectively.
Each removes at most $K/4$ directions by the trace bounds.  Choose
from the record an orthonormal basis matrix $W_z$ of the common
remaining space of dimension $r_z\ge K/2$.  The tests
\[
 \mathcal L_z(Z)=r_z^{-1}\operatorname{tr}(W_z^\top X_z ZY_zW_z)
\]
have Frobenius dual norm at most
$\|Y_zW_z\|_{\op}\|W_z^\top X_z\|_F/r_z
 \lesssim\sqrt{de}/(NK^{3/2})$.  Projecting the vector of tests
off its leading $k=\lfloor N/1000\rfloor$ left singular directions
leaves operator norm $O(\sqrt{de}/(NK^{3/2}))$, since the sum of
squared singular values is at most $N$ times the squared row bound.

For a fixed record with $|T|\ge7N/8$ the signs
$s=(2h(z)-1)_{z\in T}$ have distance at least $\sqrt N/2$ from that
$k$-space except with probability $2^{-\Omega(N)}$.  Otherwise the
projection has length above $\sqrt{5N/8}$.  A $1/2$-net of its unit
sphere has a vector pairing with $s$ above $\sqrt{5N/8}/2$.
A maximal separated set suffices and has size at most $5^k$ by
packing balls of radius $1/4$ in the ball of radius $5/4$.
For each fixed unit vector the probability is at most $e^{-5N/64}$
by multiplying $\cosh(tu_i)\le\exp(t^2u_i^2/2)$ and optimizing the
exponential moment.  A union bound over the nets and records still
gives exponentially small failure probability.  The hypothesis
in \eqref{eq:f5-centered} puts the tests within $\sqrt N/100$ of
$s/2$, so their projected length is at least $(1/4-1/100)\sqrt N$.
The operator norm bound forces $\|Z\|_F\gtrsim(NK)^{3/2}/\sqrt{de}$,
proving the claim.

In particular, at an identity cut $H(z)=P_zFQ_z$ with
$H(x)-H(y)=I_K$, a bound $\|H(x)-P_xFQ_y\|_{\max}\le B_*$
on $A\times B$ implies $(B_*+1)\sqrt{de}\gtrsim\sqrt{NK}$ under
the same dictionary and dimension assumptions.  Indeed, both fibers
are nonempty except with exponentially small probability, so
$H(z)=D_0+(h(z)-1/2)I_K$.  Append $I_K$ to each end and take
$F\oplus(-D_0)$ as the table.  The new diagonal is centered and the
new cross product is $I_K/2-(H(x)-P_xFQ_y)$.  Its stacked norm is
at most $NK(B_*+1)$, and $K\le2\min(d,e)$ by the difference identity.
Apply \eqref{eq:f5-centered} to these fixed enlarged ends.

\emph{4. Compressing a target chosen after the inner table.}
Condition on $f$ satisfying step~1.  For the block in
\eqref{eq:f5-spectrum}, $r\le2\min(d,e)$ by the difference in
\eqref{eq:f5-cut}.  If $\max(d,e)>N/b^2$, then $2\min(d,e)\ge r\asymp
\sqrt N/b^{3/2}$ and $B_*\ge 0$ immediately yield
$(B_*+1)\sqrt{de}\ge\sqrt{de}\gtrsim N^{3/4}/b^{7/4}$, which is
stronger than required.  Otherwise $\max(d,e)\le N/b^2$, so for
$K=O(r)$ both $(d+e+2K)\log(2NK)=O(N/b)=o(N)$ and
$qK\log N=O(N/b^2)=o(N)$, preserving the $2^{o(N)}$ dictionary and
record budgets below.  Normalize $H,F$ by
$\sqrt{|X||Y|}$, denoting the results by bars.  The difference
identity gives $\bar H(z)=D_0+(h(z)-1/2)\bar C$ since both fibers
are nonempty.  We have $\|\bar C\|_F\le1$ and by the triangle inequality
\[
 \left(\sum_{A\times B}\|P_x\bar FQ_y-D_0\|_F^2\right)^{1/2}
 \le N(B_*+1).
\]

Put $q=\lfloor r/128\rfloor$, $K=\lfloor q/128\rfloor$ and draw
independent Gaussian matrices $U,V$ of sizes $q\times|X|,|Y|\times K$
with independent centered entries of variances $1/q,1/K$ respectively.
For a fixed witness, with probability at least $1/2$,
\begin{align*}
 \|U\bar C V\|_F&\le4,\qquad \sigma_K(U\bar C V)\ge\sigma/16,\\
 \left(\sum_{A\times B}\|U(P_x\bar FQ_y-D_0)V\|_F^2\right)^{1/2}
 &\le4N(B_*+1).
\end{align*}
Indeed $\E\|UTV\|_F^2=\|T\|_F^2$ by independence, giving the upper
bounds by Markov.  For an $m\times K$ standard Gaussian matrix with
$m\ge128K$, a fixed unit vector has squared image length with moment
generating function $(1-2t)^{-m/2}$ by Gaussian integration.  At
$t=-1,1/4$ the probability outside $[m/4,4m]$ is at most
$e^{m/4}3^{-m/2}+e^{-m}2^{m/2}$.  A $1/16$-net of size $33^K$
as above thus succeeds with probability $1-e^{-\Omega(m)}$.  It gives
operator norm at most $2\sqrt m/(1-1/16)$ by approximation, then
minimum singular value at least $\sqrt m/4$ by the same approximation.
Project $V$ to the top $r$ right singular directions of $\bar C$,
giving $\sigma_K(\bar C V)\ge\sigma\sqrt{r/K}/4$ by rotational
invariance.  Conditional on $V$, the restriction of $U$ to the
resulting column space contributes another factor at least $1/4$.

Fix $U,V$.  Round each entry of $U\bar C V$ to within
$\sigma/(16000\sqrt{qK})$.  The norm bound and the polynomial
precision give a record of $O(qK\log N)=o(N)$ bits.
The rounded matrix has minimum singular value at least $\sigma/32$
by the Frobenius error bound.  Its left inverse $R$ of norm at most
$32/\sigma$ satisfies $\|RU\bar C V-I_K\|_{\op}\le1/500$.
Use in \eqref{eq:f5-centered} the ends and table
\[
 [RUP_z,I_K],\qquad \binom{Q_zV}{I_K},\qquad
 \bar F\oplus(-RUD_0V).
\]
The widths grow by at most a factor three and the enlarged dictionary
still has $2^{o(N)}$ choices.  The diagonal error is at most $1/1000$
and the stacked cross norm at most $128N(B_*+1)/\sigma$.  Therefore
\[
 (B_*+1)\sqrt{de}\gtrsim \sqrt N\,r^{3/2}\sigma
 \asymp N^{3/4}/b^{11/4}.
\]
For the order of choices, draw a Gaussian pair for each dictionary
entry.  For each violating inner table fix one violating witness.
At least half the draws for it would violate \eqref{eq:f5-centered}
with a sufficiently small absolute constant in the desired bound.
For every fixed draw, step~3 applied to both polarities bounds the
fraction of such tables by $2^{-\Omega(N)}$.  Averaging proves the
same estimate for the original violations, uniformly in the good $f$.
The width and error budgets now give the stated exponent.
\end{proof}

\begin{remark}[Same-address envelopes and continuous lifts]\label{rem:f5-same}
For $K=\lfloor\sqrt N\rfloor$, Theorem~\ref{app:thm-same} constructs fixed
neutral real extractors at $N$ addresses with
$D\le 2^{5b/8+O(b^{2/3}(\log b)^{1/3})}$.  For independent fair signs
$\epsilon_z$ and $F=\sum_z\epsilon_z B_z/2$, their same-address
envelope $\max_x\|\,|P_x|\,|F|\,|Q_x|\,\|_{\max}$ has expectation
$O(\sqrt b)$, with entrywise absolute values and maximum entry norm.
Replacing $|F|$ by the profile $V_{ij}=(\sum_z B_z(i,j)^2)^{1/2}$
gives a deterministic bound of four.
In contrast, \eqref{eq:f5-centered} forces the maximum absolute
cross entry to be at least $2^{b/8-o(b)}$ with high probability,
by bounding the stacked norm above by $NK$ times this maximum.

Even a single exact readout $P(V\circ\widehat B)Q=I_K$ with
non-negative profile $V$ and entrywise product $\circ$ need not have
$\mathrm{rFull}=\|\widehat B\|_F^2\|\,|P|V|Q|\,\|_{\max}^2/K$
bounded below.  A cubic counterexample
uses the incidence matrix $Z$ of the $K=q^4$ polynomials of degree
at most three over a prime field of order $q\ge7$ against its
$q^2$ affine points.  For $E=ZZ^\top-qI$ the entries lie in $[0,3]$
by the root bound.  With $a=3/(q-3)$ take $P=[Z,I]$,
$Q=\binom{Z^\top/q}{E/(qa)}$, $V=I$, and
$\widehat B=I_{q^2}\oplus(-aI_K)$.  The product is $I_K$,
the envelope is $I_K+E/3\le J_K$, and the ratio is
$q^{-2}+a^2\to0$.

For actual continuous slots, the rectangular stacked-shell Weyl
construction of Theorem~\ref{app:thm-stacked} gives, for fixed
$0<\delta\le1/4$, all sufficiently large $b$, every $g$, and again
$K=\lfloor\sqrt N\rfloor$,
\[
 \max\left\{
 S_{\AT}\left(J_K+\tfrac{\delta^2}{48}I_K,g\right),
 S_{\AT}\left(P+\tfrac{\delta^2}{48b}(J_K-I_K),g\right)
 \right\}\le2^{(3/4+\delta)b}.
\]
Here $P_{uv}$ is Hamming distance between the binary codes of
$u,v\in\{0,\ldots,K-1\}$ divided by $2\lceil\log K\rceil$.
These are specified matrix targets.  The global lower bound requires
the common cut and dictionary in Theorem~\ref{thm:f5-cross}.
\end{remark}

\subsection{Monomial Grafting Without Slice-Rank Bounds}
\label{subsec:f5-graft}

We now use exact binary slots.  All weights count ones over the integers.
All ranks, spaces and subsequent linear tests are over $\F_2$.
The first task is to obtain a large nonsingular minor while retaining
the individual slot supports.

\begin{lemma}[A high-rank outer minor]\label{lem:f5-outer}
Except with probability $2^{-\Omega(N)}$, every double-random
$d=0$ partition of size $S$ has a block of rank
$\rho\gtrsim\sqrt N/b$.  Every nonzero block has $T_g\le s\le S$
and $T_g\gtrsim\sqrt N$.  For any invertible minor $C'$ of order
$1\le r\le\rho$ in such a block the original $s$ slots satisfy
\begin{equation}\label{eq:f5-minor}
 U(x)V(y)^\top=C',\qquad U(x),V(y)\in\{0,1\}^{r\times s},
 \qquad r\le s ,
\end{equation}
with integer equality.  This holds in either orientation, with
$A=A_h,B=B_h$ for $h=g$ or $\neg g$ as appropriate.
\end{lemma}
\begin{proof}
A scalar binary-field solution of size $s$ for a function $h$
determines the table from its labels and the span of the Alice rows
augmented by a final one.  Accept $z$ when the span contains a row
with final one legal for Alice at $z$.  True rows witness acceptance.
For $z\in B_h$ the Bob row augmented by one is orthogonal to this
span by field exactness, yet pairs to one with every candidate by
literal incompatibility.  A basis, labels and dimensions cost
$O((s+1)^2+s\log(2b))$ bits.  Fewer than $2^{1+N/2}$ strings have
length at most $N/2$.  Applying the count to both tables gives
$\SP_{\F_2}(f)\ge c\sqrt N$ and $T_g\ge\SP_{\F_2}(g)\ge c\sqrt N$
for small absolute $c>0$ with the stated probability.

In \eqref{eq:f5-blocks} integer exactness makes each $C_\lambda$
binary.  Rank factorizations within its supporting rectangle,
extended by zeros, give scalar field slots for $f$.  Thus the rank
sum is at least $c\sqrt N$, and one of $2b$ blocks has the required
rank.  At any entry equal to~$1$ of a block, restriction gives an inner
partition costing at least $T_g$ since transposing and reversing
polarities preserves cost.  Restricting to a minor simply selects
rows of $U,V$, keeping even slots that become empty.  The rank
bound follows by reduction modulo two.  Transposition exchanges
the parties, complements $h$ and reverses every literal.
\end{proof}

The same scalar count and the factor-two splitting of field slots in
\eqref{eq:f5-blocks} give $2S_{\F_2}^{(0)}(f,g)\ge\SP_{\F_2}(f)$
for nonconstant $g$, by evaluating each block at a fixed inner pair.
Thus Theorem~\ref{thm:f5-collapse} closes the double-random field
exponent at $1/2+o(1)$.

\paragraph{A density split in the original coordinates.}
Fix \eqref{eq:f5-minor} and $0<\gamma\le1$.  A slot $a$ is heavy
if $\alpha_a=(r|A|)^{-1}\sum_{i,x}U(x)_{ia}\ge\gamma$.
Use subscripts $B,A$ for the heavy and light parts, of sizes
$s_B,s_A$ respectively.  For every $y\in B,\nu\in[r]$,
\begin{equation}\label{eq:f5-density}
 \mu=\frac{\E_{x\in A}\|U_A(x)\|_1}{r}\le s_A\gamma,\qquad
 v_\nu(y)=V_B(y)^\top e_\nu,\qquad
 \|v_\nu(y)\|_1\le1/\gamma .
\end{equation}
Indeed averaging column $\nu$ over $i,x$ gives
$\sum_a\alpha_a V(y)_{\nu a}=r^{-1}\sum_i C'_{i\nu}\le1$.
This step uses disjointness.  The density split is recomputed after
any change of orientation.

Write
\[
 W=\langle V(y)^\top e_\nu:y\in B,\ \nu\in[r]\rangle,\qquad
 W_A^0=\{a:(a,0)\in W\},\qquad F_0=U(x_0)|_W
\]
for any $x_0\in A$.  Every $U(x)$ agrees with $F_0$ on $W$ by
\eqref{eq:f5-minor}.  Let $\pi_B$ project onto the heavy coordinates.
For $E\le\pi_B W$ write $E(z)$ for the vectors in $E$ supported
on slots legal for Bob at $z$.  A legal Alice row vanishes wherever
her side of the literal fails.  Rank modulo a space is the dimension
of the image of the row space in the quotient.

\begin{lemma}[Row-selection coding]\label{lem:f5-row}
There is an $L\le\pi_B W$ generated by the heavy rows of at most
$4s_B/r$ Bob inputs with $\rank(V_B(z)\bmod L)\le r/4$ for every
$z\in B$.  For every such $L$ let $q_L$ be the rank of
$v\mapsto a+W_A^0$ on $L$, where $(a,v)\in W$.  Except with probability
$2^{-\Omega(N)}$ over $g$, uniformly for these choices,
\[
 N\lesssim (s/\gamma+s^2\gamma+s)\log(2s)+s q_L+s\log(2b).
\]
\end{lemma}
\begin{proof}
Starting with zero, add the whole heavy row space of any Bob input
increasing dimension by more than $r/4$.  The dimension ceiling
$s_B$ gives the count and termination gives the rank test.  Lifts
differ by $W_A^0$, so the map is well defined.  Choosing representatives
of a basis of its image and extending linearly gives a rank-$q_L$
map $T$ with $(Tv,v)\in W$.

For $z\in B$ set $R_z=\{w:V_B(z)^\top w\in L\}$.
Since $\dim R_z\ge3r/4$, at most $r/4$ independent rows of $C'$
annihilate it.  For row $i$ let $p_i$ be the fraction of negatives
where it does so, and $a_i$ the fraction of positives where the
light row has weight above $K=\lceil8s\gamma\rceil$.
Their averages are at most $1/4,1/8$ by dimension and
\eqref{eq:f5-density}.  Take $i$ with $p_i+a_i\le3/8$ and
$u_0=e_i^\top U(x_0)$.

There are at most $(s+1)^K$ light rows $d$ of weight at most $K$
by listing positions with padding.  Some list $\mathcal T$ of
$O((K+1)\log(2s))$ vectors in $W_A^0$ detects every such
$d-u_{0,A}$ nonzero on $W_A^0$.  Independent uniform vectors miss
each nonzero functional with probability $2^{-|\mathcal T|}$, so
a union bound suffices.  Accept $z$ if some legal light row $d$ of
that weight bound satisfies
\[
 ([d,0]-u_0)(Tv,v)=0\quad(v\in L(z)),\qquad
 (d-u_{0,A})a=0\quad(a\in\mathcal T).
\]
The actual light row passes outside the $a_i$ exceptions since
the omitted heavy part pairs to zero by legality.  For a negative
outside the $p_i$ exceptions choose $w\in R_z$ with $e_i^\top C'w=1$
and put $(a,v)=V(z)^\top w$.  Then $v\in L(z)$.  The tests annihilate
$(Tv,v)$ and $(a-Tv,0)$ under $[d,0]-u_0$, the latter by detection
on $W_A^0$.  Yet $da=0$ and $u_0(a,v)=1$, a contradiction.

We may take $s\le N$, as otherwise the bound is immediate.  The
generating matrices cost $O((s/\gamma)\log(2s))$ bits by listing
at most $r/\gamma$ ones per input.  In a canonical basis of $L$
two rank factors of $T$ cost at most $(s_A+\dim L)q_L\le s q_L$
bits.  The list costs $O(s(K+1)\log(2s))$ bits, with
$O(s\log(2b)+s)$ for labels, split, reference row and headers.
Integers may be delimited by prefixing their binary length in unary.
Each decoder describes a ball of radius $3N/8$, containing at most
$2^{NH_2(3/8)}$ tables.  Counting strings shorter than
$(1-H_2(3/8))N/2$ proves the result, including either orientation
using one extra bit.
\end{proof}

\paragraph{Locality and the cost of rejecting negatives.}
Let $\mathcal L(z)=\{(j,z_j):j\in[b]\}$, and let $I(E)$ be the
heavy slots with labels in $E$.  For any $L\le\pi_B W$ define
\begin{equation}\label{eq:f5-local}
 L_{\le k}(z)=
 \sum_{\substack{E\subseteq\mathcal L(z)\\|E|\le k}}
      \bigl(L\cap\F_2^{I(E)}\bigr),\qquad
 h_k=\sum_{j=0}^k\binom bj .
\end{equation}
Coordinate spaces are extended by zero.  A negative $z$ is
\emph{$k$-local} if $\rank(V_B(z)\bmod L_{\le k}(z))\le r/2$.
This condition is preserved under enlarging $L$ to $\pi_B W$.
It concerns the span of local pieces, so a row need not itself
use only $k$ literals.

For $0<\delta\le1$ with $\delta N\ge100b$, suppose a decoder rejects
at least $\delta|B|$ negatives and at most $\delta|A|/8$ positives.
Except with probability $2^{-\Omega(N)}$ both fibers have size in
$[.45N,.55N]$ by the binomial bound.  Then the rejection set has size
at least $.45\delta N$ and at most a $.153$ fraction of its entries
are positive, since $.55/(8\cdot.45)<.153$.  For each fixed string
with rejection set $Z$ of this size the latter event has probability
at most $2^{-(1-H_2(.153))|Z|}$ under the unconditional fair table.
Thus, except with probability $2^{-\Omega(\delta N)}$, every successful
description in a fixed code costs $\Omega(\delta N)$ bits.  The code
may include an orientation bit.  This argument counts the descriptions
themselves and allows the entire partition to depend on both tables.

\begin{theorem}[Monomial grafting without slice-rank bounds]\label{thm:f5-graft}
Fix $100b/N\le\delta\le1$.
For random $g$, with failure probability $2^{-\Omega(\delta N)}$,
simultaneously for all minors \eqref{eq:f5-minor} with $s\le N$,
all splits, $1\le k\le b$ and $L\le\pi_B W$, if at least
$\delta|B|$ negatives are $k$-local then
\begin{equation}\label{eq:f5-graft}
 \delta N\lesssim s\log(2b)+\frac{h_k(s_A+r)}{r}\,b
       +\frac{h_k(s_A+r)}{\delta}\,\mu\log(2s).
\end{equation}
In a double-random $d=0$ partition take any block with
$r=\rho\gtrsim\sqrt N/b$, any full-rank minor and either orientation.
If the locality hypothesis holds at $\gamma=(s h_k)^{-1/2}$ with
$\delta^{-1}=2^{o(b)}$, then with high probability, writing $p_*$
for the root of $H_2(p_*)=1/2$ in $(0,1/2)$,
\[
 S\ge 2^{((2-H)/3-o(1))b},\qquad
 H=\begin{cases}
 H_2(p),& k=\lfloor pb\rfloor,\quad 0<p<p_*,\\
 0,&1\le k=o(b).
 \end{cases}
\]
In particular the leading exponent is $0.6195198\ldots$ at $p=0.02$
and $2/3$ for sublinear $k$.  No slice-rank or $q_L$ bound is assumed.
\end{theorem}
\begin{proof}
\emph{One space for all local tests.}
Put $\eta=\delta/20$.  Retain positives with
$\|U_A(x)\|_1\le r\mu/\eta$, losing at most $\eta|A|$ by Markov,
and retaining all if $\mu=0$.  Let $\phi_k(z)$ be the column of
square-free monomials of degrees at most $k$ evaluated at $z$,
including the constant.  For a candidate light matrix $D$ use
\[
 H(z,D)=\phi_k(z)^\top\otimes[D\mid I_r].
\]
Start with $\mathcal H=0$.  Add the entire row space of a retained
$H(x,U_A(x))$ whenever the increase in dimension exceeds $r/4$.
There are at most $4h_k(s_A+r)/r$ additions.  Record each chosen
$x$, the weight of $U_A(x)$ and its positions of ones.  A record
costs $O(b+(r\mu/\delta)\log(2s))$ bits since $r\le s\le N$.
The dimensions, degree and number of records cost $O(b)$ bits
because $h_k\le N$.  Labels and the split cost $O(s\log(2b))$.
This gives the right side of \eqref{eq:f5-graft}.

The decoder accepts $z$ if some binary $r\times s_A$ matrix $D$
legal for Alice there has $\rank(H(z,D)\bmod\mathcal H)\le r/4$.
All retained positives pass by termination.  For a local negative
that passes put
\[
 R=\{w:w^\top H(z,D)\in\mathcal H\},\qquad
 R_z=\{u:V_B(z)^\top u\in L_{\le k}(z)\}.
\]
Their dimensions are at least $3r/4,r/2$ respectively.  Fix $w\in R$
and a single expansion in the recorded samples,
\[
 w^\top H(z,D)=\sum_j w_j^\top H(x_j,U_A(x_j)).
\]
For $E\subseteq\mathcal L(z)$ of size at most $k$ apply the linear
functional on monomial coordinates representing
$p_E(X)=\prod_{(i,1)\in E}X_i\prod_{(i,0)\in E}(1+X_i)$.
Since $p_E(z)=1$, this gives
\[
 [w^\top D\mid w^\top]=
 \sum_{j:p_E(x_j)=1}[w_j^\top U_A(x_j)\mid w_j^\top].
\]
For $(a,v)\in W$ with $\supp v\subseteq I(E)$ we have $U_B(x_j)v=0$
on every surviving sample, because its bits match Bob's requirements
on $E$.  Thus $U_A(x_j)a=F_0(a,v)$ there.  The last $r$ coordinates
sum the surviving coefficients to $w$, giving
\begin{equation}\label{eq:f5-read}
 w^\top Da=w^\top F_0(a,v).
\end{equation}
To graft together the local identities, take any $(a,v)\in W$ with
$v\in L_{\le k}(z)$.  Decompose $v=\sum_E v_E$ according to
\eqref{eq:f5-local} and lift each summand independently to
$(a_E,v_E)\in W$.  Apply \eqref{eq:f5-read} to each lift and use
$E=\varnothing$ on $(a-\sum_E a_E,0)$.  Adding recovers the identity
for the original vector, including its arbitrary kernel component.
This is why the decoder can omit the lifting map entirely.

Take $(a,v)=V(z)^\top u$ for $u\in R_z$.  Legality forces $Da=0$,
whereas $F_0(a,v)=C'u$.  Hence $C'R_z\subseteq R^\perp$, impossible
since $C'$ is invertible and $r/2>r/4$.  All local negatives are
rejected.  The rejection count proves \eqref{eq:f5-graft}.
For simultaneous use over fractions above any fixed lower cutoff
$\delta_{\min}\ge100b/N$, apply the proof at dyadic values down to
$\delta_{\min}/2$, using the same count for $\delta N\ge50b$.
Rounding down costs only absolute factors and the union has failure
probability $2^{-\Omega(\delta_{\min}N)}$.

\emph{Exponent.}
We may assume $S\le N$.  At the stated split
$\mu\le\sqrt{s/h_k}$ and $s_A+r\le2s$.  Lemma~\ref{lem:f5-outer}
and \eqref{eq:f5-graft} give
\begin{equation}\label{eq:f5-entropy}
 \delta N\lesssim s\log(2b)+h_k s b^2/\sqrt N+
              \delta^{-1}\sqrt{h_k}\,s^{3/2}\log(2s).
\end{equation}
The binomial bound gives $h_k\le2^{bH_2(k/b)}\le N^{H+o(1)}$.
If $s<N^{(2-H)/3-\varepsilon}$ for fixed $\varepsilon>0$, the three
terms have exponents at most $(2-H)/3-\varepsilon$,
$(1+4H)/6-\varepsilon$, $1-3\varepsilon/2$ up to $o(1)$.
All are below one, while $\delta N=N^{1-o(1)}$.
Since $H_2'(p)=\log((1-p)/p)>0$ on $(0,1/2)$, the gain is strict
up to $p_*=0.1100278644\ldots$.  Substitution gives
$H_2(.02)=0.1414405425\ldots$ and the asserted exponent.
\end{proof}

\subsection{Sparse Co-Firing Without Literal-Width Bounds}
\label{subsec:f5-sparse}

Take $L=\pi_B W$.  Join two distinct heavy slots if they occur together
in an \emph{actual} row $v_\nu(y)$ for some $\nu,y$.  Denote the
resulting graph by $G_B$ and its average degree by $\bar d(\gamma)$,
zero for an empty graph.  A linear combination of these rows can
create new pairs, so using the entire span to define edges would
change the hypothesis.  For a heavy slot $c$ set
\begin{equation}\label{eq:f5-neighborhood}
 E_c=\langle v_\nu(y):(v_\nu(y))_c=1\rangle,\qquad
 R=\sum_c\dim E_c\le s_B+2|E(G_B)|\le s(1+\bar d(\gamma)).
\end{equation}
Indeed $E_c$ is supported on the closed neighborhood of $c$.

\begin{lemma}[An induced matching in a sparse minor]\label{lem:f5-matching}
If a nonsingular submatrix of $C'$ of order $t$ has row weights at
most $q\ge1$, then $s\ge tT_g/(2q-1)$.
\end{lemma}
\begin{proof}
A nonzero determinant term gives a permutation of ones, which we
move to the diagonal.  Join two diagonal positions if either cross
entry is one.  There are at most $t(q-1)$ edges.  In a uniform random
ordering keep each vertex preceding all its neighbors.  This independent
set has expected size $\sum_i(1+\deg i)^{-1}\ge t/(2q-1)$ by
Cauchy--Schwarz.  In a set attaining at least this size, a slot
contributing to two diagonal cells would contribute on a zero cross
cell by combining the Alice witness at one with the Bob witness at
the other.  Non-negativity excludes this.  Each diagonal cell needs
at least $T_g$ slots.
\end{proof}

\begin{theorem}[Sparse co-firing]\label{thm:f5-sparse}
For random $g$, except with probability $2^{-\Omega(N)}$, all binary
blocks \eqref{eq:f5-minor} with $s\le N$ and all density splits satisfy
\begin{equation}\label{eq:f5-sparse}
 N\lesssim b(1+\mu)\left(s+\frac{s^2R}{rT_g}\right)
                  +b(1+\gamma^{-1})R .
\end{equation}
For $C'=D_r=J_r-I_r$ with even $r\ge4$, one can replace
$s^2R/(rT_g)$ by $sR/r$.  At $\gamma=s^{-1/2}$, average degree
at most $2^{o(b)}$ in the actual co-firing graph suffices with high probability
for the following bounds, with no restriction on the number of
distinct literals in a row.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=2pt]
\item For double-random $d=0$ partitions, if this holds in either
orientation of any full-rank minor of a block with
$r=\rho\gtrsim\sqrt N/b$, then $S\ge 2^{(4/7-o(1))b}$.
\item For random $g$ and even $m\asymp\sqrt N$, every qualifying
binary partition of the target $D_m$ has $s\ge 2^{(3/5-o(1))b}$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{A test for legal candidate rows.}
Lift a basis of $L$ to obtain a linear map $a$ with
$(a(v),v)\in W$.  On $\mathcal D=\F_2^{s_A+r}$ and $L$ use the
bilinear form
\[
 \mathcal T((d,h),v)=d^\top a(v)+h^\top F_0(a(v),v).
\]
Here $d,h$ are columns.  For a true sample $(i,x)$ with
$d=U_A(x)^\top e_i$ write $d_*=(d,e_i)$.  Since the light terms
cancel in characteristic two,
\begin{equation}\label{eq:f5-true}
 \mathcal T(d_*,v)=e_i^\top U_B(x)v=0\qquad(v\in L(x)),
\end{equation}
where the last equality follows from incompatible literals.

Keep the samples of weight $\|d\|_1\le32\mu$, losing at most $1/32$
of all $(i,x)$ by \eqref{eq:f5-density} and Markov, and none if
$\mu=0$.  Let $D_0$ be the span of their augmented rows.  For
$(d,h)\in D_0$ and $a'\in W_A^0$,
\[
 d^\top a'=h^\top F_0(a',0)
\]
by the defining equality on generators and linearity.  Consequently
$\mathcal T((d,h),v)$ is unchanged by substituting any other lift
of $v$.  For $z\in B$ and a candidate $d$ legal for Alice at $z$
with $d_*=(d,e_i)\in D_0$, substitute $V(z)^\top e_\nu$ as the lift
of $v_\nu(z)$.  Its light part pairs to zero with $d$, so
\begin{equation}\label{eq:f5-negative}
 \mathcal T(d_*,v_\nu(z))=C'_{i\nu}\qquad(\nu\in[r]).
\end{equation}
Thus the test is valid even for candidate rows that never occurred
at a positive input.

\emph{The records.}
Record at most $s_A+r\le2s$ retained samples spanning $D_0$.
Separately start with $M_c=0$ in $\mathcal D\otimes E_c$ for each
heavy slot.  For any $z,d_*$ let
\[
 \mathcal U(z,d_*)=\{c:d_*\otimes E_c(z)\not\subseteq M_c\},
 \qquad
 q=\begin{cases}
 \lfloor r/4\rfloor &\text{for the stated }D_r\text{ case},\\
 \lfloor rT_g/(8s)\rfloor &\text{in general}.
 \end{cases}
\]
As long as a retained sample has $|\mathcal U(x,d_*)|>q$, record it
and add $d_*\otimes E_c(x)$ to $M_c$ for every $c$.  The sum of
dimensions increases by at least $q+1$ at each step and is at most
$(s_A+r)R\le2sR$.  Therefore at most $2sR/(q+1)$ further records
suffice.  Each specifies $i,x$, the light weight and its nonzero
positions in $O(b(1+\mu))$ bits.

Specify each $E_c$ by a basis of actual generating rows.  Their
weights are at most $1/\gamma$ by \eqref{eq:f5-density}.  Thus bases,
dimensions, labels, split, counts and $q$ cost
$O(bs+b(1+\gamma^{-1})R)$ bits since $s\le N$ and $T_g\le s$.
The latter inequality follows by restricting to a one entry.
The decoder reconstructs $D_0$ and all $M_c$ from these records.
It never needs the form $\mathcal T$.

\emph{The decoder.}
Accept $z$ if at least $3r/4$ indices $i$ have a legal Alice witness
$d$ with $d_*=(d,e_i)\in D_0$ and $|\mathcal U(z,d_*)|\le q$.
Retained samples pass by termination.  A rejected positive loses
more than $r/4$ rows, so at most $|A|/8$ positives are rejected.

Suppose a negative passes on a set $I$ of $t\ge3r/4$ rows, with
witnesses $d_{i,*}$.  By \eqref{eq:f5-true}, each $M_c$ lies in
the kernel of the linear functional on the tensor product induced
by $\mathcal T$.  Hence
\begin{equation}\label{eq:f5-co-support}
 C'_{i\nu}=1\quad\Longrightarrow\quad
 \supp v_\nu(z)\subseteq\mathcal U(z,d_{i,*})\qquad (i\in I).
\end{equation}
Indeed each occurring $c$ has $v_\nu(z)\in E_c(z)$ by its actual
occurrence.  If even one such $c$ were outside the indicated set,
$d_{i,*}\otimes v_\nu(z)$ would lie in $M_c$, contradicting
\eqref{eq:f5-negative}.

Choose $t$ columns $J$ making $C'_{I,J}$ invertible, possible since
the rows of $C'$ are independent.  By \eqref{eq:f5-negative} the
$v_\nu(z)$ for $\nu\in J$ are independent, as their images under
the $t$ functionals form the columns of that minor.  A nonzero
determinant term in a full minor of their coordinate matrix assigns
distinct slots $c_\nu\in\supp v_\nu(z)$ to these columns.
Equation~\eqref{eq:f5-co-support} now bounds each row weight in
$C'_{I,J}$ by $q$.  This is impossible for $q=0$.  In general for
$q\ge1$, Lemma~\ref{lem:f5-matching} yields
$s\ge tT_g/(2q-1)>s$ since $2q\le rT_g/(4s)$.
For $D_r$ each row has weight at least $t-1>\lfloor r/4\rfloor$.
All negatives are therefore rejected.

Apply the rejection count with $\delta=1$ and use
$q+1>rT_g/(8s)$ in the general code or $q+1>r/4$ in the special
code.  This proves \eqref{eq:f5-sparse} and its refinement.  The
general code remains available for $D_r$ as well.

\emph{Exponents.}
For even $m$, $D_m$ is invertible over $\F_2$ since $J_m^2=0$
there and $(J_m-I_m)^2=I_m$.  We may take $s\le N$ in both cases.
Set $\Delta=\max\{1,R/s\}$.  At the fixed split $\mu\le\sqrt s$.
Since $r,T_g\le s$, the coefficients $s^2/(rT_g)$ and $s/r$
are at least one, so the basis cost is absorbed into the bound with
$1+\mu$ replaced by $2\sqrt s$.  Using Lemma~\ref{lem:f5-outer}
in the first case and $r=m$ in the second gives respectively
\begin{align*}
 N&\lesssim b s^{3/2}+b^2s^{7/2}\Delta/N,\\
 N&\lesssim b s^{3/2}+b s^{5/2}\Delta/\sqrt N .
\end{align*}
The first term alone gives exponent $2/3-o(1)$.  If the second
dominates and $\Delta\le N^{\theta+o(1)}$ for $\theta\ge0$, the
exponents are at least $(4-2\theta)/7-o(1)$ and
$(3-2\theta)/5-o(1)$ respectively.  Take $\theta=0$ via
\eqref{eq:f5-neighborhood} and use $S\ge s$ in the first case.
\end{proof}

\begin{remark}[The $J_m-I_m$ benchmark]\label{rem:f5-benchmark}
In contrast to the conditional $3/5-o(1)$ lower bound of
Theorem~\ref{thm:f5-sparse}, for every $b$-bit $g$ and
$m=2^{\lfloor b/2\rfloor}$ the two-shift construction of
Theorem~\ref{app:thm-two-shifts} gives
$S_{01}(D_m,g)\le(c_b+o(1))m\sqrt N$ uniformly, with
$c_{2n}=4$ and $c_{2n+1}=3\sqrt2$, eliminating the factor of $b$
from copying the scalar $O(b\sqrt N)$ partition across outer rows.
\end{remark}

The two binary tests concern different splits.  To see their combined
effect, suppose $S\le N^{1/2+o(1)}$ in the double-random problem.
On the simultaneous high-probability event above take any block with
$\rho\gtrsim\sqrt N/b$, any full-rank minor and either orientation.
At $\gamma=s^{-1/2}$ the first exponent inequality in the proof of
Theorem~\ref{thm:f5-sparse} forces $\bar d\ge N^{1/4-o(1)}$.
For fixed $0<p<p_*$ put $k=\lfloor pb\rfloor$ and $H=H_2(p)$.
At $\gamma=(s h_k)^{-1/2}$ let $\delta$ be the local fraction for
$L=\pi_B W$.  If $\delta N\ge100b$, multiplying
\eqref{eq:f5-entropy} from Theorem~\ref{thm:f5-graft} by $\delta/N$ gives
\[
 \delta^2\le N^{-1/2+o(1)}+N^{H-1+o(1)}+N^{H/2-1/4+o(1)}.
\]
Thus the fraction is at most $N^{-(1-2H)/8+o(1)}$, also true for
smaller $\delta$.  The same partition would have to satisfy both
requirements.

%% file: sections/sec6-roadmap-to-krw.tex
\section{Conditional Reductions in the KRW Program}
\label{sec:f6}

What would a composition theorem have to preserve on its \emph{second}
application?  We start with the endpoint, Stage~4, to answer this
question.  Stages~1--3 then isolate three obstacles to reaching it.
In particular, an inner function chosen at the preceding stage can be
highly structured, even if its constituent tables were sampled at random.

\subsection{Iterated Composition and Conditional \texorpdfstring{$\AT$}{AT+} Criteria}
\label{subsec:f6-iterable}

Recall Definition~\ref{def:m-iter}.  For $m\ge2$ and $t\ge1$ write
\[
 n_0(t,m)=m^t+t2^m,\qquad
 F_{t,m}(X;f_1,\ldots,f_t)=(f_t\diamond\cdots\diamond f_1)(X).
\]
The first $m^t$ bits are leaves in order.  The next $t$ strings of
length $2^m$ are truth tables in lexicographic order, one shared by
all gates at each successive level from the bottom.  A lookup reduces
a list of $2^m$ entries to one by $m$ rounds of binary selection,
using $2^m-1$ multiplexers of constant fan-in and depth.  There are
$(m^t-1)/(m-1)$ lookups.  Thus size $O(m^t2^m)$ and depth $O(tm)$
suffice.  Counters for level, node, selection round and position generate
the wires in space $O(\log n_0)$ from $(t,m)$, since all indices are
bounded by a polynomial in $n_0$.  In particular this is a uniform
polynomial-time computation, and for fixed $m$ it is in logspace-uniform
$\mathrm{NC}^1$.  For fixed $m$ one can recover $t$ on the indicated
lengths by increasing it until $n_0(t,m)$ reaches the input length.

Fixing all tables to constants kills every table literal.  The surviving
factors restrict to an exact tiling on the leaf inputs, so by
Theorem~\ref{thm:f3-tensor}, for \emph{each} choice of tables,
\begin{equation}\label{eq:f6-freeze}
 \AT(F_{t,m})\ \ge\ \AT(f_t^*\diamond\cdots\diamond f_1^*).
\end{equation}
This distinction between computing a function and proving a lower bound
by choosing a restriction is what permits adaptive choices of the tables.

\begin{theorem}[Two regimes for iterable amplification]\label{thm:f6-iterable}
The following implications concern unrestricted exact tilings of total
Boolean functions.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=3pt]
\item Fix an integer $m\ge2$, $c>0$ and $\alpha>2$ with
$\alpha_{\mathrm{eff}}=\alpha+(\log c)/\log m>2$.
Suppose that for every nonconstant $g$ of any arity there exists an
$m$-bit $f$ with $\AT(f\diamond g)\ge c m^\alpha\AT(g)$.
Then for $N'=n_0(t,m)$, as $t\to\infty$,
\[
 L(F_{t,m})\ \ge\ \AT(F_{t,m})
 \ \ge\ (1-o(1))(N')^{\alpha_{\mathrm{eff}}}.
\]
This exceeds the quadratic benchmark and, for
$\alpha_{\mathrm{eff}}>3$, improves on the cubic formula-size
benchmark of~\cite{Has98,Tal14}.  Both exponents persist for explicit
monotone families up to a constant factor in the lower bound.

\item Let $G:\N\to[1,\infty)$ satisfy $\log G(m)=\omega(\log m)$.
Suppose for every sufficiently large $m$ and every fixed nonconstant
$g$ of arity at most $N(m)=4^m$ that
\begin{equation}\label{eq:f6-gain}
 \Pr_{f\ \mathrm{uniform\ on}\ \{0,1\}^{2^m}}
 \big[\AT(f\diamond g)\ge G(m)\AT(g)\big]>0 .
\end{equation}
Then there is an explicit family $H^{\mathrm{it}}_{N'}\in\mathrm P$
at every sufficiently large length $N'$ with
\begin{align*}
 D(H^{\mathrm{it}}_{N'}) &\ge \log\AT(H^{\mathrm{it}}_{N'})\\
 &\ge (1-o(1))\,\frac{\log N'}{\log\log N'}\,
             \log G\bigl(\lfloor\tfrac12\log N'\rfloor\bigr)
   =\omega(\log N').
\end{align*}
In particular the hypothesis implies $\mathrm P\not\subseteq\mathrm{NC}^1$
even for non-uniform circuits.

\item In either part it suffices to replace $\AT$ on \emph{both}
sides of the amplification hypothesis by a quantity $I$ with
$0\le I(h)\le\AT(h)$ and $I(\mathrm{id}_1)=1$.  It may depend on $m$.
One needs the gain only on nonconstant compositions of fewer than $t$
layers, including the initial identity.
\end{enumerate}
\end{theorem}

\begin{proof}
Start with $g_0(x)=x$.  Its one legal pair requires and admits exactly
one slot.  Write $A$ for the stated multiplier, and take $I=\AT$
unless using (c).  At step $r$, choose $f_r^*$ for the already fixed
$g_{r-1}$, and put $g_r=f_r^*\diamond g_{r-1}$.  Positive probability
on a finite uniform space is equivalent to existence.  By induction,
$g_r$ has arity $m^r$ and $I(g_r)\ge A^r>0$, which rules out constants.
The choices for different inner functions need never coincide.
Provided $m^{t-1}$ is in range, \eqref{eq:f6-freeze} gives
$\AT(F_{t,m})\ge\AT(g_t)\ge I(g_t)\ge A^t$.

In (a), $A=m^{\alpha_{\mathrm{eff}}}$ and hence
\[
 A^t=(N')^{\alpha_{\mathrm{eff}}}
       (1+t2^m/m^t)^{-\alpha_{\mathrm{eff}}}
     =(1-o(1))(N')^{\alpha_{\mathrm{eff}}},
\]
since $t/m^t\to0$ for fixed $m$.  At intervening lengths one can use
the largest fitting tree and ignore spare bits.  Consecutive lengths
have bounded ratio, so the power is unchanged.  The lookup itself
can compute a negated input by fixing the tables.  To obtain a monotone
version of any such $n$-bit function $J$, use the construction of
Theorem~\ref{thm:f3-explicit},
\[
 J^\uparrow(x,z)=\bigvee_{j=1}^n(x_j\wedge z_j)\ \vee\
 \left(\bigwedge_{j=1}^n(x_j\vee z_j)\ \wedge\ J(x)\right).
\]
A double one forces acceptance, and absent a double one, a double zero
forces rejection.  Every strict increase from a complementary pair
encoding creates a double one.  This proves monotonicity.  On
$(x,\bar x)$, reversing the polarity of every $z_j$-literal gives a
tiling of $J$ with no extra slots.  This doubles input length and adds
$O(\log n)$ circuit depth using balanced trees.

In (b) choose the parameters from the \emph{final} length by setting
\[
 m=\lfloor\tfrac12\log N'\rfloor,\qquad
 t_0=\lfloor\log N'/\log m\rfloor,\qquad
 t=\max\{j\ge1:m^j+j2^m\le N'\}.
\]
For large $N'$, $t_0-1\le t\le t_0$, since $m^{t_0-1}\le N'/m$
and $t_0 2^m\le(\log N')\sqrt{N'}=o(N')$.  All required inner arities
are at most $m^{t-1}\le N'/m<4^{m+1}/m\le4^m$.  Use $F_{t,m}$ on
the first $n_0(t,m)$ bits and ignore the rest.  This defines
$H^{\mathrm{it}}_{N'}$ independently of $G$ and of all good tables.
One computes $m,t$ by comparing integer powers with $N'$, so the
preceding circuit construction is uniform.  Setting the spare bits
to zero recovers $F_{t,m}$.  Conversely every tiling extends by
ignoring them, so padding preserves $\AT$ exactly.

Now $t=(1+o(1))\log N'/\log\log N'$ and
$\log m=\log\log N'+O(1)$.  Taking logarithms gives the claimed
bound without evaluating $G$ at a nearby argument.  Finally a depth-$D$
binary formula has at most $2^D$ leaves, and a formula gives a disjoint
partition by descending at OR gates to the first accepting child on
Alice's side and at AND gates to the first rejecting child on Bob's.
Thus $\AT\le L\le2^D$, as in Theorem~\ref{thm:f3-auy}.
Unfolding bounded fan-in logarithmic-depth circuits and pushing
negations to the leaves gives depth $O(\log N')$, a contradiction
in (b).  The same induction has proved (c).
\end{proof}

\paragraph{What is missing from the random-outer bound.}
In Theorem~\ref{thm:f4-unrestricted} a typical $m$-bit table works
even simultaneously for the inner functions, giving
\[
 \AT(f\diamond g)\ \ge\
 \Omega\!\left(\frac{2^{m/2}\Adv^+(g)^{3/2}}
                    {(m\log(2+\Adv^+(g)))^{1/4}}\right).
\]
For an $\ell$-bit $g$, a nonnegative adversary matrix is dominated
entrywise by the sum of its $\ell$ coordinate masks.  Taking norms
against nonnegative unit vectors gives $\Adv^+(g)\le\ell$.
At the last step of (b) the logarithm of the displayed expression
is therefore only $O(m+\log N')=O(\log N')$.  The missing input is
a factor carrying the \emph{previous} lower bound forward, as in (c).
Linear dependence on $I(g)$ would suffice.  Raising $\AT(g)$ itself
to power $3/2$ for arbitrary $g$ would conflict with
$\AT(f\diamond g)\le\AT(f)\AT(g)$, since one can multiply each outer
slot by a copy of the corresponding inner tiling, transposing and
reversing literals for opposite polarity.

The self-composition ratio $D(J\diamond J)/(2D(J))\le3/4+o(1)$
in~\cite{KK26} refutes a universal near-additive depth inequality.
To refute \eqref{eq:f6-gain} at a given $m$ would require one inner
function for which \emph{every} outer table fails the tiling bound.
The self-pair need never be chosen.  Both $G(m)=2^{\sqrt m}$ and
$G(m)=2^{\eta m}$ for $0<\eta<1/2$ would suffice.  Thus the
reduction retains the iteration of~\cite{KRW95} without assuming
near-additivity.

\subsection{Shared-Table Criteria for Explicit Super-Quadratic Bounds}
\label{subsec:f6-andreev}

Use the shared tables of Section~\ref{sec:f4}, with
$k=\lfloor\log(n/2)\rfloor$, $B=\lfloor n/(2k)\rfloor$ and $M=2^k$.
The table is read at the address of the $k$ block parities in
$\mathrm{Andreev}_n$.  In $\mathrm{DualAndreev}_n$ the output is the
parity of $B$ reads of that same table at $k$-bit addresses.  Both use
$M+kB\le n$ bits and have uniform logarithmic-depth circuits by balanced
parity and lookup.

\begin{theorem}[Shared-table super-quadratic reduction]\label{thm:f6-andreev-trigger}
Fix $\varepsilon>0$.  The following implications require just one
table $f$ on the left for each sufficiently large $n$.
\begin{align*}
 \AT(f\diamond\XOR_B)
 &\ge\widetilde\Omega(B^{3/2+\varepsilon}2^{k/2})
 &&\Longrightarrow\quad
 \AT(\mathrm{Andreev}_n)\ge\widetilde\Omega(n^{2+\varepsilon}),\\
 \AT(\XOR_B\diamond f)
 &\ge\widetilde\Omega(B^{3/2+\varepsilon}2^{k/2})
 &&\Longrightarrow\quad
 \AT(\mathrm{DualAndreev}_n)\ge\widetilde\Omega(n^{2+\varepsilon}).
\end{align*}
Here the order of composition is fixed across lengths and tildes
suppress powers of $\log n$.  On both explicit families the real
span program size and squared generalized adversary bound are $O(n^2)$.
\end{theorem}
\begin{proof}
Restrict the shared table to $f$ and any spare inputs to zero.  The
restriction argument of \eqref{eq:f6-freeze} applies even to repeated
reads.  Since $n/4<M\le n/2$ and $B=\Theta(n/\log n)$, the quantity
$B^{3/2+\varepsilon}\sqrt M$ has order
$n^{2+\varepsilon}/(\log n)^{3/2+\varepsilon}$.  The baseline
$\Omega(n^2/\log^2 n)$ follows already from the two orders in
Theorem~\ref{thm:f4-potential}.

For the span bound a lookup has an $O(M)$-leaf formula by branching
on successive address bits, with two occurrences of the tested bit
per internal node.  Parity has a signed tiling of size $2B$.
Indeed, put $p_j(x)=(-1)^{x_1+\cdots+x_j}$, $p_0=1$.  On inputs of
opposite parity,
\[
 \sum_{j=1}^B p_{j-1}(x)p_{j-1}(y)\one[x_j\ne y_j]
 =\tfrac12(1-p_B(x)p_B(y))=1 .
\]
Each summand splits into two oriented products.  Multiplying signed
slots under composition in either order costs $O(MB)$.  Identifying
repeated table inputs preserves the identity by restriction to equal
copies and relabelling.  Finally, for any adversary matrix with mask
norms at most one, separate its entries by first differing coordinate.
For coordinate $j$ this leaves disjoint diagonal blocks of the $j$th
mask indexed by common prefixes, hence norm at most one.  The triangle
inequality gives $\Adv^\pm\le n$.
\end{proof}

\paragraph{Where the exponent can grow.}
The hypothesis has a ceiling.  Every $k$-bit $f$ has
$T_f=O(k\sqrt M)$.  Split inputs into nearly equal halves $(a,c)$
and $(a',c')$.  If $f(a,c')=1$, specify $a$ and the first difference
of $a,a'$ checked by Bob.  Otherwise specify $c'$ and the first
difference of $c,c'$ checked by Alice.  In each case the mixed value
is checked by the party who knows the unfixed half, the difference
exists by the endpoint values, and the records partition into literal
rectangles.  Parity has an $O(B^2)$-leaf formula by padding to a power
of two and using four copies of half-size formulas at each doubling.
Thus either fixed-table product costs $O(kB^2\sqrt M)$, forcing
$\varepsilon\le1/2$.  Even the variable-table formulas above have size
$O(MB^2)=o(n^3)$.  Formally $\varepsilon>1$ would yield a supercubic
bound, but the upper bounds exclude this case.  Theorem~\ref{thm:f6-iterable}(a)
provides a separate multi-level trigger for that goal.  It asks for
the gain over the inner cost at each level, extending the hard-table
restriction behind the $n^{5/4}/\log^2 n$ separation of
Theorem~\ref{thm:f3-explicit}.

\begin{proposition}[A support budget for unrestricted tilings]\label{prop:f6-budget}
In a tiling of $f\diamond\XOR_B$ of size $S$, fix a block $i$.
In each other block independently choose a uniform odd string and a
uniform coordinate to flip to its even neighbour.  Use the same pairs
$\psi$ on both sides to represent the outer bits.  For a slot $a$
labelled in $i$ and a parity $\sigma$, let $\alpha_{a,\sigma}$ be
the fraction of parity-$\sigma$ strings in block $i$ for which
\emph{some} legal Alice outer string represented off $i$ gives positive
Alice factor.  Define $\beta_{a,\sigma}$ on Bob's side using parity
$1-\sigma$.  The total $W$ of these projected areas bounds the cost by
\[
 W:=\sum_{i,\sigma}\sum_{a\ \mathrm{in}\ i}
         \E_\psi[\alpha_{a,\sigma}\beta_{a,\sigma}],\qquad
 S\ge\frac{B^2\AT(f)^2}{2W}
\]
for nonconstant $f$.  For binary partitions one may replace $\AT(f)$
by $T_f$.
\end{proposition}
\begin{proof}
Choose the remaining pair in block $i$ by the same rule.  A surviving
slot requires a flip of its labelled coordinate, of probability $1/B$.
Conditionally the two strings are still individually uniform in their
classes.  The probability of survival in orientation $\sigma$ is at
most $\min(\alpha_{a,\sigma},\beta_{a,\sigma})\le
\sqrt{\alpha_{a,\sigma}\beta_{a,\sigma}}$ given that flip and $\psi$.
For each outcome the surviving slots tile $f$, since every flipped
literal induces a unique outer literal.  Taking expectations over the
common random embedding and applying Cauchy--Schwarz to the $2S$
terms gives $\AT(f)\le\sqrt{2SW}/B$, and likewise for partitions.
\end{proof}

For example, define the factored partition class $C_K^{\mathrm{fact}}$
by requiring each restricted binary slot to factor into an outer
rectangle and an inner rectangle, with at most $K$ distinct sets of
active slots per $(i,\sigma,\psi)$.
Choose one cell per set.  The inner rectangles there are disjoint,
so their relative areas sum to at most one.  These sets include every
slot with positive projected area, giving $W\le2kK$.  For
$K=4(k+1)2^{\lceil k/2\rceil}$ and $T_f=\Omega(\sqrt M)$ this recovers
$\widetilde\Omega(n^{5/2})$, matched by the preceding product partition
whose active set is determined by the outer rectangle or is empty.
For unrestricted continuous tilings a concrete sufficient target is
$W\le\sqrt M B^{1/2-\varepsilon}\poly(k)$ for one optimum at a table
with $\AT(f)=\Omega(\sqrt{M/k})$.  Substitution gives the first
trigger by Proposition~\ref{prop:f6-budget}.  This leaves room above
the restricted budget and makes explicit the extra control required
on continuous supports.

\subsection{Structural Dichotomies for Zero-Dependence Double-Random Tilings}
\label{subsec:f6-conspiracy}

Let $m=b$, $N=2^b$, and $f,g$ be independent uniform tables.
At an outer cell $(u,v)$ the mass of label $\lambda$ is
$C_\lambda(u,v)$ from Section~\ref{sec:f5}.  These masses sum to one.
For a partition they are integers, so there is exactly one positive
label.  This makes the third test below an exclusion at small sizes
in the binary model, and a structural constraint in the continuous
model.

\paragraph{Conventions for the two binary tests.}
Take an outer block of binary rank $\rho$ and any invertible minor
$C'$ of order $r=\rho$.  Keep all $s$ original slots of the block,
even those emptied by restriction.  In either orientation write
$U(x)V(y)^\top=C'$ for $x\in A_h$, $y\in B_h$, with
$h=g$ or $\neg g$ as appropriate.  Reversing the orientation transposes
the minor, exchanges the parties and reverses the literals.  Recompute
each split in that orientation.  Heavy slots have Alice density at
least $\gamma$ over $[r]\times A_h$.  On these coordinates let $V_B(y)$
denote Bob's matrix, and $L$ the binary span of all its rows over all
$y$.  Join two heavy slots if they occur together in a single
\emph{actual} row of some $V_B(y)$.  Write $\bar d(\gamma)$ for the
average degree, zero on an empty graph.  With $I(E)$ the heavy slots
labelled in $E$, put
\[
 L_{\le k}(z)=
 \sum_{\substack{E\subseteq\{(j,z_j):j\in[b]\}\\ |E|\le k}}
       (L\cap\F_2^{I(E)}),\qquad h_k=\sum_{j=0}^k\binom bj .
\]
The coordinate spaces are extended by zero.  Rank modulo a subspace
means the dimension of the image of the row space in the quotient.

\begin{theorem}[Structural dichotomy for zero-dependence tilings]\label{thm:f6-conspiracy}
Let $H_2(p_*)=1/2$ with $p_*\in(0,1/2)$.  Fix $0<p<p_*$, put
$H=H_2(p)$, $k=\lfloor pb\rfloor$, and choose
\[
 0<\varepsilon<\min\{1/14,(1-2H)/6\},\qquad
 a=\tfrac12+\varepsilon,\quad
 c_1=\tfrac12(2-7a/2),\quad c_2=(2-H-3a)/8 .
\]
With probability $1-o(1)$ the following statements hold simultaneously.
Either $\chipart^{(0)}(\KW_{f\diamond g})>N^a$, or every binary
$d=0$ partition of size $S\le N^a$ has a block of rank
$\rho\ge c\sqrt N/b$ for an absolute $c>0$.  On \emph{every} such
block of each such partition, every full-rank minor and both
orientations satisfy the first two tests.  The third test holds
independently of which alternative occurs.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*,itemsep=2pt]
\item \emph{Dense co-firing.} $\bar d(s^{-1/2})\ge 2^{c_1 b}$.
\item \emph{Wide quotient rank.} At $\gamma=(s h_k)^{-1/2}$,
at least a $1-2^{-c_2 b}$ fraction of $z\in B_h$ satisfy
$\rank(V_B(z)\bmod L_{\le k}(z))>r/2$ over $\F_2$.
\item \emph{Heavy labels.} For every continuous $d=0$ tiling of size
$S\le\sqrt N\,\poly(b)$, there are $\Omega(N)$ outer cells with
pairwise distinct rows and pairwise distinct columns, each carrying
$\Omega(b/\log^2 b)$ distinct labels of mass at least
$2^{-O(\log^2 b)}$.  The polynomial budget is arbitrary and fixed.
This includes binary tilings, so no partition in this smaller range
exists for large $b$.
\end{enumerate}
\end{theorem}
\begin{proof}
For a binary field tiling of a scalar table with $s$ slots, record
the labels and a basis of the span of the Alice rows augmented by a
final one.  Accept an input if that span contains a row legal for
Alice there with final bit one.  True rows pass.  At a negative input
the augmented Bob row is orthogonal to the span by exactness over
$\F_2$, yet pairs to one with any candidate by literal incompatibility.
Thus $O(s\log(2b)+(s+1)^2)$ bits determine the table.  Counting
strings shorter than $N/2$ gives $\SP_{\F_2}(f),T_g\ge c_0\sqrt N$
with failure probability $2^{-\Omega(N)}$ for a small absolute $c_0$.
Factoring the $2b$ outer matrices over $\F_2$ within their supporting
rectangles gives a field tiling of $f$.  Their ranks therefore sum to
at least $c_0\sqrt N$.  Take $c=c_0/2$.  Any nonzero block also has
$s\ge T_g$ by restricting to a one entry.

For (1), the average light weight $\mu$ per Alice row is at most
$s\gamma=\sqrt s$.  The sum of the dimensions of the co-firing
neighbourhood spaces in Theorem~\ref{thm:f5-sparse} is at most
$s(1+\bar d)$, since each is supported on the closed neighbourhood
of its slot.  With $rT_g\ge cc_0 N/b$ and $r,T_g\le s$, that theorem
at the fixed split gives
\[
 N\lesssim b s^{3/2}+b^2s^{7/2}(1+\bar d)/N .
\]
The first term is $o(N)$ because $a<4/7$.  Hence
$1+\bar d\gtrsim b^{-2}N^{2-7a/2}$, proving (1).

For (2) set $\delta=N^{-c_2}$, so $\delta N\ge100b$ for large $b$.
Now $\mu\le\sqrt{s/h_k}$.  If at least $\delta|B_h|$ negatives
fail the rank test, Theorem~\ref{thm:f5-graft}, with at most $s$
light slots and $r\le s$, gives
\[
 \delta N\lesssim s\log(2b)+h_k s b^2/\sqrt N+
                \delta^{-1}\sqrt{h_k}\,s^{3/2}\log(2s).
\]
The entropy bound $h_k\le N^H$ follows by summing the binomial
probabilities with parameter $p$, each string of weight at most $k$
having probability at least $2^{-bH}$.  After division by $\delta N$
the three exponents of $N$, apart from polynomial factors in $b$, are
\[
 a+c_2-1,\qquad H+a+c_2-3/2,\qquad
 (H+3a)/2+2c_2-1 .
\]
All are negative since $H<1/2$, $a<4/7$ and
$0<c_2=(2-H-3a)/8<1/16$.  The two coding theorems are simultaneous
in the choices of tiling and minor, with failure probabilities at most
$2^{-\Omega(N)}$ and $2^{-\Omega(\delta N)}$ respectively.  A union
bound includes the reverse orientation.  For example, at $p=0.02$
the graft exponent $(2-H)/3$ exceeds $0.6195$, so the sparse test
sets the joint limit $\varepsilon<1/14$.  The two tests need not use
the same heavy coordinates.

For (3) we strengthen the single-cell argument of
Theorem~\ref{thm:f3-cell-auy} by retaining a large matching.
First, with probability $1-2^{-\Omega(N)}$, every formula with at most
$2^{b/2}$ leaves disagrees with $f$ on more than $N/8$ inputs.
Indeed there are $2^{O(2^{b/2}\log(2b))}$ such formulas by encoding
the ordered binary tree, gates and literals, and each Hamming ball
has size at most $2^{H_2(1/8)N}$.  Consequently on any remaining
rectangle after deleting at most $N/8$ vertices in total from the two
classes, a cover of $R$ literal rectangles with at most $K$ distinct
labels per cell must satisfy
\begin{equation}\label{eq:f6-robust-auy}
 K\log^2(2R)\gtrsim b .
\end{equation}
Indeed the per-cell AUY protocol uses only the current row and column
sets, so it applies verbatim to these two remaining sets.  Its depth
is $O(K\log^2(2R))$.  Placing OR at Alice nodes, AND at Bob nodes
and the output literal at each leaf gives a separator by induction.
It agrees with $f$ off the deleted vertices.  An empty side would
give a constant separator.

Here are the sampling details needed to preserve \emph{mass}.
For each slot let $F_j(u,v)$ be the product of its factor means
over the two appropriate inner classes at $(u,v)$, zero off the
outer support.  These rank-one products sum to $C_\lambda$ within
each label.  At a cell with $C_\lambda>0$, dividing by $C_\lambda$
gives an exact scalar tiling with $s_\lambda$ slots.  The uniform
area estimate in the proof of Theorem~\ref{thm:f4-unrestricted}
gives $s_\lambda R_{\mathrm{unif}}^2\gtrsim N/b$ for this tiling
and its transpose, since $s_\lambda\le S\le N$ and
$R_{\mathrm{unif}}\ge1$.  Thus at every cell, for an absolute $c'>0$,
\[
 \sum_j\sqrt{F_j}\ \ge\
 \sqrt{c'N/b}\sum_{\lambda:C_\lambda>0}
                \sqrt{C_\lambda/s_\lambda}
 \ \ge\ Q:=\sqrt{c'N/(bS)} .
\]
Discarding terms with $F_j<\tau=Q^2/(4S^2)$ loses at most $Q/2$.
Since $\sum_j F_j=1$, at least $Q^2/4$ terms remain by Cauchy--Schwarz.

Write $F_j=\alpha_j\beta_j$ with factors in $[0,1]$ by reciprocal
rescaling.  The rectangles
$2^{-l-1}<\alpha_j\le2^{-l}$, $\beta_j\ge2^l\tau$ for integers
$l\ge0$ cover $F_j\ge\tau$ and lie in $F_j\ge\tau/2$.
There are $O(b)$ per slot.  Draw $M_0=\lceil16bS/Q^2\rceil$ slots
independently with replacement.  Each cell is missed with probability
at most $\exp(-4b)$, so with probability $1-o(1)$ the rectangles
cover, with $R=O(bM_0)=\poly(b)$.

Choose $q=\lfloor c'' b/\log^2 b\rfloor$ with $c''>0$ small enough
that $K=2q$ violates \eqref{eq:f6-robust-auy} for this size bound.
Call a label light at a cell if its mass is below
\[
 \zeta=\frac{S\tau}{4bM_0}\,2^{-3b/q}.
\]
The probability per draw of hitting a specified light label there is
at most $2\zeta/(S\tau)$.  Distinct labels require distinct draws,
so the probability of hitting $q$ light labels anywhere is at most
$2^{2b}\binom{2b}{q}(2M_0\zeta/(S\tau))^q\le2^{-b}$.
Fix a successful cover avoiding this event.  Since
$S\tau=c'N/(4bS^2)$, we have $\log(1/\zeta)=O(\log^2 b)$.
Take a maximal matching of cells with at least $q$ labels of mass
$\ge\zeta$.  If it had at most $N/16$ edges, deleting its endpoints
would leave fewer than $2q$ sampled labels at every remaining cell,
contradicting \eqref{eq:f6-robust-auy}.  This proves (3).  All
random-table events used here are uniform in the tiling.  The sampling
only proves existence of a cover for each tiling separately.
\end{proof}

\begin{corollary}[Sufficient conditions for zero-dependence amplification]\label{cor:f6-cross}
In the setting of Theorem~\ref{thm:f6-conspiracy}, excluding
coexistence of (1) and (2) on even one qualifying minor per binary
$d=0$ partition of size at most $N^a$ with high probability implies
$\chipart^{(0)}(\KW_{f\diamond g})>N^a$ with high probability.
For the continuous problem consider any tiling in (3) on the
same high-probability event.  Some label $\lambda$ is heavy on
$\Omega(N/\log^2 b)$ edges of the matching.
For any nonempty submatching $(u_i,v_i)_{i=1}^l$ of these edges we have
\[
 C_{ij}=C_\lambda(u_i,v_j),\qquad
 \Xi=\frac1l\sum_{i,j=1}^l
       \sqrt{\frac{C_{ij}C_{ji}}{C_{ii}C_{jj}}},\qquad
 S^2\gtrsim\frac{N}{b}\frac{l}{\Xi}.
\]
Consequently, if for every fixed $A>0$ with high probability every
tiling of size $S\le\sqrt N\,b^A$ admits such a choice with
$l/\Xi\ge b^{2A+2}$, then
$\AT^{(0)}(f\diamond g)\ge2^{b/2+\omega(\log b)}$ with high probability.
\end{corollary}
\begin{proof}
The first implication is the contrapositive of the two binary tests.
For the second, average the heavy incidences over $2b$ labels.
In the $s_\lambda$ slot coordinates put
$w_i=(\sqrt{F_j(u_i,v_i)/C_{ii}})_{j\in\lambda}$.
The scalar area bound gives $\|w_i\|_1\gtrsim\sqrt{N/(bs_\lambda)}$.
Rank one exchanges the two columns in the product of two entries of
each $F_j$.  Cauchy--Schwarz over slots therefore bounds
$\langle w_i,w_{i'}\rangle$ by the corresponding summand of $\Xi$
before division by $l$.  Nonnegativity now yields
\[
 l\Xi\ge\Big\|\sum_i w_i\Big\|_2^2
 \ge s_\lambda^{-1}\Big(\sum_i\|w_i\|_1\Big)^2
 \gtrsim l^2N/(b s_\lambda^2).
\]
Use $s_\lambda\le S$.  The proposed inequality contradicts each fixed
polynomial budget for large $b$.  Taking success probabilities
$1-1/j$ for budgets $A=j$ beyond increasing thresholds in $b$ gives
the stated diverging exponent by a diagonal choice of $j$.
\end{proof}

The inequality in Corollary~\ref{cor:f6-cross} in fact uses only
positive diagonal entries and the scalar area bound.  For example,
finding a submatching with $l/\Xi\ge N^\theta$ for fixed $\theta>0$
in every tiling with $S\le N^{1/2+\varepsilon}$ would rule out
all such tilings for $2\varepsilon<\theta$ and $\varepsilon<1/2$.
The matching guaranteed by (3) only covers polynomial overhead,
and the crossed masses still need control.  Another sufficient condition is
that every small tiling admit the common cuts of
Theorem~\ref{thm:f5-cross}, with a dictionary of size $2^{o(N)}$
fixed given $f$ before $g$, widths at most $S2^{o(b)}$ and
$B_*\le2^{o(b)}$.  This would give $S\ge2^{(3/4-o(1))b}$ for
tilings in its range.  Extending the same bound directly to all
tilings would also suffice.  Arbitrary table-dependent ends can
encode the table itself, so such an extension needs structure from
the global tiling.

\subsection{Unrestricted Quota and Protocol-Repair Reductions}
\label{subsec:f6-unrestricted}

The preceding rank tests require $d=0$.  We give two sufficient
conditions involving unrestricted objects.  One measures the overlap
of slots that solve single-block restrictions.  The other measures
how much of a plain transcript must be recomputed when an inactive
answer is removed.

\paragraph{Quotas.}
For $J=\XOR_m\diamond g$, draw $X,Y$ independently according to
$\mu_A,\mu_B$ by first drawing uniform odd and even outer strings,
respectively, then filling blocks independently and uniformly in
their prescribed $g$-classes.  In a binary partition let $q_i$ indicate
that replacing $X_i,Y_i$ within their respective classes can make
block $i$ supply the answer.  Write $\Pi_i$ for the slots labelled
there.  At equal backgrounds $(Z,Z)$ off $i$, let $\mathcal A_i(Z)$
be the slots whose product is strictly positive on at least one cell
of the resulting fiber.  With $Z=X_{-i}$,
$W=Y_{-i}$, use the block-indexed quota statistic of
Theorem~\ref{thm:f4-opt},
\[
 \kappa_i=\min_{C_i}\frac{\E|C_i(Z)\cap C_i(W)|}{T_g},
 \qquad C_i(Z)\subseteq\mathcal A_i(Z),\quad |C_i(Z)|=T_g ,
\]
where the rule $C_i$ is deterministic and common to both sides.

\paragraph{Repairing an inactive answer.}
For any plain deterministic protocol $\Pi$ for $f\diamond g$, fix a
representative $z^c\in g^{-1}(c)$ for each $c$.  Run $\Pi$.  Whenever
the reported row $i$ has $u_i=v_i=c$, set both physical rows to $z^c$
permanently and run $\Pi$ again.  Every such repair removes a possible
answer while preserving both outer strings.  Since some row is active,
after $r\le m-1$ repairs the answer is active.  Denote the successive
transcript lengths by $d_0,\ldots,d_r$ and the common prefix length
of transcripts $j,j+1$ by $l_j$.  Put $D=D(\Pi)$ and define $B(\Pi)=B_{z^0,z^1}(\Pi)$ by taking the maximum over all legal input pairs $(X,Y)\in A_{f\diamond g}\times B_{f\diamond g}$:
\begin{equation}\label{eq:f6-repair}
 B(\Pi)=\max_{(X,Y)\in A_{f\diamond g}\times B_{f\diamond g}}
 \left\{2(r+1)+\sum_{j=0}^{r-1}
       \big(d_j-l_j+2\lceil\log(D+1)\rceil\big)\right\}.
\end{equation}

\begin{theorem}[Unrestricted quota and protocol-repair reductions]
\label{thm:f6-unrestricted-trigger}
For nonconstant functions the following bounds hold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=2pt]
\item Every binary partition of $J=\XOR_m\diamond g$ of size $S$
satisfies
\[
 \frac{m^2T_g}{S}\le\sum_i\kappa_i
                     \le\E_{\mu_A\times\mu_B}\sum_i q_i .
\]
Thus along any sequence $m\to\infty$, if some partition of size
$S\le C T_J$ for a fixed $C$ has either upper quantity $o(\sqrt m)$,
then $T_J=\omega(m^{3/2}T_g)$.  The same implication holds for
continuous tilings with both costs replaced by $\AT$, quotas of
size $\AT(g)$, and $q_i$ replaced by $\one[q_i>0]$ for the
maximum replacement \emph{mass} of Section~\ref{sec:f4}.

\item For every plain protocol, with no restriction on paths or leaves,
\[
 D(\KW_f\circledast\KW_g)\le D(\Pi)+B(\Pi).
\]
In particular, if the strong depth is at least $(1+\sigma)b$ and
some optimal plain tree admits representatives with $B(\Pi)\le\rho b$,
where $0\le\rho<\sigma$, then $D(f\diamond g)\ge(1+\sigma-\rho)b$.
\end{enumerate}
\end{theorem}
\begin{proof}
Deleting coordinate $i$ bijects either parity class with the full
$(m-1)$-cube, so $Z,W$ are independent with identical laws.
At equal backgrounds only block $i$ can answer and its forced bits
are opposite.  The restricted slots therefore partition $g$ or its
transpose.  In particular quotas exist.  For any quota rule put
$p_j=\Pr[j\in C_i(Z)]$ for $j\in\Pi_i$.  Independence gives expected
intersection $\sum_{j\in\Pi_i}p_j^2$, at least $T_g^2/|\Pi_i|$
by Cauchy--Schwarz since $\sum p_j=T_g$.  Minimizing, then summing
and using $\sum_i|\Pi_i|=S$, gives the first inequality.

A common slot has an Alice witness at background $Z$ and a Bob
witness at $W$.  The missing bit on each side is uniquely forced by
its outer parity.  Combining these two witnesses is thus a permissible
replacement and hits that slot.  The intersection fraction is at most
$q_i$, proving the second inequality.  For nonnegative factors the
same argument proves positivity of the product and uses only
$\AT(g)$ nonempty slots per fiber, giving the asserted support
version.  Finally, writing $K=\sum_i\kappa_i$ gives
$T_J/(m^{3/2}T_g)\ge\sqrt m/(CK)$ under the size hypothesis,
and identically for the continuous costs.

For (b), after each run exchange the two outer bits at the public
output row.  If they differ, that row is unchanged from the original
input, so the physical answer solves the strong problem.  Otherwise
both parties know the repair.  Each replays the previous public path
locally on the modified input, finding the first message of its own
that would change, using $D+1$ if none.  Local actions off the
reachable domain may be extended arbitrarily.  The minimum of the two
indices is exactly the first changed message, by agreement at every
earlier node.  It exists since a repaired row can no longer be the
output.  Exchanging the indices costs $2\lceil\log(D+1)\rceil$ bits.
Resume the ordinary protocol after the common prefix.  The total
number of ordinary message bits paid is
\[
 d_0+\sum_{j<r}(d_{j+1}-l_j)=d_r+\sum_{j<r}(d_j-l_j).
\]
Adding the tests and index exchanges proves the simulation, and
rearranging gives the depth implication.
\end{proof}

\begin{remark}[What the two-block area test needs]\label{rem:f6-area}
On the simultaneous random-$g$ event of Theorem~\ref{app:thm-area},
in any binary $0$-$1$ partition of $g\oplus g$, any block with at most
$3.5\sqrt N$ slots occupies more than $10^{-33}$ of every slice
obtained by fixing a legal background pair off that block and sampling
uniformly on the two forced nonempty inner classes.
Thus if $T_g\le3.15\sqrt N$ and an \emph{optimal} partition of
$g\oplus g$ has a slice assigning at most $10^{-33}$ to the varying
block, the latter costs more than $3.5\sqrt N$.  The other block
costs at least $T_g$ by equal backgrounds.  Hence
$T_{g\oplus g}>T_g+3.5\sqrt N\ge(2+1/9)T_g$.
The cap on $T_g$ enters the last comparison.  A small slice in an
arbitrary oversized partition would only bound that partition.
\end{remark}

\paragraph{Why half width matters.}
For independent random tables with $m=b$, Theorem~\ref{thm:f4-bridge}
gives, with high probability,
\[
 D(\Pi)\ge(2-H_2(h/b))b-O(\log b)
\]
for joint private adaptive path budget $h=k$, or $h=2(d+1)$
under per-leaf dependence with free internal nodes, when $h\le b/2$.
For fixed $0\le\alpha<1/2$, the range $h\le\alpha b$ gives every
fixed gain below $1-H_2(\alpha)$.  This covers $k\le(1/2-\eta)b$ and separately
$d+1\le(1/4-\eta)b$ for fixed $\eta>0$ in the respective ranges.

For $m\ge2$, at $m=2h$ the parties can exchange outer Hamming weights $p,q$
in $O(\log m)$ bits.  For equal weights Alice selects all positions
of a less frequent symbol.  Agreement there forces equality everywhere.
For $p<q\le h$ Bob selects all his ones.  For $p<q$ and $q>h$ Alice
selects $\min(h,m-p)>m-q$ of her zeros.  In either case agreement
is impossible.  Swap parties for $p>q$.  For odd $m$ first exchange
the first bits and use that singleton if different, otherwise work
on the remaining coordinates.  The selecting party can check its
chosen rows against public representatives and send a success bit.
This realizes hitting certificates of width $\lfloor m/2\rfloor$
on representative executions after a short prefix.  Hitting alone
therefore loses its force at that boundary.

By the double-random strong bound of Corollary~\ref{app:cor-strong},
any fixed $\sigma<1/20$ with $\sigma>0$ is available in part (b)
with high probability.  Controlling \eqref{eq:f6-repair} below this
gain on an optimal tree would transfer it to unrestricted plain depth.
A budget extension just past half width would still leave protocols
outside the extended model.

\begin{corollary}[Iterated protocol-repair criterion]\label{cor:f6-depth}
Choose $m,t$ from $N'$ as in Theorem~\ref{thm:f6-iterable}(b).
Suppose for each large $N'$ there is a chain of nonconstant functions
$g_0=\mathrm{id}_1$, $g_j=f_j\diamond g_{j-1}$ with $m$-bit $f_j$.
For each $j$ take a plain tree $\Pi_j$ for $g_j$ and representatives
for its inner function.  Put
\[
 s_j=D(\KW_{f_j}\circledast\KW_{g_{j-1}})-D(g_{j-1}),
 \qquad e_j=D(\Pi_j)-D(g_j).
\]
If $\sum_{j=1}^t(s_j-e_j-B(\Pi_j))=\omega(t\log m)$, then
$D(H^{\mathrm{it}}_{N'})=\omega(\log N')$ and
$\mathrm P\not\subseteq\mathrm{NC}^1$.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:f6-unrestricted-trigger}(b) gives
$D(g_j)-D(g_{j-1})\ge s_j-e_j-B(\Pi_j)$.  Sum over $j$ and use
$t\log m=(1+o(1))\log N'$.  Restricting the padded universal function
to the chosen tables and simplifying constants in a formula cannot
increase depth.  Its polynomial-time evaluation is unchanged.
\end{proof}

The double-random estimate supplies a test case for the strong gain.
The corollary additionally requires control of the later, structured
inner functions.  It allows the gain and simulation cost to vary
from level to level.

\subsection{Structural Barriers and Open Problems}
\label{subsec:f6-frontier}

The following seven limits specify which hypotheses a stronger
argument must use.  Each concerns a particular relaxation or inference.

\begin{enumerate}[leftmargin=*,itemsep=4pt]
\item \textbf{Pure-field collapse.}
Weyl averaging in Theorem~\ref{thm:f5-collapse} gives
$S_{\F_2}^{(0)}(f,g)\le2^{b/2+O(b^{2/3}(\log b)^{1/3})}$ for every
pair of $b$-bit tables.  A fixed exponent gain requires information
lost on passing to these field equations.

\item \textbf{Fixed-degree cross-slot SoS.}
For every fixed even $s\ge2$,
$\SoS_s^{\mathrm{part}}(\THR_2^b)=\Theta_s(b)$ while
$\AT(\THR_2^b)=\Omega(b\log b/(\log\log b)^2)$
by Theorem~\ref{thm:f3-sym-sos}.  Even full cross-slot access at
that degree misses the superlinear growth on this family.

\item \textbf{One-sided retiling.}
The input-controlled switching network of Theorem~\ref{app:thm-switching}
is a genuine $O(b\sqrt N)$-slot binary partition for two dictators.
In its designated block, fixing Bob's factor and replacing only
Alice's by literal-supported real factors of total slice rank
$o(N^{7/10})$ forces normalized nuclear-norm residual $\Omega(b)$.
Joint changes to the two factors remain a separate possibility.

\item \textbf{Outer selectors and bounded odd distances.}
Theorem~\ref{thm:f5-selector} gives $C_1(f)\le2^{O(\sqrt{m\log(2m)})}$.
For parity outside, promising odd outer distance at most $2t+1$
for fixed $t\ge1$ permits $O_t(m(\log(2m))^t T_g)$ slots.
Indeed, for $m=1$ one directly uses $T_g$ slots; for $m\ge2$, put the
$m$ positions in a padded binary tree of height
$r=\lceil\log m\rceil$ and descend to the unique child containing
an odd number of differences.  A differing leaf is selected exactly
when the two vectors of parities of its $r$ sibling subtrees agree.
Their difference has weight at most $2t$.  Test agreement by equality
of syndromes with columns $(a_j,a_j^3,\ldots,a_j^{2t-1})$ for distinct
nonzero $a_j$ in a binary extension field of order between $r+1$
and $2(r+1)$.  A zero sum of $w\le2t$ distinct columns would give
zero power sums of degrees $1,\ldots,w$ by squaring.  The corresponding
Vandermonde matrix times the invertible diagonal of the $a_j$ rules
this out for $w>0$.  For each leaf and common syndrome, attach a
partition of $g$ in each polarity.  These rectangles partition the
promise, with overlap allowed outside it.

\item \textbf{Single-block tests and black-box reductions.}
For double-random tables, replace the exact sum by its mean under
independent uniform outer classes, retaining $0\le M_i\le1$ and
$M_i=1$ on edges differing only at $i$.  Even $O(b^2 T_g)$ continuous
slots suffice.  Start with the active-block indicator in each block.
Its sum is at least one.  Gate each indicator by equality on
$\lceil\log(16b)\rceil$ fixed other coordinates.  For outer classes
of size at least $N/3$ the equality probability is at most $9/(16b)$
by conditioning two uniform strings.  The gated sum has mean below
one.  Interpolate the two systems to mean one, using $O(b)$ common
patterns per block and two copies of the scalar partition per pattern.

A separate obstruction applies to deterministic, zero-error, one-call
decoding of an \emph{arbitrary} valid oriented KW answer after local
encodings.  Even computing the inner product of two $b$-bit strings
modulo two this way needs $b-O(1)$ bits before the call if the decoder
uses only the public transcript and returned answer.  At each terminal transcript Alice and Bob must map their
inputs locally to opposite classes of a fixed Boolean function.
In a transcript rectangle $X\times Y$ of area
$>64N$, some row and some column each have at least a quarter of
each colour.  The sign matrix $H$ of inner product has
$HH^\top=NI$ by character cancellation, hence at most $4N/|Y|$
rows have imbalance above $|Y|/2$, and similarly for columns.
At their intersection $(x,y)$ choose a differing encoded coordinate.
On the opposite-colour neighbours of $x$ and of $y$ that coordinate
must agree with its respective fixed endpoint, or the same oriented
answer would decode incorrectly.  On the product of these two
neighbourhoods the reversed answer is therefore valid everywhere.
It cannot decode both colours, yet the product has area $>N$ and
every monochromatic rectangle has area at most $N$ by
$\|H\|_{\op}=\sqrt N$.  Covering $N^2$ pairs now proves the cost.

\item \textbf{Pair deletion and same-address extraction.}
Theorem~\ref{thm:f3-single} allows the random-table cost to fall to
$O(1/\delta)$ when a fraction $0<\delta<1/2$ of pairs may be missed.
Separately, at $N$ addresses and signal rank $\lfloor\sqrt N\rfloor$,
the same-address real extractor in Theorem~\ref{app:thm-same} has
width at most $2^{5b/8+o(b)}$.  Its diagonal identities alone cannot force
the cross-address $3/4$ bound.

\item \textbf{Unbudgeted replacements.}
Even an optimum can have $\sum_iq_i=m$ pointwise for power-of-two
$m,b\ge2$, $g=\XOR_b$ and $b\ge1+\log(mb)$, while every optimum
there has $\sum_i\kappa_i\le5/4+m2^{-(m-1)}$
(Theorem~\ref{thm:f4-opt}).  Without a size condition even the quota
sum can be linear.  To see this, set $k=\lceil2\log m\rceil$ and
$g(p,x,e)=h(x)$ if $p=0^k$, and $e$ otherwise, with $h=\XOR_{m^2}$.
Call $p=0^k$ a switch.  This $g$ is balanced and $T_g\ge T_h\ge m^4$
by restriction and the parity adversary.

Partition separately by whether each side has at most one switch,
using singletons when either has more.  In the remaining rectangle,
first handle unequal parities of the easy bits $\one[p\ne0^k]e$
by a parity formula with these bits substituted, costing $O(m^2 k)$.
When the easy parities agree, exactly one side has a switch with
$h=1$.  Specify its side and position.  At that position the opposite
side either has a switch with $h=0$, handled by $T_h$ slots, or has
a first one in $p$, handled by $k$ slots.  These are rectangles since
the easy parity value can be fixed on both sides and all switch
conditions are local.  For each $i$, backgrounds with no switch
off $i$ have probability at least $1-(m-1)2^{-k}$, by balance in
each class.  On these backgrounds all quotas lie in one pool of
$O(T_h+m^2 k)$ slots labelled in $i$.  The sum of their selection
probabilities is at least $(1-o(1))T_g$.  Cauchy--Schwarz in this
pool yields $\kappa_i=\Omega(1)$ for every $i$.
\end{enumerate}

\medskip
\noindent\begin{minipage}{\linewidth}
\textbf{Dependencies.}
Each row gives a sufficient implication.  Moving down the table
requires new hypotheses, in particular when removing locality and
when replacing a random inner table by an earlier composition.
\par\medskip
\centering
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{} >{\raggedright\arraybackslash}p{0.62in}
                  >{\raggedright\arraybackslash}X
                  >{\raggedright\arraybackslash}p{2.50in} @{}}
\toprule
\textbf{Stage} & \textbf{Sufficient input} & \textbf{Consequence} \\
\midrule
1 & One table in Theorem~\ref{thm:f6-andreev-trigger}
  & Explicit $\widetilde\Omega(n^{2+\varepsilon})$ for $\AT$ \\
\addlinespace[4pt]
2 & Incompatible binary tests or controlled crossed masses in
    Corollary~\ref{cor:f6-cross}
  & A fixed exponent gain for partitions or a factor $b^{\omega(1)}$
    above $\sqrt N$ for continuous tilings at $d=0$ \\
\addlinespace[4pt]
3 & Small quota overlap on a near-optimal partition, or repair cost below the strong depth gain on an optimal protocol
  & Unrestricted amplification via Theorem~\ref{thm:f6-unrestricted-trigger}
    in the corresponding model \\
\addlinespace[4pt]
4 & Successive gains in Theorem~\ref{thm:f6-iterable} or
    Corollary~\ref{cor:f6-depth}
  & Explicit powers for fixed $m$, or $\mathrm P\not\subseteq\mathrm{NC}^1$
    for growing $m$ \\
\bottomrule
\end{tabularx}
\end{minipage}
\par\medskip

\begin{openproblem}[Explicit powers]\label{op:f6-explicit}
Is there a polynomial-time family $J_n$ of total functions with
$\AT(J_n)=\omega(n^2)$?  Can a multi-level construction reach
$\omega(n^3)$, hence also $L(J_n)=\omega(n^3)$?
\end{openproblem}

\begin{openproblem}[Double-random composition]\label{op:f6-double}
For independent random $b$-bit $f,g$, does
$\chipart^{(0)}(\KW_{f\diamond g})\ge2^{(1/2+\varepsilon)b}$
hold with high probability for some fixed $\varepsilon>0$?
For every fixed $A>0$, does $\AT^{(0)}(f\diamond g)$ exceed
$\sqrt N\,b^A$ with high probability, or even reach $2^{(1/2+\varepsilon)b}$?
\end{openproblem}

\begin{openproblem}[Single and repeated random tables]\label{op:f6-quota}
For uniform $g$ do we have $T_g=\omega(\sqrt N)$ with high probability?
Does $T_{g\oplus g}\ge(2+\delta)T_g$ hold with high probability for some
fixed $\delta>0$, and for each prescribed sequence $m=m(b)\to\infty$
(in particular $m=b$), does $T_{\XOR_m\diamond g}=\omega(m^{3/2}T_g)$
hold with high probability?
\end{openproblem}

\begin{openproblem}[Cost of integrality]\label{op:f6-gap}
How large is $\max_h T_h/\AT(h)$ over nonconstant total $n$-bit
functions?  Is the ratio unbounded, or even $n^{\Omega(1)}$?
The denominator here is a continuous tiling cost and the numerator
counts partition rectangles, irrespective of formula size.
\end{openproblem}

\begin{openproblem}[Protocol width and universal inputs]\label{op:f6-bridge}
Can a positive linear gain over $b$ for double-random plain depth
survive joint width $\lfloor b/2\rfloor$ and eventually unrestricted
protocols?  For the inner universal relation, does
$\SP_\F(\KW_f\diamond U_b)=\Theta(2^b\SP_\F(f))$ hold uniformly for
every field, nonconstant $f$ and all $m,b$, beyond $m=O(2^b)$
in Theorem~\ref{thm:f4-ub}?  Is
$\AT(\KW_{\XOR_m}\diamond U_b)=\Omega(m^2 2^b)$ without an overlap
budget?
\end{openproblem}

\begin{openproblem}[Iterable gain]\label{op:f6-iterate}
Does \eqref{eq:f6-gain} hold for some $G(m)=m^{\omega(1)}$, even
just on the inner functions reached in Theorem~\ref{thm:f6-iterable}(c)?
For one fixed $m$, can a uniform multiplier strictly above $m^2$
or $m^3$ hold at every step?  The tables may vary with the entire
preceding composition.
\end{openproblem}

%% file: sections/appendix-supporting-constructions.tex
\section{Supporting Constructions and Quantitative Bounds}
\label{app:supporting}

This appendix provides complete self-contained proofs of the five
supporting constructions and quantitative bounds referenced in
Sections~\ref{sec:f5} and~\ref{sec:f6} and Table~\ref{tab:m-roadmap}.

\subsection{Input-Controlled Switching Network Against One-Sided Retiling}
\label{app:sub-switching}

The following construction shows that even for a genuine $0$-$1$ exact
$d=0$ partition of size $O(b\sqrt{N})$, keeping one factor fixed can
obstruct every low-effective-rank real approximation of the opposite
factor on a high-rank outer literal block (Barrier~3 in
Section~\ref{subsec:f6-frontier} and Remark~\ref{rem:f5-switch}).

\begin{theorem}[Input-controlled switching network]\label{app:thm-switching}
For all sufficiently large $b$ ($N=2^b$), there exists a genuine
$0$-$1$ exact $d=0$ partition of $\KW_{f\diamond g}$ (with outer and
inner dictator functions $f(u)=u_0$ and $g(x)=x_0$) of total size
$S=O(b\sqrt{N})$ containing an outer literal group
$C\in\{0,1\}^{X_0\times Y_0}$ (on outer literal $\lambda_1=(1,0)$,
with $|X_0|=|Y_0|=2^{b-2}$) whose normalized matrix
$\bar{C}=C/\sqrt{|X_0||Y_0|}$ satisfies $r\sigma_r(\bar{C})=\Theta(1)$
at $r=\Theta(\sqrt{N})$, yet such that keeping Bob's factor $V$ fixed,
\emph{every} real (even signed) Alice approximation $\widetilde{U}$
respecting the original inner literal supports with total slice rank
$\sum_a\rank(\widetilde{U}_a)=o(N^{7/10})$ incurs normalized
nuclear-norm residual
\[
 \|\overline{\mathcal{E}}\|_* \;=\; \Omega(b),
\]
where $\overline{\mathcal{E}}$ is the matrix of residual blocks
$(\widetilde{U}(x)-U(x))V(y)^\top/\sqrt{|A_g||B_g||X_0||Y_0|}$
stacked over $(x,y)\in A_g\times B_g$.  Moreover, placing this
construction on $X_{0,1}\times Y_{0,1}$ and a transposed copy on
$X_{0,2}\times Y_{0,2}$ for equal-half splits
$X_0=X_{0,1}\sqcup X_{0,2}$ and $Y_0=Y_{0,1}\sqcup Y_{0,2}$
(covering the off-diagonal quadrants on $\lambda_0=(0,0)$)
simultaneously blocks both fixed-$V$ approximations of $U$ and
fixed-$U$ approximations of $V$.
\end{theorem}

\begin{proof}
Index coordinates from $0$ to $b-1$.  Let
$A=\{x\in\{0,1\}^b:x_0=1\}$ and $B=\{y\in\{0,1\}^b:y_0=0\}$ for
$g(x)=x_0$, and let $X_0\times Y_0\subseteq A_f\times B_f$ be the
legal rectangle $\{u_0=1,u_1=1\}\times\{v_0=0,v_1=0\}$ of the outer
literal $\lambda_1=(1,0)$ (on which $\lambda_0=(0,0)$ is also valid).
Put $L=\lfloor b/5\rfloor$, $h=2^L$, $R_*=2^{\lfloor b/2\rfloor}$,
and $G=\lceil b^4\rceil$.  We assign all switching-network and signal
slots to $\lambda_1$, and all complement and exterior slots to
$\lambda_0$; because the legal domain of $\lambda_1$ is precisely
$X_0\times Y_0$, no exterior slots belong to the $\lambda_1$ group.

\emph{Step~1: One width-$h$ input-controlled switching network.}
Index $h$ wires by $i\in\F_2^L$, and use the $L$ inner input bits
$x_1,\dots,x_L$ (distinct from $x_0$) as switching controls.  Given
initial binary columns $c_i^0(u)\in\{0,1\}$ ($u\in X_0$,
$i\in\F_2^L$), define layers $t=0,1,\dots,L-1$ recursively by
$c_i^{t+1}(u,x)=c_{i\oplus x_{t+1}e_{t+1}}^t(u,x)$ (so
$c_i^L(u,x)=c_{i\oplus x_{[1..L]}}^0(u)$) together with split slots
\[
 w_{i,0}^t(u,x)=(1-c_i^t(u,x))\one[x_{t+1}=0],\qquad
 w_{i,1}^t(u,x)=(1-c_i^t(u,x))\one[x_{t+1}=1],
\]
and duplicate auxiliary slots $\widehat{w}_{i,0}^t=w_{i,0}^t$,
$\widehat{w}_{i,1}^t=w_{i,1}^t$.  Assign the universal valid inner
literal $(0,0)$ ($x_0=1,y_0=0$) to all slots
$c_i^t,w_{i,0}^t,w_{i,1}^t$, literal $(t+1,1)$ ($x_{t+1}=0,y_{t+1}=1$)
to $\widehat{w}_{i,0}^t$, and literal $(t+1,0)$ ($x_{t+1}=1,y_{t+1}=0$)
to $\widehat{w}_{i,1}^t$.  Associate with this network $(3L+1)h$
disjoint Bob column blocks inside $Y_0$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item $h$ \emph{initial columns} enforcing $c_i^0(u,x)=c_i^0(u)$
(target $C(u,v)=c_i^0(u)$);
\item for each layer $t\in\{0,\dots,L-1\}$ and wire $i\in\F_2^L$,
three constraint column blocks (all with target $C(u,v)=1$):
\begin{align}
 \text{(split conservation, all }y\in B\text{):}
 &\quad c_i^t+w_{i,0}^t+w_{i,1}^t=1, \label{app:eq-sw-split}\\
 \text{(bit enforcement, }y_{t+1}=d'\in\{0,1\}\text{):}
 &\quad c_i^t+w_{i,d'}^t+\widehat{w}_{i,1-d'}^t=1, \label{app:eq-sw-enf}\\
 \text{(wire merge, all }y\in B\text{):}
 &\quad w_{i,0}^t+w_{i\oplus e_{t+1},1}^t+c_i^{t+1}=1.
 \label{app:eq-sw-merge}
\end{align}
\end{enumerate}
Here~\eqref{app:eq-sw-enf} occupies a single Bob column block for all
$y\in B$, activating $w_{i,0}^t+\widehat{w}_{i,1}^t$ on $y_{t+1}=0$
and $w_{i,1}^t+\widehat{w}_{i,0}^t$ on $y_{t+1}=1$, both respecting
Bob's literal supports.  Every equation is an exact $0$-$1$ partition.

\emph{Step~2: Error propagation for arbitrary signed approximations.}
Let $(\tilde{c},\tilde{w},\tilde{\widehat{w}})$ be any real
approximation respecting literal supports on the $\lambda_1$ slots,
and let $\Pi$ be any orthogonal projection acting purely on the outer
row variable $u\in X_0$ with $\Pi\one_{X_0}=0$.  Because $\Pi$ acts
only on $u$, it commutes with all $x,y$-dependent indicators, literal
supports, and wire permutations.  Denote the $\Pi$-projected residuals
of~\eqref{app:eq-sw-split}--\eqref{app:eq-sw-merge} on wire $i$ at
layer $t$ by $E_{\mathrm{split},i}^t$, $E_{\mathrm{enf},i}^t$,
$E_{\mathrm{merge},i}^t$ (and $E_0$ on the initial columns), and set
$d:=x_{t+1}$, $j:=i\oplus d e_{t+1}$, and
$r_i^t:=\Pi\tilde{w}_{i,1-d}^t$.

For every $(u,x,y)$ with $y_{t+1}=x_{t+1}=d$, literal support forces
$\Pi\tilde{\widehat{w}}_{i,1-d}^t(u,x)=0$, so
subtracting~\eqref{app:eq-sw-enf} from~\eqref{app:eq-sw-split} gives
$r_i^t(u,x)=E_{\mathrm{split},i}^t(u,x,y)-E_{\mathrm{enf},i}^t(u,x,y)$.
Throughout Step~2 and the local network estimates below, $\|\cdot\|_F$
denotes the normalized root-mean-square ($L^2$) norm over the
corresponding uniform input domain, whereas $\|\overline{\mathcal{E}}\|_*$
and $\|\Pi_j\overline{\mathcal{E}}\Gamma_j\|_F$ denote the standard
nuclear and Frobenius norms of the already-rescaled matrix
$\overline{\mathcal{E}}$.  Averaging over $\{y\in B:y_{t+1}=d\}$ yields
$\|r^t\|_F\le\sqrt{2}(\|E_{\mathrm{split}}^t\|_F+\|E_{\mathrm{enf}}^t\|_F)$.
Eliminating the active branch $\Pi\tilde{w}_{j,d}^t$
between~\eqref{app:eq-sw-split} (at wire $j$)
and~\eqref{app:eq-sw-merge} (at wire $i$, noting
$j=i\oplus d e_{t+1}$) gives
\[
 \Pi\tilde{c}_i^{t+1}-\Pi\tilde{c}_j^t
 = E_{\mathrm{merge},i}^t-E_{\mathrm{split},j}^t
   +r_j^t-r_{j\oplus e_{t+1}}^t.
\]
Hence $\|\Pi\tilde{c}^{t+1}-\mathcal{P}_d(\Pi\tilde{c}^t)\|_F\le
\|E_{\mathrm{merge}}^t\|_F+\|E_{\mathrm{split}}^t\|_F+2\|r^t\|_F$,
where $\mathcal{P}_d$ is the unitary wire swap
$i\mapsto i\oplus d e_{t+1}$.  Let $a_1,\dots,a_{3L+1}$ be the
normalized root-mean-square norms (over uniform $(i,u,x,y)$) of $E_0$
and the $3L$ layer residuals $E_{\mathrm{split}}^t,E_{\mathrm{enf}}^t,
E_{\mathrm{merge}}^t$ ($0\le t<L$).  Since $\Pi c^L$ propagates
identically with zero residual from $\Pi c^0$ and the $(3L+1)h$ column
blocks of the network receive near-equal column counts (within a
constant factor of uniform weight), telescoping across
$t=0,\dots,L-1$ and applying Cauchy--Schwarz yields
\[
 \|\Pi\tilde{c}^L-\Pi c^L\|_{F,\mathrm{wire}}
 \le C_1\sum_{\nu=1}^{3L+1} a_\nu
 \le C_1\sqrt{3L+1}\!\left(\sum_{\nu=1}^{3L+1} a_\nu^2\right)^{1/2}
 \le C_2 L\,\|\Pi E_{\mathrm{net}}\|_{F,\mathrm{net}}.
\]

\emph{Step~3: Walsh terminal rank and nuclear-norm pinching.}
Choose $G=\lceil b^4\rceil$ pairwise disjoint sets
$\{\psi_{j,i}:i\in\F_2^L\}$ ($j\in[G]$) of $h$ nonconstant orthonormal
Walsh characters on $X_0$ (possible since $Gh\ll 2^{b-2}=|X_0|$).  In
group $j\in[G]$, set $c_i^0(u)=\frac{1-\psi_{j,i}(u)}{2}\in\{0,1\}$
and instantiate $m_{\mathrm{rep}}=\lfloor R_*/(Gh)\rfloor$
identical-frequency switching networks on disjoint Bob column blocks
inside $Y_0$, partitioning the reserved half of $Y_0$ into near-equal
blocks (so each group carries Bob mass $\Theta(1/G)$ and each wire
block carries mass $\Theta(1/(G m_{\mathrm{rep}}(3L+1)h))$).  Let
$\Pi_j$ be the orthogonal projection on $L^2(X_0)$ onto
$\operatorname{span}\{\psi_{j,i}:i\in\F_2^L\}$.  For every terminal
wire $i$ in group $j$,
$\Pi_j c_i^L(u,x)=-\frac{1}{2}\psi_{j,i\oplus x_{[1..L]}}(u)$ has $h$
equal normalized singular values $\frac{1}{2\sqrt{h}}$, so any
approximation $\tilde{c}_i^L$ of rank $\le h/2$ incurs normalized
Frobenius error
$\|\Pi_j(\tilde{c}_i^L-c_i^L)\|_F\ge\sqrt{\frac{h}{2}\cdot\frac{1}{4h}}
=\frac{1}{2\sqrt{2}}$.

Therefore, if a network in group $j$ has at least $h/2$ terminal slots
of rank $\le h/2$, Step~2 gives
$\|\Pi_j E_{\mathrm{net}}\|_{F,\mathrm{net}}=\Omega(1/L)$.  Let
$\Gamma_j$ be the orthogonal projection onto group $j$'s Bob column
blocks.  Since $\{\Pi_j\}_{j=1}^G$ and $\{\Gamma_j\}_{j=1}^G$ are each
pairwise orthogonal, nuclear-norm pinching (taking dual
spectral-norm-$1$ witnesses $W_j=\Pi_j W_j\Gamma_j$ and summing
$W=\sum_j W_j$ with $\|W\|_{\op}\le 1$) gives
\[
 \|\overline{\mathcal{E}}\|_*
 \ge \sum_{j=1}^G \|\Pi_j\overline{\mathcal{E}}\Gamma_j\|_*
 \ge \sum_{j=1}^G \|\Pi_j\overline{\mathcal{E}}\Gamma_j\|_F.
\]
Since group $j$ carries Bob mass $\Theta(1/G)$, every group $j$ in
which at least half the networks fail to supply rank $>h/2$ to half
their terminal slots contributes
$\|\Pi_j\overline{\mathcal{E}}\Gamma_j\|_F\ge\Omega(1/(L\sqrt{G}))$.
The total number of terminal slots across all $G m_{\mathrm{rep}}$
networks is $\Theta(R_*)$, and total network slots is
$O(LR_*)=O(b\sqrt{N})$.  Any approximation $\widetilde{U}$ with
$\sum_a\rank(\widetilde{U}_a)=o(R_*h)=o(N^{7/10})$ forces $\Omega(G)$
groups to fail, giving
\[
 \|\overline{\mathcal{E}}\|_*
 \ge \Omega(G)\cdot\Omega\!\left(\frac{1}{L\sqrt{G}}\right)
 = \Omega\!\left(\frac{\sqrt{G}}{L}\right)
 = \Omega(b).
\]

\emph{Step~4: Completing the exact $0$-$1$ partition and signal block.}
Reserve half of $Y_0$'s columns for a block-repeated identity signal
$I_{R_*}$ ($R_*$ slots on outer literal $\lambda_1$ and inner literal
$(0,0)$), and place all $G m_{\mathrm{rep}}$ switching networks on the
remaining half of $Y_0$ (also on $\lambda_1$).  The network part of
$C$ has rank at most $1+Gh=o(N^{1/4})$, so for
$r=\lfloor R_*/2\rfloor=\Theta(\sqrt{N})$, Weyl's perturbation gives
$\sigma_r(\bar{C})=\Theta(1/R_*)$, hence $r\sigma_r(\bar{C})=\Theta(1)$.
Inside $X_0\times Y_0$, tile $J_{X_0\times Y_0}-C$ on $\lambda_0$:
$J_{R_*}-I_{R_*}=\sum_{i=1}^{R_*} e_i(\one-e_i)^\top$ uses $R_*$
disjoint rectangles, the initial Walsh complements $1-c_i^0(u)$ use
$O(Gh)$ slots, and~\eqref{app:eq-sw-split}--\eqref{app:eq-sw-merge}
have empty complement.  Outside $X_0\times Y_0$, cover
$(A_f\times B_f)\setminus(X_0\times Y_0)$ by two trivial rectangles on
$\lambda_0$.  Total size is $S=O(bR_*+R_*+Gh)=O(b\sqrt{N})$.  Finally,
splitting $X_0=X_{0,1}\sqcup X_{0,2}$ and $Y_0=Y_{0,1}\sqcup Y_{0,2}$
into equal halves, placing this construction on
$X_{0,1}\times Y_{0,1}$ and a transposed copy (swapping $A\leftrightarrow B$
by flipping bit~$0$ and flipping control-bit literal polarities while
keeping inner literal $(0,0)$) on $X_{0,2}\times Y_{0,2}$, and
covering the off-diagonal quadrants on $\lambda_0$ blocks fixed-factor
approximations on both sides simultaneously.
\end{proof}

\subsection{Stacked-Shell Non-Negative Weyl Lift and Same-Address Extractor}
\label{app:sub-same}

We next prove the stacked-shell continuous Weyl upper bounds and the
fixed same-address neutral real extractor of width $2^{5b/8+o(b)}$
cited in Remark~\ref{rem:f5-same} and Barrier~6 of
Section~\ref{subsec:f6-frontier}.  Write
\[
 L_1=b^{1/3}(\log b)^{2/3},\qquad L_2=b^{2/3}(\log b)^{1/3},
\]
and for $K\ge 2$ encode $0,\dots,K-1$ by $\ell=\lceil\log K\rceil$
bits, setting $P(u,v)=d_H(u,v)/(2\ell)$.  Recall from the upper bound
of Theorem~\ref{thm:f3-single} that every $b$-bit table $g$ admits a
scalar exact $0$-$1$ partition of $\KW_g$ of size $O(b\sqrt{N})$.

\begin{lemma}[Weyl selection on a shell]\label{app:lem-weyl}
Take integers $R\ge 2$, $t,w\ge 1$, $q=2tR^{w+1}+1$, $Q=q^t$, and
$\omega=\exp(2\pi\mathrm{i}/q)$.  On the basis indexed by
$(\Z/q\Z)^t$ put
\[
 W(a,c)e_u=\omega^{\langle c,u\rangle}e_{u+a}.
\]
Write $x=(a,c)\in\{0,\dots,R^w-1\}^{2t}$ as
$\sum_{\nu=0}^{w-1} R^\nu x^{(\nu)}$ in base $R$.  For
$s\in(\Z/q\Z)^w$ set
$\ell_x(s)=\sum_\nu s_\nu x^{(\nu)}=(\alpha,\zeta)$ and
$T_{x,s}=W(-\zeta,\alpha)$.  If $y$ lies in the same box and
$\|y\|_2=\|x\|_2$, then
\[
 q^{-w}\sum_{s\in(\Z/q\Z)^w}\omega^{-\langle\ell_x(s),x\rangle}
 W(x)^{-1}T_{x,s}W(y)T_{x,s}^{-1}=\one[x=y]I_Q.
\]
For nonzero $x$ the readout also annihilates $W(0)$.
\end{lemma}

\begin{proof}
Multiplication on $e_u$ gives
$W(a,c)W(a',c')=\omega^{\langle c,a'\rangle}W(a+a',c+c')$.
Conjugating $W(y)$ by $T_{x,s}$ therefore contributes the phase
$\omega^{\langle\ell_x(s),y\rangle}$.  Averaging independently in each
$s_\nu$ gives zero unless
$\langle x^{(\nu)},y-x\rangle\equiv 0\pmod q$ for every $\nu$, by the
geometric sum.  Each integer inner product has absolute value strictly
less than $2tR^{w+1}<q$.  Thus $\langle x,y-x\rangle=0$, which
excludes $y=0$ for $x\neq 0$ and on the shell $\|y\|_2=\|x\|_2$ forces
$\|y-x\|_2^2=0$, i.e., $y=x$.  At $y=x$ every summand equals $I_Q$.
\end{proof}

\begin{theorem}[Stacked shells and macroscopic signal]\label{app:thm-stacked}
For every fixed $0<\delta\le 1/4$, all sufficiently large $b$, and
every $b$-bit $g$, with $K=\lfloor 2^{b/2}\rfloor$, deterministic
constructions give
\begin{align*}
 S_{\AT}\!\left(J_K+\frac{\delta^2}{48}I_K,g\right)
 &\le 2^{(3/4+\delta)b},\\
 S_{\AT}\!\left(P+\frac{\delta^2}{48b}(J_K-I_K),g\right)
 &\le 2^{(3/4+\delta)b}.
\end{align*}
More generally, for $1/2\le\kappa\le 1$, $K=\lfloor 2^{\kappa b}\rfloor$,
and $0\le\theta\le (1-\kappa)/2$, both $J_K+eI_K$ and
$P+e(J_K-I_K)$ admit $\AT$-tilings of size
\[
 2^{((1+\kappa)/2-\theta)b+O(L_2)}
 \qquad\text{for every }0<e\le 2^{-\theta b-C_0 L_1}
\]
for an absolute constant $C_0$, where auxiliary signs may depend on $g$.
\end{theorem}

\begin{proof}
\emph{The table.}
Set $\gamma=(1-\kappa)/2-\theta$.  Assign
$b_u=b_v=\lfloor\gamma b\rfloor$ bits to two routes $u_z,v_z$,
$b_p=\lfloor 2\theta b\rfloor$ bits to a phase, and the remaining bits
to a displacement.  Prepend a fixed $1$ to the displacement; its
length $b_a$ satisfies $\kappa b+1\le b_a<\kappa b+4$, so $b_p<b_a$.
Take $R=2^d$, $twd\ge b_a$, and $q,Q$ as in Lemma~\ref{app:lem-weyl}.
Pad displacement and phase separately with zeros and cut each into $t$
words of $wd$ bits, producing $\widehat{z}=(a_z,p_z)$ in the box of
Lemma~\ref{app:lem-weyl}.  Then $Q\ge 2^{twd}>K$.  Put
\[
 H(z)=\|\widehat{z}\|_2^2,\qquad P_*=2tR^{2w}+1,\qquad L=2^{b_u}.
\]
Stack the shells in a single rectangular matrix
\[
 F=\sum_z\chi(z)\bigl(g(z)-\tfrac{1}{2}\bigr)\,
 e_{H(z)}\otimes(e_{u_z}e_{v_z}^\top)\otimes W(\widehat{z})
 \in\C^{P_*LQ\times LQ},
\]
where $\chi$ will be a product of local signs.  Each entry fixes both
routes and the displacement by the row minus the column of its Weyl
block (since each displacement coordinate is smaller than $q$), so at
most $2^{b_p}$ phase strings contribute.  In particular
$M_F=\|F\|_{\max}=1/2$ when $b_p=0$ and $\chi=1$.

\emph{One readout chain per character.}
For each $s\in(\Z/q\Z)^w$, abbreviate $T=T_{\widehat{x},s}$ and
$\ell'_x=\ell_{\widehat{x}}(s)$, and form the product $M_s(x)$ with
left end, table, and right end
\[
 \chi(x)e_{H(x)}^\top\otimes e_{u_x}^\top\otimes
 \bigl(\omega^{-\langle\ell'_x,\widehat{x}\rangle}W(\widehat{x})^{-1}T\bigr),
 \qquad q^{-w}F,\qquad e_{v_x}\otimes T^{-1},
\]
of successive dimensions $Q,P_*Q,P_*LQ,LQ,Q$.  To realize the left end
locally, start with $e_0^\top\otimes I_Q$, at step $i$ shift shell row
$h$ to $h+a_{x,i}^2+p_{x,i}^2$ (zero on overflow) while applying the
$i$th tensor component of the phased unitary on the Weyl register, and
insert route selectors chunk by chunk.  On the right, contract the
column route in reverse order and apply the $t$ components of
$T^{-1}$.  Insert the scalar sign factors at the start.  Every left
factor has at most one nonzero of modulus $1$ per row, and every right
factor has the analogous column property; both properties persist for
consecutive products even with mixed local inputs.  The chosen shell
and routes isolate addresses to which Lemma~\ref{app:lem-weyl}
applies, so $\sum_s M_s(x)=(g(x)-1/2)I_Q$ since $\chi(x)^2=1$.

\emph{Literal differencing and background.}
Let $J_0$ count the input-dependent positions, write $\mathcal{P}_j$
for the realizable patterns on the physical bits $G_j$ read at
position $j$, and set $P_{\max}=\max_j|\mathcal{P}_j|$.  For
$x\in A_g$ and $y\in B_g$, telescope $M_s(x)-M_s(y)$ one factor at a
time using the $x$ prefix and $y$ suffix.  Position $j$ (factor $C_j$)
contributes, for each distinct $a,c\in\mathcal{P}_j$,
\[
 g_A g_B L_{<j}(x)(C_j(a)-C_j(c))R_{>j}(y),\qquad
 g_A=\one[x_{G_j}=a],\quad g_B=\one[y_{G_j}=c].
\]
The first differing physical bit supplies a valid oriented literal.
Split the difference into two products, absorbing the fixed matrix
into the left side before $F$ and into the right side after $F$.  One
side is sparse (at most one nonzero per output row or column), while
every entry of the other side has modulus at most $B_*=q^{-w}M_F$.

Restrict to the first $K$ indices and take real parts.  For a complex
product $LR$ use the two real channels $(\Re L,\Re R)$ and
$(-\Im L,\Im R)$, absorbing the difference sign into one end.  If the
left side is sparse, let $\iota(u,x)$ be its selected complex index
(or a dummy index $\perp$ for a zero row), let $u_m,v_m$ be the real
vectors at index $m$ with their pattern gates (zero at $\perp$), and
set $p_m(u,x)=g_A\one[\iota(u,x)=m]$, $q_m(v,y)=B_*g_B$ (and
symmetrically when the right side is sparse).  Then $p_m\ge|u_m|$,
$q_m\ge|v_m|$, and
\begin{align*}
 \tfrac{1}{2}\bigl((p_m+u_m)(q_m+v_m)^\top
 +(p_m-u_m)(q_m-v_m)^\top\bigr)&=p_m q_m^\top+u_m v_m^\top,\\
 \sum_m p_m q_m^\top&=B_* g_A g_B J_K,
\end{align*}
giving valid non-negative slots with the same literal masks.  Summing
over both channels, both difference terms, and all $q^w$ characters
yields background $4M_F\one[x_{G_j}\neq y_{G_j}]J_K$ at position $j$.
For each equal pattern, restrict the scalar $O(b\sqrt{N})$-slot
partition of $\KW_g$ to that pattern and scale by $4M_F J_K$.  In
total we obtain an $\AT$-tiling of $I_K+\beta J_K$ with
\begin{equation}\label{app:eq-chain}
 \beta=4M_F J_0,\qquad
 S_+\le 8q^w J_0 P_{\max}^2(P_*LQ+1)+J_0 P_{\max}O(b\sqrt{N}).
\end{equation}

\emph{Prescribing the targets.}
Whenever $e\beta\le 1$, scaling by $e$ and adding $(1-e\beta)J_K$ via
the scalar partition tiles $J_K+eI_K$.  For the hollow target, let
$D_{jc}$ be the rectangle of pairs $(u,v)$ with bit $j$ equal to
$(c,1-c)$ and let $E_{jc}$ be its indicator restricted to equal
prefixes of length $j-1$.  Then $\sum_{j,c}E_{jc}=J_K-I_K$ and
$\sum_{j,c}\one_{D_{jc}}=2\ell P$.  On each $(j,c)$, index rows and
columns of the constructed tiling by their $(j-1)$-bit prefix numbers
(at most $2^{\ell-1}\le K$), zeroing each side outside $D_{jc}$; this
tiles $E_{jc}+\beta\one_{D_{jc}}$.  Scaling by $e$ and adding
$(1/(2\ell)-e\beta)\one_{D_{jc}}$ via the scalar partition works
whenever $2\ell e\beta\le 1$, at cost at most
$2\ell(S_++O(b\sqrt{N}))$.

\emph{Subexponential overhead.}
Take $d=\lceil\log(2b+2)\rceil$, $w=\lceil((b+1)/d)^{1/3}\rceil$,
$t=\lceil b_a/(wd)\rceil$, $p=\lceil(b/\log b)^{1/3}\rceil$, and route
chunks of at most $wd$ bits.  Split the phase bits into $p'\le p$
nonempty groups of at most $\lceil b/p\rceil$ bits and take $\chi$ to
be the product of independent fair signs indexed by group and local
pattern.  For fixed $g$, either real component of an entry of $F$ is a
sum of distinct sign monomials (one variable per group) of $L^2$ norm
at most $2^{\theta b}/2$.  In one group, expanding the $(2m)$th moment
retains only even multiplicities; pairing the $2m$ positions in at
most $(2m)^m$ ways bounds the $L^{2m}$ norm by $\sqrt{2m}$ times the
$L^2$ norm, and conditioning on the remaining groups with
$\|\sum_i a_i^2\|_m\le\sum_i\|a_i\|_{2m}^2$ iterates this to
$(2m)^{p'/2}$ times the $L^2$ norm.  At $m=4b$, exceeding
$(8b)^{p/2}2^{\theta b}$ has probability at most $2^{-8b}$ per
component.  Since $wd=\Theta(L_1)$, $\log Q=\kappa b+O(L_2)$,
$\log P_*=O(L_1)$, $\log(q^w),\log P_{\max}=O(L_2)$, and $J_0=O(b)$,
we have $2P_*(LQ)^2<2^{3b}$ for large $b$, so a union bound yields
signs with $M_F\le 2^{\theta b+O(L_1)}$.  Substituting into
\eqref{app:eq-chain} gives the general claim.

\emph{Constant signal.}
Set $\kappa=1/2$, $\theta=0$, and $\chi=1$.  Take
$w=t_u=t_v=\lceil 2/\delta\rceil$, $t=\lceil 4(w+1)/\delta\rceil$, and
$d=\lceil b_a/(tw)\rceil$, splitting each route into $t_u$ or $t_v$
nearly equal chunks.  Then $J_0=2t+t_u+t_v$,
$\delta^2 J_0\le 16+20\delta+4\delta^2\le 21.25$, and
$\beta=2J_0\le 42.5/\delta^2$, so $(2\ell)\beta\delta^2/(48b)<1$ for
large $b$.  Dividing $\log Q,\log P_*,\log(q^w),\log(P_{\max}^2)$ by
$b$ gives bounds $\frac{1}{2}+\frac{1}{2w}$, $\frac{1}{t}$,
$\frac{w+1}{2t}$, and $\max\{\frac{1}{t},\frac{1}{2t_u}\}$ up to
$o(1)$, so the main exponent is at most
$\frac{3}{4}+\frac{3\delta}{4}+o(1)<\frac{3}{4}+\delta$, while the
filling exponent is at most $\frac{1}{2}+\frac{\delta}{8}+o(1)$.
\end{proof}

\begin{lemma}[Multilevel identity decomposition]\label{app:lem-energy}
For every $s\ge 2$ there are $O(s\log(2s))$ non-negative rank-$1$
terms $T_j=p_j q_j^\top$ and real coefficients with
\[
 I_s=\sum_j c_j T_j,\qquad \sum_j T_j\le J_s,\qquad
 |c_j|\le 1,\qquad \sum_j c_j^2=O(\log^4(2s)).
\]
They partition into $O(\log(2s))$ groups of constant $|c_j|$ within
each group.  Conversely, even signed rank-$1$ terms with
$\sum_j|T_j|\le J_s$ require $\sum_j c_j^2=\Omega(\log(2s))$.
\end{lemma}

\begin{proof}
Put $L=\lfloor(\log s)/2\rfloor$ and $n=\lceil 128\ln(2s)\rceil$.  At
level $i\in\{0,\dots,L\}$ let $m=2^i$ and take $nm$ maps
$a_{it}:[s]\to[m]$, constant at level~$0$.  Each map produces two
independent children: append to each point's old label an independent
uniform symbol from four choices ($4m$ sublabels) and pair the $4m$
sublabels by a uniform perfect matching to form $2m$ new labels.  Set
$A_i(u,v)=(nm)^{-1}\sum_t\one[a_{it}(u)=a_{it}(v)]$.  We claim that
one can choose maps with $A_i(u,v)\le 2/m$ for all $u\neq v$ and
$0\le i\le L$.  Indeed, for fixed $u\neq v$ let $Z_i=nmA_i(u,v)$.  An
old collision persists with probability $1/4+3/(4(4m-1))$, and a
non-collision merges with probability $1/(4m-1)$.  Conditional on
$Z_i\le 2n$, $Z_{i+1}$ is a sum of independent indicators of mean
$2(nm+(m-1)Z_i)/(4m-1)\le 3n/2$.  By $\E e^{tZ}\le\exp((e^t-1)\E Z)$
at $t=\ln(4/3)$, the probability of exceeding $2n$ is at most
$\exp(-(2\ln(4/3)-1/2)n)$.  Summing over first failing levels and
$<s^2$ pairs gives $<1$, since $128(2\ln(4/3)-1/2)>9$.

For one child let $O,W,H$ be the equality matrices of old labels,
sublabels, and new labels.  In $O-H=(O-W)-(H-W)$, the first term is a
sum of at most $12m$ rectangles (ordered distinct sublabels inside an
old class) and the second is a sum of at most $4m$ rectangles (paired
sublabels in either order).  Averaging over $2nm$ children splits
$A_i-A_{i+1}$ into at most $32nm^2$ signed weighted rectangles whose
absolute sum vanishes on the diagonal and is at most
$A_i+A_{i+1}\le 3/m$ off it.  The non-negative matrix $A_L-I_s$ splits
by rows into at most $s<4\cdot 4^L$ terms summing to at most $2/2^L$.

Let $i_0=\lceil\log(6(L+1))\rceil$.  If $i_0>L$, use the diagonal
decomposition (affecting only finitely many $s$).  Otherwise write
\[
 I_s=A_{i_0}-\sum_{i=i_0}^{L-1}(A_i-A_{i+1})-(A_L-I_s).
\]
Split $A_{i_0}$ by maps and classes into at most $n4^{i_0}$ terms with
coefficient~$1$ (off-diagonal sum $\le 2/2^{i_0}\le 1/2$).  At each
remaining level $i\in\{i_0,\dots,L\}$, divide every absolute term by
$w_i=6(L+1)/2^i\le 1$ and put its sign times $w_i$ in the coefficient;
each level contributes at most $1/(2(L+1))$ off the diagonal and~$0$
on it, while $A_{i_0}$ supplies the diagonal.  Summing counts gives
$O(ns)$ terms and
$\sum_j c_j^2\le n4^{i_0}+\sum_{i=i_0}^L 32n4^i w_i^2=O(n(L+1)^3)$.

Conversely, order coefficients by decreasing $|c_j|$ (padding by
zeros).  The first $l$ terms sum to a matrix $A$ of rank $\le l$ with
$\|I_s-A\|_{\max}\le t=|c_{l+1}|$.  Hence
$s(1-t)\le\operatorname{tr}(A)\le\sqrt{l}\|A\|_F
\le\sqrt{l}(\sqrt{s}+st)$, which forces $t\ge 1/(4\sqrt{l})$ for
$1\le l\le s/4$; also $|c_1|\ge 1$.  Summing squares proves the
converse.
\end{proof}

\begin{theorem}[Fixed same-address neutral real extractor]\label{app:thm-same}
For $M=N=2^b$ and $K=\lfloor\sqrt{N}\rfloor$, there exist fixed real
matrices $B_z\in\R^{D\times D}$ and ends $P_x\in\R^{K\times D}$,
$Q_x\in\R^{D\times K}$ ($x,z\in[M]$) satisfying all $M^2$ neutral
extraction identities $P_x B_z Q_x=\one[x=z]I_K$ and $P_x Q_x=0$ with
width $D\le 2^{5b/8+O(L_2)}$, profile bound
$\max_x\|\,|P_x|\,V\,|Q_x|\,\|_{\max}\le 4$ for
$V_{ij}=(\sum_z B_z(i,j)^2)^{1/2}$, and same-address random envelope
$\E\max_x\|\,|P_x|\,|F|\,|Q_x|\,\|_{\max}=O(\sqrt{b})$ for
$F=\sum_z\epsilon_z B_z/2$ with independent fair signs $\epsilon_z$.
\end{theorem}

\begin{proof}
Take $s=2^{\lfloor b/4\rfloor}$ and $t=\lceil K/s\rceil$.  We realize
$I_s\otimes I_t$ and restrict to $K$ coordinates.  For each constant-modulus
group in Lemma~\ref{app:lem-energy}, write $l$ for its number of terms
and $w\in(0,1]$ for their common modulus, so $l=O(bs)$ and
$lw^2=O(b^4)$.  Split addresses as $(z_0,z_1)\in[a]\times[M/a]$ with
$a=2^{\lceil\log l\rceil}$ (which divides $M$ for large $b$).

For the $a$ coarse addresses we build $a$ edge-disjoint induced
$l$-matchings on shores of size $H\le l2^{O(\sqrt{\log(2l)})}$.  Set
$r=3+\lceil\sqrt{\log(2l)}\rceil$ and
$h=\lceil(2rl)^{1/(r-2)}\rceil$.  Squared Euclidean norms on
$\{0,\dots,h-1\}^r$ take at most $rh^2$ values, so by pigeonhole some
sphere contains at least $l$ points.  Encoding $l$ of them in base
$2h$ yields $U\subseteq\{0,\dots,n-1\}$ with
$n=(2h)^r=l2^{O(\sqrt{\log(2l)})}$; since base-$2h$ addition of digits
in $\{0,\dots,h-1\}$ has no carries and a sphere has no nontrivial
midpoint, $U$ contains no nonconstant $3$-term arithmetic progression.
Index $[a]$ by $z_0\in\{2n,\dots,2n+a-1\}$ and place the $l$ edges
$(z_0-2u,z_0-u)$ ($u\in U$) on shores $\{0,\dots,2n+a-1\}$ of size
$H=2n+a\le l2^{O(\sqrt{\log(2l)})}$.  The difference $u$ determines
$u$ and then $z_0$, and a cross edge $(z_0-2u,z_0-u')=(z_1-2u'',z_1-u'')$
gives $u'+u''=2u$, forcing $u=u'=u''$ and $z_1=z_0$.  Denote the $j$th
edge of matching $z_0$ by $(r(z_0,j),d(z_0,j))$.

For the $m'=M/a$ fine addresses put $A=\lceil\log t\rceil$ and
$p=\min\{A,\lfloor\log(w^{-2})\rfloor\}$.  For large $b$ we have
$A+p\le\log m'$, since $s,t\asymp M^{1/4}$ and $a=O(bs)$.  Allocate
$A$ displacement bits, $p$ phase bits, and split the remaining bits as
evenly as possible between two routes.  Apply the single-input complex
Weyl readout chain of Theorem~\ref{app:thm-stacked} with $\chi=1$ and
parameters $d=\lceil\log(2b+2)\rceil$,
$w_0=\lceil((b+1)/d)^{1/3}\rceil$, and $t_0=\lceil A/(w_0 d)\rceil$
(no leading $1$-bit is needed: on shell $H(z)=0$, the only point is
$\widehat{z}=0$, which is isolated by its shell and routes).  Form the
block-diagonal table across all $A_{\mathrm{ch}}=q^{w_0}$ characters,
concatenate the left ends with factor $A_{\mathrm{ch}}^{-1}$ and the
right ends without that factor, restrict to $t$ outputs, and realify
each complex entry $a+\mathrm{i}b\mapsto\bigl(\begin{smallmatrix}a&-b\\b&a\end{smallmatrix}\bigr)$
(retaining the top row of each $2\times 2$ output block on the left
and the left column on the right).  The resulting real matrices
satisfy $L_{x_1}G_{z_1}R_{x_1}=\one[x_1=z_1]I_t$, are block diagonal
across characters, and have entry profile $V_{\mathrm{fine}}$
vanishing off the character diagonal and bounded by $2^{p/2}$ on every
diagonal block (since each table entry fixes both routes and the
displacement, leaving at most $2^p$ phase strings).  Within each
character block, every row of $L_{x_1}$ has $\ell_1$ norm at most
$\sqrt{2}/A_{\mathrm{ch}}$ and every column of $R_{x_1}$ has $\ell_1$
norm at most $\sqrt{2}$.  Summing over all $A_{\mathrm{ch}}$ blocks
gives
\[
 |L_{x_1}|\,V_{\mathrm{fine}}\,|R_{x_1}|
 \le \sum_{s} \frac{\sqrt{2}}{A_{\mathrm{ch}}}\,2^{p/2}\sqrt{2}\,J_t
 = 2\cdot 2^{p/2} J_t,
\]
with inner dimension
$d_*\le 2^{A+\lceil(\log m'-A-p)/2\rceil+O(L_2)}
\le\sqrt{m't/2^p}\,2^{O(L_2)}$.

In the group table for $(z_0,z_1)$, place $c_j G_{z_1}$ in block
position $(r(z_0,j),d(z_0,j))$ and zeros elsewhere.  At $(x_0,x_1)$,
put $p_j\otimes L_{x_1}$ in block column $r(x_0,j)$ of the left end
and $q_j^\top\otimes R_{x_1}$ in block row $d(x_0,j)$ of the right
end.  Inducedness of the coarse matchings ensures the group
contributes
\[
 \one[x_0=z_0]\one[x_1=z_1]
 \left(\sum_{j\text{ in group}} c_j p_j q_j^\top\right)\otimes I_t,
\]
and because each coarse edge belongs to a unique color, its profile
readout is bounded entrywise by
$2w2^{p/2}(\sum_{j\text{ in group}} p_j q_j^\top)\otimes J_t$.
Taking the direct sum over all $O(b)$ groups, using $w2^{p/2}\le 1$
and $\sum_j p_j q_j^\top\le J_s$, yields profile readout at most
$2J\le 4J$.  Each group has inner dimension
\[
 Hd_*\le \sqrt{Mt}\sqrt{l/2^p}\,2^{O(L_2)}\le 2^{5b/8+O(L_2)},
\]
since $l/2^p\le 2lw^2=O(b^4)$ when $p<A$ and
$l/2^p\le l/t=O(bs/t)=O(b)$ when $p=A$.  Summing over $O(b)$ groups
preserves the exponent.  Placing the resulting rectangular table
$M_z$ in the off-diagonal block $\bigl(\begin{smallmatrix}0&M_z\\0&0\end{smallmatrix}\bigr)$
with ends $[P_x,0]$ and $\binom{0}{Q_x}$ enforces neutrality
($P_xQ_x=0$) at factor at most $2$ in width while preserving both the
readouts and the profile bound.

Finally, for every entry $(i,j)$ with $V_{ij}>0$, put
$Z_{ij}=F_{ij}/V_{ij}$, which equals
$\sum_z(B_z(i,j)/(2V_{ij}))\epsilon_z$.
Since $\sum_z(B_z(i,j)/(2V_{ij}))^2=1/4$ and $\cosh u\le e^{u^2/2}$,
we have $\E e^{\pm\lambda Z_{ij}}\le e^{\lambda^2/8}$ for every
$\lambda>0$.  Summing over all nonzero-profile entries and applying
Jensen's inequality yields
\[
 \E\max_{V_{ij}>0}\frac{|F_{ij}|}{V_{ij}}
 \le \frac{\ln(2D^2)}{\lambda}+\frac{\lambda}{8}
 = O(\sqrt{\log(2D)})=O(\sqrt{b})
\]
at $\lambda=\sqrt{8\ln(2D^2)}$.  Since $F_{ij}=0$ wherever $V_{ij}=0$,
multiplying by the deterministic profile bound~$4$ yields
$\E\max_x\|\,|P_x|\,|F|\,|Q_x|\,\|_{\max}=O(\sqrt{b})$.
\end{proof}

\subsection{Universal Two-Shift Upper Bound for \texorpdfstring{$J_m-I_m$}{Jm-Im}}
\label{app:sub-two-shifts}

At $m=2^{\lfloor b/2\rfloor}$, copying the scalar $O(b\sqrt{N})$-slot
partition across $m$ rows gives $S_{01}(D_m,g)=O(mb\sqrt{N})$ for
$D_m=J_m-I_m$.  The next theorem removes the factor~$b$ uniformly for
every $b$-bit function $g$ (Remark~\ref{rem:f5-benchmark}).

\begin{theorem}[Two shifts for arbitrary truth tables]\label{app:thm-two-shifts}
For every $b$-bit function $g$ and $m=2^{\lfloor b/2\rfloor}$,
\[
 S_{01}(D_m,g)\le (c_b+o(1))m\sqrt{N},\qquad
 c_{2n}=4,\quad c_{2n+1}=3\sqrt{2},
\]
with an error term uniform in $g$.
\end{theorem}

\begin{proof}
Split $x=(\alpha,a,c)$ and $y=(\beta,a',c')$ into lengths $k,l,d$ with
$k\ge 1$ and $k+l+d=b$.  Write $P=2^k$, $L=2^l$, $H=2^d$, and
$T_0=lL+dH$.  Recall the balanced half-split scalar partition (which
applies to any segment lengths $l,d$): for a common fixed prefix, if
the mixed point $(a,c')$ has value~$1$, fix $a$ and the first
differing position of $a,a'$ (Bob tests both conditions and the value
from this slot name); otherwise fix $c'$ and the first difference of
$c,c'$ (Alice tests both conditions).  This uses $T_0$ disjoint
rectangles.

For $m=P^2 K$ we prove
\begin{equation}\label{app:eq-two-shifts}
 S_{01}(D_m,g)\le mT_0+P^3 T_0+P^4(1+L+H)+mP^2
 +m\sum_{i=1}^k\min(2^i L,2^{k-i+1}H).
\end{equation}
For arbitrary $m$, increase $m$ to $P^2\lceil m/P^2\rceil$ and
restrict.  Label the outer points $(q,r)$ and $(q',s)$ with
$q,q'\in\F_2^{2k}$ and $0\le r,s<K$.  For a $k$-bit string $t$, let
$F_j(t)$ place its first $j$ bits in register~$2$ and its remaining
bits in register~$1$ (preserving positions, padded by zeros).  Set
\[
 q_j=q\oplus F_j(\alpha\oplus\beta),\qquad
 G_j=g(\alpha_{\le j}\beta_{>j},a,c')\qquad (0\le j\le k).
\]
When $\alpha\neq\beta$, the path never visits $q$, and after
suppressing consecutive repeats it has no repeated vertices because
each step moves a $1$-bit permanently from register~$1$ to
register~$2$; unchanged steps also leave $G_j$ unchanged.

For $s\neq r$, first handle $(q'=q_0,G_0=1)$ and $(q'=q_k,G_k=0)$.
In the first case fix $q\oplus F_0(\alpha)=q'\oplus F_0(\beta)$, $r$,
$a$, and the first difference of $a,a'$ (each side checks equality
with the fixed value, and Bob checks $G_0=1$ and $s\neq r$).  In the
second case fix the analogous common value for $F_k$, then $s$, $c'$,
and the first difference of $c,c'$ (Alice checks $G_k=0$ and
$r\neq s$).  These $mT_0$ slots are disjoint since endpoints differ
when $\alpha\neq\beta$ and the tests are complementary when
$\alpha=\beta$.

For $s=r$ and each $i$ with $\alpha_i\neq\beta_i$, output position $i$
under the condition $(q'=q_{i-1},G_{i-1}=1)$ or $(q'=q_i,G_i=0)$.
Write $\Delta_i$ for the vector with a $1$ at position $i$ in both
registers and zeros elsewhere.  Fixing $r$,
$h=q\oplus F_{i-1}(\alpha)$, $a$, and $\alpha_{\le i}$, Bob checks the
differing bit and equal offset, computes $G_{i-1},G_i$, and takes the
union of the corresponding tests $q'=h\oplus F_{i-1}(\beta)$ and
$q'=h\oplus F_{i-1}(\beta)\oplus\Delta_i$.  Alternatively, fixing $s$,
$h=q'\oplus F_{i-1}(\beta)$, $c'$, and $\beta_{\ge i}$, Alice knows
both values and tests $q=h\oplus F_{i-1}(\alpha)$ or its translate by
$\Delta_i$.  Both versions fix the literal and enforce $q'\neq q$.
Choosing the cheaper version at each $i$ contributes the sum
in~\eqref{app:eq-two-shifts}.  At every strict internal vertex of the
path the arrival and departure tests are complementary, so the
endpoints receive $G_0$ and $1-G_k$ respectively and every strict
internal vertex receives~$1$.

If $\alpha=\beta$, only $q'\neq q$ remains; fix $(\alpha,q)$ and apply
the scalar construction with unrestricted offsets ($P^3 T_0$ slots).
If $\alpha\neq\beta$, fix $(\alpha,\beta,q)$ and use the first prefix
difference to complete the partition:
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item group all $q'$ outside the path other than $q$ into one slot
(all offsets), and group $q$ and the strict internal vertices into one
slot per $r$ with $s\neq r$ (at most $P^4+mP^2$ slots);
\item at $q'=q_0$ fill all offsets for $G_0=0$ by fixing $a$, and at
$q'=q_k$ fill all offsets for $G_k=1$ by fixing $c'$ (at most
$P^4(L+H)$ slots).
\end{itemize}
Every test is local to one side and partitions the off-diagonal pairs,
proving~\eqref{app:eq-two-shifts}.

For large $b$, take $k=\lceil 4\log b\rceil$ and split $b-k$ as evenly
as possible.  Then $P^2$ divides $m=2^{\lfloor b/2\rfloor}$,
$P=O(b^4)$, and $T_0=O(b\sqrt{N/P})$, so every term outside the sum is
$o(m\sqrt{N})$.  With $j=l+i$, the summand is
$\min(2^j,2^{b+1-j})$, whose sum over all $j\in\Z$ equals
$4\cdot 2^n$ for $b=2n$ and $6\cdot 2^n=3\sqrt{2}\sqrt{N}$ for
$b=2n+1$.
\end{proof}

\subsection{Two-Block Area Condition for Binary Partitions}
\label{app:sub-area}

For $g\oplus g$, let $S_i$ be the number of slots labeled in block~$i$
in an exact $0$-$1$ partition of $\KW_{g\oplus g}$, and let $M_i$ be
their sum of incidence products ($M_1+M_2=1$ on legal inputs).  For
$x\in A_g$ and $y,z,w\in B_g$, define the two-block slices
\begin{align*}
 \mathcal{H}_{xy}&=\{(z,w)\in B_g\times B_g:M_2((x,z),(y,w))=1\},\\
 \mathcal{G}_{zw}&=\{(x,y)\in A_g\times B_g:M_1((x,z),(y,w))=1\}.
\end{align*}
The following theorem establishes the high-probability area event used
in Remark~\ref{rem:f6-area} and Table~\ref{tab:m-roadmap} directly
from the sorted-basis and vertex-deletion bounds of
Theorem~\ref{thm:f3-single}.

\begin{theorem}[Two-block area condition]\label{app:thm-area}
For a uniform $b$-bit function $g$ ($N=2^b$), with probability
$1-2^{-\Omega(N^{9/10})}$, every exact $0$-$1$ partition of
$\KW_{g\oplus g}$ simultaneously satisfies
\begin{equation}\label{app:eq-area}
\begin{aligned}
 S_2\le 3.5\sqrt{N}&\implies |\mathcal{H}_{xy}|>10^{-33}|B_g|^2
 &&(x\in A_g,\ y\in B_g),\\
 S_1\le 3.5\sqrt{N}&\implies |\mathcal{G}_{zw}|>10^{-33}|A_g||B_g|
 &&(z,w\in B_g).
\end{aligned}
\end{equation}
More generally, in either block fix the other block to arbitrary
backgrounds $(z,w)$ on the two sides.  If the varying block uses at
most $3.5\sqrt{N}$ slots, the portion of the forced legal slice
assigned to that block contains strictly more than $0.04\sqrt{N}$
disjoint slot rectangles, each of left fraction at least $10^{-20}$
and right fraction at least $10^{-11}/\sqrt{N}$ in the respective
slice input sets (and symmetrically with the two fractions
interchanged).
\end{theorem}

\begin{proof}
Intersect three events for random $g$: (i) the incompressibility event
that no binary description of length below $N-\xi$ ($\xi=N^{9/10}$)
decodes $g$, reserving one header bit for orientation so the same
event applies to both $g$ and $\neg g$ (failure probability at most
$2^{1-\xi}$), and (ii)--(iii) the event of Theorem~\ref{thm:f3-single}
at fixed $\delta=10^{-10}$ for both $g$ and $\neg g$ (total failure
probability $2^{-\Omega(N^{9/10})}$).  We establish two uniform facts
for every exact $0$-$1$ partition of $\KW_g$ or $\KW_{\neg g}$ of size
$s\le 3.5\sqrt{N}$ and all sufficiently large $b$.

First, on each side strictly more than $0.715\sqrt{N}$ slots have
incidence density at least $\theta:=10^{-20}$ on that side.  Indeed,
set $\zeta=\sqrt{\theta}=10^{-10}$.  By $\sum_{a=1}^s\alpha_a\beta_a=1$,
at most $\theta^{-2}=10^{40}$ slots are heavy on both sides, giving
$h_A+h_B\le s+10^{40}$.  Discard on each side all rows with more than
$s\zeta$ light $1$'s (at most a $\zeta$ fraction of that side by
Markov's inequality, hence at most $\zeta N$ inputs), and apply the
exact sorted-basis encoder from the proof of Theorem~\ref{thm:f3-single}
on the full cube $U=\{0,1\}^b$.  Writing $k_A,k_B$ for the remaining
augmented ranks ($k_A+k_B\le s+1$), incompressibility forces
$h_I>0$ and $h_I k_I\ge 2N-4\Delta$ for both sides $I\in\{A,B\}$, with
\[
 \Delta=\xi+(N+s(s+1))H_2(\zeta)+O(b(s+1)).
\]
For $s\le 3.5\sqrt{N}$ and large $b$ we have $N+s(s+1)\le 13.5N$ and
$H_2(10^{-10})<3.5\times 10^{-9}$, so $4\Delta<10^{-6}N$ and hence
$h_I k_I\ge(2-10^{-6})N$.  If $\min(h_A,h_B)\le 0.715\sqrt{N}$, write
$u=\min(h_A,h_B)/\sqrt{N}\in(0,0.715]$ and $V=3.5+10^{40}/\sqrt{N}$.
Since $t\mapsto 1/t+1/(V-t)$ decreases on $(0,V/2]$ and
$0.715<V/2$,
\[
 \frac{k_A+k_B}{\sqrt{N}}
 \ge (2-10^{-6})\!\left(\frac{1}{u}+\frac{1}{V-u}\right)
 \ge (2-10^{-6})\!\left(\frac{1}{0.715}+\frac{1}{V-0.715}\right)
 > 3.51-o(1) > 3.5+N^{-1/2},
\]
contradicting $k_A+k_B\le s+1\le 3.5\sqrt{N}+1$.

Second, on each side strictly more than $2.825\sqrt{N}$ slots have
incidence density at least $10^{-11}/\sqrt{N}$ on that side.  Indeed,
deleting on that side the union of all projections of smaller density
removes at most $s\cdot(10^{-11}/\sqrt{N})N\le 3.5\times 10^{-11}N
<10^{-10}N=\delta N$ inputs and eliminates all such slots.  The
surviving slots partition $g|_U$ (or $(\neg g)|_U$) on a subset $U$ of
size at least $(1-\delta)N$.  Since
$2\sqrt{2}\sqrt{1-H_2(10^{-10})}>2.8284>2.825$,
Theorem~\ref{thm:f3-single} ensures strictly more than $2.825\sqrt{N}$
surviving slots for large $b$.

Now fix a varying block $i$ and backgrounds $(z,w)$ off block~$i$,
listing the varying coordinate first.  The forced legal inputs on this
slice form $U_z\times V_w$, where $U_z=g^{-1}(1-g(z))$ and
$V_w=g^{-1}(g(w))$.  At equal backgrounds $(z,z)$ (resp.\ $(w,w)$),
the non-varying block cannot output a valid coordinate, so the slots
labeled in block~$i$ restrict to a full exact $0$-$1$ partition of
$U_z\times V_z$ (resp.\ $U_w\times V_w$), each of which is $\KW_g$ or
$\KW_{\neg g}$.  Apply the first uniform fact to the left side of the
$(z,z)$ partition and the second uniform fact to the right side of the
$(w,w)$ partition.  Both sets of slots lie inside the $S_i\le 3.5\sqrt{N}$
slots of block~$i$, so their intersection has size strictly greater
than $(0.715+2.825-3.5)\sqrt{N}=0.04\sqrt{N}$.  For each common slot,
rectangularity places the product of its left slice at $z$ and its
right slice at $w$ inside that slot on $U_z\times V_w$, and exactness
makes these products pairwise disjoint.  Interchanging the two density
thresholds proves the reversed statement.  Their total relative area
exceeds
\[
 0.04\sqrt{N}\cdot 10^{-20}\cdot\frac{10^{-11}}{\sqrt{N}}
 = 4\times 10^{-33} > 10^{-33}.
\]
Specializing to the two varying blocks yields~\eqref{app:eq-area}.
\end{proof}

\subsection{Double-Random Strong Composition Depth Bound}
\label{app:sub-strong}

Finally, we prove the double-random strong composition depth lower
bound that supplies any fixed gain $0<\sigma<1/20$ in
Theorem~\ref{thm:f6-unrestricted-trigger}(b) (Section~\ref{subsec:f6-unrestricted}).
For disjoint sets $A,B\subseteq\{0,1\}^n$, let $L(A,B)$ denote the
minimum leaf-size of a De Morgan formula evaluating to $1$ on $A$ and
$0$ on $B$ (with $L(A,B)=0$ if either set is empty and
$L(f)=L(A_f,B_f)$).  Subadditivity over covers of $A$ (by $\lor$) or
$B$ (by $\land$) holds by definition, and cutting any protocol at a
prefix-free frontier and attaching separators at nonempty terminal
rectangles yields a root separator; in particular a protocol solving
$\KW_f$ yields a formula of at most the same depth and leaf-size~\cite{KW90}.

Counting binary trees with preorder strings ($<4^s$ shapes, at most
$2^{s-1}$ gate choices, and $(2n)^s$ literal choices, padding smaller
formulas by duplicating a leaf) shows there are at most $(16n)^s$
formulas with $s$ leaves on $n$ variables.  Taking
$s=\lfloor 2^n/(4\log(16n))\rfloor$ and counting constant tables
separately shows that a uniform $n$-bit function $p$ is nonconstant
and satisfies
\begin{equation}\label{app:eq-random-size}
 \log L(p)\ge n-\log\log(16n)-2
\end{equation}
except with probability at most $2^{1-2^n}+2^{-3\cdot 2^n/4}$.  We
also use Hoeffding's one-sided tail bound $\exp(-2a^2/r)$ for
deviations of at least $a>0$ from the mean of a sum of $r$ independent
indicators (for an indicator $Z$,
$\frac{d^2}{d\lambda^2}\ln\E e^{\lambda(Z-\E Z)}\le 1/4$, so
$\E e^{\lambda(Z-\E Z)}\le e^{\lambda^2/8}$ and Markov's inequality at
$\lambda=\pm 4a/r$ yields the bound).  The extraction below uses
prefix thickness in the spirit of~\cite{Mei25}.

\begin{lemma}[Thick projections]\label{app:lem-thick}
Let $\mathcal{X}\subseteq\prod_{i=1}^s U_i$ with $|U_i|=q$, and fix
$1\le r\le q$.  A projection is \emph{thick} if it contains the words
of a prefix tree on the retained coordinates (in their original order)
with all leaves at full depth and at least $r$ children per internal
node.  The number of coordinate subsets with thick projection is at
least $|\mathcal{X}|/c^s$, where $c=\max\{r-1,q-r+1\}$.  Every further
projection of a thick projection is thick.
\end{lemma}

\begin{proof}
Suppressing a deleted level by retaining one child at each node
preserves thickness.  For the count, an empty family contributes~$0$,
and at $s=0$ a nonempty family has one thick projection.  For $s\ge 1$,
split $\mathcal{X}$ by the first letter and apply induction to each
tail family.  For each subset of tail coordinates, let $j$ count the
first letters for which that tail projection is thick: if $j\ge 1$,
omitting the first coordinate is thick, and if $j\ge r$, including it
is also thick.  Since
$j\le (r-1)\one_{\{j\ge 1\}}+(q-r+1)\one_{\{j\ge r\}}$, summing over
tail subsets bounds the sum of the children's counts by $c$ times the
parent's count, and induction gives at least $|\mathcal{X}|/c^{s-1}$.
\end{proof}

\begin{lemma}[A pair of fibers after a prefix]\label{app:lem-fibers}
Suppose $m,b\to\infty$ and $\log L(f)\ge m-O(\log m)$.  Put
\[
 t=\lfloor m/20\rfloor,\qquad
 q=\lfloor(1/2-10^{-5})N\rfloor,\qquad
 r=\lceil(1/2+10^{-4})q\rceil.
\]
If both classes of $g$ have size at least $q$, then for all
sufficiently large parameters every strong protocol for
$\KW_f\circledast\KW_g$ has a node at depth $t$ with the following
property: for some $I\subseteq[m]$ of size at least $0.114m$ there are
$a\in A_f$ and $a'\in B_f$ agreeing off $I$ such that the two sides of
the node, restricted to outer strings $a,a'$ respectively, both have
thick projections onto $I$ with branching $r$.
\end{lemma}

\begin{proof}
Choose an alphabet of $q$ physical rows from each class of $g$.  Start
with $A=A_f$, $B=B_f$, and the full product of the appropriate
alphabets as the retained fiber of each outer string.  When Alice
speaks, take a majority message separately on each retained fiber of
$u\in A$ (breaking ties deterministically), group $A$ by this message,
follow the branch retaining at least half of $L(A,B)$ by
subadditivity, and keep on each surviving fiber only inputs sending
that message (retaining density $\ge 1/2$).  Act symmetrically when
Bob speaks.  At depth $s\le t$, $L(A,B)\ge 2^{-s}L(f)>1$, whereas a
strong leaf supplies a single literal separating $A$ from $B$, so the
walk reaches depth~$t$.

Order the two sides by message count along this walk, writing
$t_1\le t_2$ ($t_1+t_2=t$).  Every surviving fiber on side $i$ has
density at least $2^{-t_i}$ in its alphabet product, which persists
under projection onto any $s$ coordinates.  For $c$ in
Lemma~\ref{app:lem-thick}, $2c/q\le 1.0002+2/q$ gives
$\log(2c/q)<0.0004$ for large $q$, so a uniform subset of those $s$
coordinates is thick for a fixed fiber with probability at least
$2^{-t_i}(q/(2c))^s\ge 2^{-t_i-0.0004m}$.

On side~$1$ ($s=m$), having fewer than $0.4m$ coordinates has
probability at most $\exp(-0.02m)$; since $0.02/\ln 2>0.0254$ and
$t_1\le m/40$, a uniform subset is thick of size $\ge 0.4m$ with
probability at least $p_1=2^{-t_1-0.0004m-1}$.  Sampling
$\lceil(m\ln 2+1)/p_1\rceil$ subsets independently misses a fiber with
probability at most $2^m\exp(-m\ln 2-1)<1$, so a fixed list covers all
fibers; assigning each string to its first successful subset and using
subadditivity yields a common $I_1$ ($|I_1|\ge 0.4m$) while losing at
most $t_1+0.0004m+O(\log m)$ in $\log L(A,B)$.  On side~$2$, project
onto $I_1$ and sample a uniform subset of $I_1$; size $<0.285|I_1|$
has probability $\le\exp(-2(0.215)^2|I_1|)$, with
$2(0.215)^2(0.4)/\ln 2>0.0504>1/20\ge t_2/m$.  The same grouping with
$p_2=2^{-t_2-0.0004m-1}$ yields a common $I\subseteq I_1$ of size at
least $0.114m$ (preserving thickness on side~$1$) with
\[
 \log L(A,B)\ge m-t-(t_1+t_2)-0.0008m-O(\log m)
 \ge 0.8992m-O(\log m).
\]
If all remaining pairs $(a,a')\in A\times B$ differed off $I$, Alice
could send her $m-|I|$ bits off $I$ and Bob could return a differing
coordinate, giving $\log L(A,B)\le m-|I|+\log m\le 0.886m+\log m$, a
contradiction.  Thus some pair $(a,a')$ agrees off $I$ and satisfies
the claim.
\end{proof}

\begin{theorem}[Random inner table]\label{app:thm-random-inner}
Let $m\to\infty$ with $mb=o(2^b)$, and fix $f$ with
$\log L(f)\ge m-O(\log m)$.  For a uniform $b$-bit $g$, with
probability $1-2^{-\Omega(N)}$,
\[
 D(\KW_f\circledast\KW_g)
 \ge b+\lfloor m/20\rfloor-\log\log(2mb)-O(1).
\]
\end{theorem}

\begin{proof}
Use $t,q,r$ from Lemma~\ref{app:lem-fibers}.  Having a class of size
$<q$ has probability at most $2\exp(-2\cdot 10^{-10}N)$.  Among
balanced tables admitting a strong protocol of depth at most $t+s$
(for $s\ge 0$ to be chosen), fix for each table one protocol and all
choices of Lemma~\ref{app:lem-fibers}, depending only on that table.

\emph{Comparing two independent tables.}
Fix $(I,a,a')$ and draw independent uniform tables $g,h$.  Expose $g$
first: if it selects $(I,a,a')$, every child set $C$ of Alice's
$g$-tree at a level for row $i\in I$ lies in $g^{-1}(a_i)$ and has
$|C|\ge r\ge (1/4+\xi)N$ for $\xi=10^{-5}$ and large $b$.  With $h$
still uniform, $|C\cap h^{-1}(a'_i)|$ has mean $\ge(1/8+\xi/2)N$ and
falls below $(1/8+\xi/3)N$ with probability $\exp(-\Omega(N))$; taking
a union bound over at most $mN^m$ tree nodes ($\log(mN^m)=o(N)$) and
reversing the exposure order bounds every child set $C'$ of Bob's
$h$-tree intersected with $g^{-1}(a_i)$ likewise.  Also
$|g^{-1}(a_i)\cap h^{-1}(a'_i)|\le(1/4+\xi/2)N$ for every $i\in I$
except with probability $\exp(-\Omega(N))$.  Outside these bad events,
at every common prefix $C\cap h^{-1}(a'_i)$ and $C'\cap g^{-1}(a_i)$
lie inside $g^{-1}(a_i)\cap h^{-1}(a'_i)$ with sum of sizes at least
$(1/4+2\xi/3)N$, so they share a child.  Iterating from the root shows
the two trees share a common word except with probability
$2^{-\Omega(N)}$.

\emph{Recording the suffix.}
Restrict the subtree below the chosen node to the product of the two
retained fibers, prune empty branches, and contract one-child nodes.
Record $(I,a,a')$, the ordered tree, each internal node's speaker, and
each leaf's row $i\in I$ (forced since $a,a'$ agree off $I$ and the
protocol is strong), column $j$, and Alice's bit.  If two tables $g,h$
yield the same record and their two trees share a common word,
extending that word to a retained Alice input for $g$ and a retained
Bob input for $h$ and running the common recorded tree (with each
party following its own protocol's message functions and filling in
contracted forced steps locally) reaches a common leaf whose oriented
bit contradicts equality of the two projections on $I$.

\emph{Counting.}
If a record occurs with probability $p$, independence and the
comparison give $p^2\le 2^{-\Omega(N)}$, hence $p\le 2^{-\kappa N}$
uniformly for an absolute $\kappa>0$.  There are at most $2^{3m}$
triples and $<2^{s+1}$ positions in a complete binary tree of depth
$s$ (each unused, marked with a speaker, or given one of $2mb$
oriented leaf labels), giving at most $2^{3m}(3+2mb)^{2^{s+1}}$
records.  Taking $s=\lfloor b-\log\log(2mb)-C\rfloor$ for a
sufficiently large absolute constant $C$ makes the log count at most
$\kappa N/2$.  A union bound completes the proof.
\end{proof}

\begin{corollary}[Double-random strong composition]\label{app:cor-strong}
For $m=b$ and independent uniform $f,g$, with probability
$1-2^{-\Omega(N)}$,
\[
 D(\KW_f\circledast\KW_g)
 \ge b+\lfloor b/20\rfloor-O(\log\log(2b))
 \ge (1+\sigma)b
\]
for every fixed $0<\sigma<1/20$ and all sufficiently large $b$.
\end{corollary}

\begin{proof}
Apply~\eqref{app:eq-random-size} to $f$, then condition on any such
$f$ and apply Theorem~\ref{app:thm-random-inner}, whose bounds are
uniform over all $f$ satisfying~\eqref{app:eq-random-size}.
\end{proof}